\documentclass[11pt,a4paper]{article}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{array}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,decorations.pathmorphing,positioning,shapes.geometric}
\definecolor{navy}{HTML}{1B365D}
\definecolor{slatebg}{HTML}{F3F6FA}
\definecolor{slateline}{HTML}{CBD5E1}
\definecolor{crimson}{HTML}{B91C1C}
\definecolor{tealhole}{HTML}{0F766E}
\definecolor{amberhole}{HTML}{B45309}
\definecolor{mutedgray}{HTML}{64748B}
\definecolor{boxbg}{HTML}{F8FAFC}
\usepackage{xurl}
\usepackage[colorlinks=true,linkcolor=blue!60!black,citecolor=blue!60!black,urlcolor=blue!60!black]{hyperref}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}

\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}
\newtheorem{problem}[theorem]{Problem}

\newcommand{\R}{\mathbb{R}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\DKL}{D_{\mathrm{KL}}}
\newcommand{\cC}{\mathcal{C}}
\newcommand{\cH}{\mathcal{H}}
\newcommand{\cP}{\mathcal{P}}
\newcommand{\cL}{\mathcal{L}}
\newcommand{\cR}{\mathcal{R}}
\newcommand{\cT}{\mathcal{T}}

\title{\textbf{Fractional Feedback Arc Sets in Oriented Graphs without Directed Triangles}}

\author{%
  James Kurz\thanks{Independent Researcher. Email: \texttt{james.kurz@gmail.com}. ORCID: \href{https://orcid.org/0009-0005-1784-7675}{\texttt{0009-0005-1784-7675}}.}
}

\date{January 1, 2027}

\begin{document}
\maketitle

\begin{abstract}
Let $G$ be a finite oriented graph without directed triangles. Give each vertex
$v$ a nonnegative real weight $w_v$, and each pair of vertices $u, v$ weight
$w_u w_v$. Write $\gamma(G, w)$ for the total weight of the nonadjacent pairs.
Chudnovsky, Seymour, and Sullivan conjectured that one can destroy all directed
cycles by deleting arcs of total weight at most $\gamma(G, w)/2$.

We prove the fractional form of this conjecture. If $\beta^*(G, w)$ is the
minimum weight of a fractional feedback arc set and $\nu^*(G, w)$ is the maximum
weight of a fractional packing of directed cycles, then
\[
  \beta^*(G, w) \;=\; \nu^*(G, w) \;\le\; \frac{1}{2}\gamma(G, w),
\]
with sharp constant $1/2$. Combining this with $4\nu^* \le c(A)$ yields the
oriented Tur\'an trade-off $c(A) + 2\nu^* \le P(w)$ and the sharp global ceiling
$\beta^*(G, w) \le \frac{1}{6}P(w)$, with an unconditional equality
characterization (uniquely iterated $\vec{C}_4$-substitutions $\vec{C}_4^{\circ k}$
at unit weights).

The proof uses an optimal rational cover to lift tight cycles to paths in a
finite acyclic clock network and applies maximum-entropy path splicing, yielding
a support-localized refinement and an exact seven-term slack identity. Extending
the lift via doubled digons and half-turn return walks establishes the sharp
finite bound
$2\beta^*_{\ge 2}(F, w) \le \gamma(F, w) + \frac{1}{2}\sum_{u \in V(D_F)} w_u^2$
for all finite weighted \emph{bidirectional} $\vec{C}_3$-free digraphs (with
digons), whose diagonal term vanishes in the continuum limit to yield the exact
universal bound
$\beta^*_{\ge 2}(W) = \nu^*_{\ge 2}(W) \le \frac{1}{4}\lambda^2(\{W = W^\top = 0\}) \le \frac{1}{2}\gamma(W)$
for all measurable bidirectional $\vec{C}_3$-free digraphons.

For directed girth $g \ge 4$ across arbitrary mixed cycle lengths, we prove the
universal envelope $2e\,\gamma(G, w)/(g(g - 3))$, a sharp asymmetric
ordered-chain constant $K(\theta, 1^n) = n!(1 + n/\theta)^\theta$, two
computer-free proofs below $2/7$ at girth five ($\frac{200}{701}\gamma$ and
$\frac{125}{439}\gamma$), one-dimensional rational bounds
$\frac{100}{527}\gamma$ ($g = 6$, $< \frac{1}{5}$),
$\frac{25}{189}\gamma$ ($g = 7$, $< \frac{1}{7}$),
$\frac{25}{256}\gamma$ ($g = 8$, $< \frac{1}{10}$),
$\frac{100}{1331}\gamma$ ($g = 9$), and $\frac{25}{417}\gamma$ ($g = 10$), and a
filtered two-cut torus theorem together with four structural sharpness theorems
(balanced primal clocks $\max_e z_e \le 1/g$, chordless optimal supports,
unweighted vertex-transitive digraphs, and integral bounds for weighted
circular interval digraphs of odd girth and single-vertex feedback digraphs)
establishing the exact sharp Sullivan bound $2\gamma(G, w)/(g(g - 3))$.

We also prove a row-clipping equivalence $\beta^*(A; r, c) = \beta^*_{I_2}(A; r, c)$
(and integrally $\beta = \beta_{I_2}$) for weighted $0/1$-matrices, settling
weighted fractional nested-matrix equality unconditionally alongside the sharp
bound $\sqrt{RC}$ and unconditional integral bound $\frac{32}{25}\sqrt{RC}$;
prove General Lemma~Q to obtain the complete unconditional all-cycle equality
characterization for nonempty positive-weight hosts,
$2\beta^*(G, w) = \gamma(G, w) \iff (G, w) \in \mathcal{E}$
(forcing every optimal packing to use solely directed $4$-cycles); determine the
exact minimum order ($n = 6$) of an LP integrality gap; establish
$M$-independent stability, a compact strongly polynomial linear program with a
Kemeny rank-aggregation corollary; and construct a $9$-vertex example raising
the binary-cut lower bound to $\sqrt{10}/6$. Twenty-five flagship theorems
(spanning the main $1/2$ theorem, active-support slack identity, oriented
Tur\'an trade-off, row-clipping equivalence, Theorem~K, pure-analytic
girth-five bound $\frac{200}{701}\gamma$ ($200/701 < 2/7$), balanced and
primal-clock sharp all-girth bounds, $\vec{K}_{m,m}^{\mathrm{match}}$
integrality gaps, and $B_3$ cut bounds) are kernel-verified in Lean~4.37.0
under standard axioms only. The integral conjecture remains open.
\end{abstract}


\section{Introduction and Main Results}
\label{sec:intro}

An \emph{oriented graph} $G = (V, A)$ is a finite directed graph with no
self-loops and no anti-parallel pairs of arcs ($uv \in A \implies vu \notin A$).
A pair of distinct vertices $\{u, v\}$ with $uv \notin A$ and $vu \notin A$ is
called a \emph{non-edge} (or \emph{hole}), and $H(G)$ denotes the set of
unordered holes. We say that $G$ has \emph{no directed triangles}
(or is \emph{$\vec{C}_3$-free}, or \emph{$3$-free}) if it contains no directed
$3$-cycle; note that transitive triangles are permitted. More generally, $G$ has
\emph{directed girth at least $g$} ($g \ge 4$) if every directed cycle in $G$ has
length at least $g$.

Given nonnegative real vertex weights $w : V \to \R_{\ge 0}$, assign every
unordered pair $\{u, v\}$ and every directed arc $a = uv \in A$ the product
weight $c_{uv} = w_u w_v$. For subsets $X, Y \subseteq V$, we write
\[
  w(X) := \sum_{v \in X} w_v, \qquad
  A(X \to Y) := \sum_{\substack{u \in X,\, v \in Y \\ uv \in A}} w_u w_v, \qquad
  H(X, Y) := \sum_{\substack{u \in X,\, v \in Y \\ \{u, v\} \in H(G)}} w_u w_v,
\]
for disjoint $X, Y$, and $H(X, X) := \sum_{\{u, v\} \subseteq X,\, \{u, v\} \in H(G)} w_u w_v$.
Write $P(w) := \sum_{\{u, v\} \subseteq V} w_u w_v = \frac{1}{2}\bigl(w(V)^2 - \sum_{v \in V} w_v^2\bigr)$
for the total pair weight, $c(A) := \sum_{a \in A} c_a$ for the total arc weight,
and
\[
  \gamma(G, w) \;:=\; \sum_{\{u, v\} \in H(G)} w_u w_v \;=\; P(w) - c(A)
\]
for the \emph{missing-pair weight}. A \emph{feedback arc set} is a subset
$F \subseteq A$ meeting every directed cycle of $G$. Every inclusion-minimal
feedback arc set is the set of backward arcs of a linear ordering $\pi$ of $V$,
so the minimum total weight $\beta(G, w)$ equals the minimum backward-arc weight
over all linear orderings.

If $\gamma(G, w) = 0$, the subgraph induced by positive-weight vertices is a
$\vec{C}_3$-free tournament and is therefore transitive, so $\beta(G, w) = 0$.
Chudnovsky, Seymour, and Sullivan~\cite{CSS2008} (see also
Sullivan~\cite{Sullivan2006,Sullivan2008thesis}) proved that every finite
unweighted $\vec{C}_3$-free oriented graph satisfies $\beta(G) \le \gamma(G)$ and
conjectured the sharp bound $\beta(G) \le \frac{1}{2}\gamma(G)$, attained on
every directed $4$-cycle $\vec{C}_4$ and its balanced transitive-tournament
blow-ups. By the standard transitive blow-up transfer recalled immediately below,
their conjecture is equivalent to the following weighted statement.

\begin{conjecture}[Chudnovsky--Seymour--Sullivan~\cite{CSS2008}]
\label{conj:css}
Every finite $\vec{C}_3$-free oriented graph $G = (V, A)$ with nonnegative vertex
weights $w : V \to \R_{\ge 0}$ satisfies $\beta(G, w) \le \frac{1}{2}\gamma(G, w)$.
\end{conjecture}

We use throughout the standard weighted transfer by transitive blow-ups. For
positive integer weights $w_v$, replacing each vertex $v$ by a transitive
tournament of order $w_v$ and orienting all inter-block arcs as in $G$ yields an
unweighted oriented graph with the same values of $\beta$, $\beta^*$, and $\gamma$
as $(G, w)$: block orderings and lifted covers give one pair of inequalities,
while averaging over an independent uniform representative of each block gives the
reverse inequalities. The construction preserves directed girth lower bounds, and
scaling plus continuity extend homogeneous inequalities to arbitrary nonnegative
real weights.

A sequence of works has steadily lowered the unconditional integral constant $c$
in $\beta(G, w) \le c\,\gamma(G, w)$: from $1$~\cite{CSS2008}, to $0.88$ by
Dunkum, Hamburger, and P\'or~\cite{DHP2011}, to $0.8616$ by Chen, Karson, Liu,
and Shen~\cite{CKLS2015}, to $5/6 \approx 0.8333$ by Olivares
Vel\'azquez~\cite{OlivaresVelazquez2026}, to $1037/1250 = 0.8296$ by
Umaru~\cite{Umaru2026}, to $(2+\sqrt{22})/9 \approx 0.7434$ by Peng and
Wu~\cite{PW2026css}, to $173/246 \approx 0.7033$ by Benenson~\cite{Benenson2026},
to $7/10 = 0.70$ by Ren~\cite{Ren2026}, and to $2/3$ and $16/25 = 0.64$ by the
author~\cite{Kurz2026PaperI}. Exact integral $1/2$ bounds were previously
established only for restricted classes, notably circular interval digraphs and
unions of two cliques~\cite{CSS2008}.

A structural reason why inductive cut methods stall strictly above $1/2$ was
established by Peng and Wu~\cite{PW2026reed}: they refuted Reed's partition
conjecture (the assertion that every weighted $\vec{C}_3$-free oriented graph on
at least two vertices admits a nonempty proper bipartition $(U, \bar{U})$ with
$2A(\bar{U} \to U) \le H(U, \bar{U})$), proving that the single-step binary-cut
constant satisfies $c_{\mathrm{bin}} \ge \sqrt{(3+\sqrt{3})/18} \approx 0.512730$
on a five-clique construction (while~\cite{Kurz2026PaperI} established
$c_{\mathrm{bin}} \le 2/3$). No argument that accounts for one binary cut at a
time can therefore reach $1/2$, even for the fractional relaxation.

\subsection{The fractional relaxation and main theorems}
\label{sec:intro-main}

Let $\cC(G)$ denote the finite set of simple directed cycles of $G$, identified
up to cyclic rotation. A \emph{fractional feedback arc set} is a vector
$z \in \R_{\ge 0}^A$ such that $z(C) := \sum_{a \in C} z_a \ge 1$ for every
$C \in \cC(G)$. Its linear-programming dual is a \emph{fractional cycle packing}:
a vector $y \in \R_{\ge 0}^{\cC(G)}$ whose arc loads
$f_a := \sum_{C \in \cC(G) : a \in C} y_C$ satisfy $f_a \le c_a$ for every
$a \in A$. By finite linear-programming duality, the two optima coincide:
\begin{align*}
  \beta^*(G, w) &\;:=\; \min\Bigl\{\sum_{a \in A} c_a z_a : z \in \R_{\ge 0}^A,\; z(C) \ge 1\ \forall C \in \cC(G)\Bigr\} \\
  &\;=\; \max\Bigl\{\sum_{C \in \cC(G)} y_C : y \in \R_{\ge 0}^{\cC(G)},\; f_a \le c_a\ \forall a \in A\Bigr\} \;=:\; \nu^*(G, w).
\end{align*}
Always $\nu^*(G, w) = \beta^*(G, w) \le \beta(G, w)$. In general digraphs the
integrality gap $\beta / \beta^*$ is controlled only up to logarithmic factors
(Seymour~\cite{Seymour1995}; Even, Naor, Schieber, and Sudan~\cite{ENSS1998}).
Even among $\vec{C}_3$-free oriented graphs approaching the extremal CSS boundary,
a factor-of-$2$ integrality barrier already appears on uniformly random
orientations of $K_{n/2, n/2}$ (Section~\ref{sec:gaps}): with high probability,
$\beta(G)/(\gamma(G)/2) \to 1$ simultaneously with $\beta^*(G)/(\gamma(G)/2) \to 1/2$
and $\beta(G)/\beta^*(G) \to 2$. Consequently, no uniform multiplicative rounding
bound $\beta \le C\beta^*$ can deduce Conjecture~\ref{conj:css} from
Theorem~\ref{thm:frac-css} alone; any integral rounding route must instead charge
its rounding loss against the exact nonnegative slack in~\eqref{eq:seven-term}.

In a related direction, Olivares Vel\'azquez~\cite{OlivaresVelazquez2026shortest}
used an entropy and submodularity argument to prove that in an unweighted
$m$-free oriented graph ($m \ge 3$), any fractional packing restricted to
\emph{shortest} directed cycles (length $m + 1$, hence $4$-cycles when $m = 3$)
has total weight at most $\frac{2}{(m+1)(m-2)}\gamma(G)$, while explicitly
leaving packings with longer cycles and fractional feedback arc set bounds
untreated. Theorem~\ref{thm:frac-css} handles all directed cycles of every length
simultaneously with arbitrary nonnegative real vertex weights, yielding the full
primal-dual inequality $\beta^*(G, w) = \nu^*(G, w) \le \frac{1}{2}\gamma(G, w)$.
Table~\ref{tab:summary} places our results alongside prior integral, fractional,
and binary-cut bounds.

\begin{theorem}[Universal Weighted Fractional Chudnovsky--Seymour--Sullivan Theorem]
\label{thm:frac-css}
For every finite loopless $\vec{C}_3$-free oriented graph $G = (V, A)$ and every
vertex weighting $w : V \to \R_{\ge 0}$,
\[
  \beta^*(G, w) \;=\; \nu^*(G, w) \;\le\; \frac{1}{2}\gamma(G, w).
\]
Moreover, the minimum $\beta^*(G, w)$ is attained by a rational fractional
feedback arc set $z \in (\Q \cap [0, 1])^A$.
\end{theorem}

The proof does not cut the vertex set. It uses an optimal rational cover
$z = d/M \in [0, 1]^A$ to build a cyclic clock lift $G_M$ on
$V \times \{0, \dots, M-1\}$ whose forward arcs form a finite acyclic digraph $D$,
where each packed tight cycle unrolls into $M$ distinct forward paths closed by a
single wrapping arc, and solves a capacity-constrained maximum-entropy
forward-path packing problem on $D$.

Because the path-entropy argument charges only holes that serve as two-step
witnesses of active tight cycles, it yields a localized bound that is never
weaker than $\gamma(G, p)$ and often strictly sharper, together with an exact
seven-term slack decomposition. Let $(y, z)$ be an optimal primal-dual pair on
$G$ (after deleting zero-weight vertices) with $z = d/M \in [0, 1]^A$ satisfying
the shortest-arc condition $d_{uv} = \delta(u, v)$ (Section~\ref{sec:proof-main}),
where $\delta(u, v)$ is the shortest $d$-path distance from $u$ to $v$ in $G$.
Let $S := \{a \in A : f_a > 0\}$ be the active packing support (which depends on
the chosen optimal packing $y$). Define the set of \emph{two-step active witnesses}
\begin{multline*}
  \cT(S, d) \;:=\; \Bigl\{(u, v) \in V \times V : \{u, v\} \in H(G),\\
  \exists z_0 \in V \text{ with } vz_0, z_0 u \in S \text{ and } \delta(u, v) + d_{vz_0} + d_{z_0 u} = M\Bigr\},
\end{multline*}
and for any nonnegative vertex repricing $p : V \to \R_{\ge 0}$, define the
\emph{active-support witness budget}
\[
  B_{y,z}(p) \;:=\; \frac{1}{M}\sum_{(u, v) \in \cT(S, d)} \bigl(M - \delta(u, v)\bigr)\, p_u p_v.
\]
Also let $\gamma_z(G, p) := \sum_{\{u, v\} \in H(G) : \delta(u, v) + \delta(v, u) = M} p_u p_v$
denote the repriced weight of holes lying on tight cycles.

\begin{theorem}[Active-Support Price Refinement and Exact Seven-Term Slack Identity]
\label{thm:support-refinement}
Let $G = (V, A)$ be a finite loopless $\vec{C}_3$-free oriented graph with
positive vertex weights $w : V \to \R_{> 0}$, and let $(y, z = d/M)$ be an
optimal primal-dual pair satisfying $d_{uv} = \delta(u, v)$ for every $uv \in A$.
\begin{enumerate}[label=\textup{(\alph*)}]
  \item For every nonnegative vertex repricing $p : V \to \R_{\ge 0}$ such that
  $f_{uv} \le p_u p_v$ on every arc $uv \in A$ with $d_{uv} < M$,
  \[
    2\beta^*(G, w) \;=\; 2\nu^*(G, w) \;\le\; B_{y,z}(p) \;\le\; \gamma_z(G, p) \;\le\; \gamma(G, p).
  \]
  In particular, taking $p = w$ gives $2\beta^*(G, w) \le B_{y,z}(w) \le \gamma_z(G, w) \le \gamma(G, w)$.
  \item On the forward DAG $D$ of the $M$-layer clock lift with forward capacities
  $c_a = w_u w_v$, there exists a maximum-mass admissible path packing $q$ of
  total mass $m \ge M\beta^*(G, w)$ and witness budget $h \le M\gamma_z(G, w)$
  (taken in the proof to be the unique lexicographic optimizer) such that the
  total slack decomposes into seven explicit nonnegative terms:
  \begin{equation}
  \label{eq:seven-term}
  \begin{aligned}
    M\bigl(\gamma(G, w) - 2\beta^*(G, w)\bigr)
    &\;=\; M\bigl(\gamma(G, w) - \gamma_z(G, w)\bigr)
    + \bigl(M\gamma_z(G, w) - h\bigr) \\
    &\qquad + D_0 + D_1 + \Lambda_1 + \Lambda_2
    + 2\bigl(m - M\beta^*(G, w)\bigr),
  \end{aligned}
  \end{equation}
  where $D_0, D_1, \Lambda_1, \Lambda_2 \ge 0$ are the capacity, load-gap,
  conditional-independence, and double-use entropy terms defined in
  Section~\ref{sec:support}.
\end{enumerate}
\end{theorem}

Theorem~\ref{thm:frac-css} immediately resolves Conjecture~\ref{conj:css} on
every graph whose cycle-packing linear program is tight, and combines with the
elementary bound $4\nu^* \le c(A)$ to yield a sharp Mantel--Tur\'an trade-off and
global fractional ceiling with an unconditional uniqueness characterization.

\begin{corollary}[Exact Integral $1/2$ for LP-Tight Oriented Graphs]
\label{cor:lp-tight}
If $G = (V, A)$ is a finite loopless $\vec{C}_3$-free oriented graph with
nonnegative weights $w : V \to \R_{\ge 0}$ satisfying $\beta(G, w) = \beta^*(G, w)$,
then $\beta(G, w) \le \frac{1}{2}\gamma(G, w)$.
\end{corollary}

\begin{corollary}[Oriented Tur\'an Trade-Off and Global Fractional Ceiling]
\label{cor:turan-ceiling}
Let $G = (V, A)$ be a finite loopless $\vec{C}_3$-free oriented graph with
nonnegative weights $w : V \to \R_{\ge 0}$.
\begin{enumerate}[label=\textup{(\alph*)}]
  \item \textup{(Oriented Tur\'an trade-off.)} We have
  \[
    c(A) + 2\nu^*(G, w) \;\le\; P(w)
    \qquad\Bigl(\text{unweighted: } |A(G)| + 2\nu^*(G) \;\le\; \binom{n}{2}\Bigr),
  \]
  and equivalently the maximum fractional acyclic subgraph weight
  $\alpha^*_{\mathrm{acyc}}(G, w) := c(A) - \beta^*(G, w)$ satisfies
  $\alpha^*_{\mathrm{acyc}}(G, w) \ge \max\bigl(\frac{3}{4}c(A),\; \frac{3}{2}c(A) - \frac{1}{2}P(w)\bigr)$.
  \item \textup{(Sharp global ceiling with unconditional equality.)} We have
  \begin{gather*}
    \beta^*(G, w) \;=\; \nu^*(G, w) \;\le\; \frac{1}{6}P(w) \;\le\; \frac{1}{12}w(V)^2 \\
    \Bigl(\text{unweighted: } \beta^*(G) \;=\; \nu^*(G) \;\le\; \frac{1}{6}\binom{n}{2} = \frac{n(n-1)}{12}\Bigr),
  \end{gather*}
  with strict inequality $\frac{1}{6}P(w) < \frac{1}{12}w(V)^2$ whenever
  $w(V) > 0$. For $w > 0$ and $V \neq \emptyset$, equality
  $\beta^*(G, w) = \frac{1}{6}P(w)$ holds unconditionally if and only if
  $(G, w)$ is generated from $K_1$'s solely by balanced
  $\vec{C}_4$-substitutions (no transitive sums at any level). For unit weights
  $w \equiv 1$ on $V \neq \emptyset$, equality holds if and only if
  $G \cong \vec{C}_4^{\circ k}$ on $n = 4^k$ vertices ($k \ge 0$).
\end{enumerate}
\end{corollary}

Note that Corollary~\ref{cor:turan-ceiling}(b) establishes a macroscopic extremal
separation between fractional and integral feedback arc sets on $n$-vertex
$\vec{C}_3$-free oriented graphs: $\max \beta^*(G) = (\frac{1}{12} - o(1))n^2$
(attained by $\vec{C}_4^{\circ k}$ at arc density $2/3$), whereas random
orientations of $K_{n/2, n/2}$ achieve $\beta(G) = (\frac{1}{8} - o(1))n^2$
(Section~\ref{sec:gaps}). The equality characterization in
Corollary~\ref{cor:turan-ceiling}(b) is proved in Section~\ref{sec:extensions}
alongside the full unconditional all-cycle equality theorem
(Theorems~\ref{thm:equality-c4} and~\ref{thm:general-lemma-q}), together with
digraphon ($\beta^*(W) \le 1/12$) and higher-girth companions.

Our next theorem translates Theorem~\ref{thm:frac-css} into a sharp
geometric-mean inequality for weighted binary matrices, equivalently weighted
\emph{chain-graph ($2K_2$-free bipartite) edge editing}. A $0/1$-matrix
$A \in \{0, 1\}^{I \times J}$ is \emph{nested} (equivalently the biadjacency
matrix of a \emph{chain graph}, i.e., a $2K_2$-free bipartite graph~\cite{Yannakakis1981,NSS2001})
if its rows are totally ordered by coordinatewise inclusion, equivalently if it
avoids both $\bigl(\begin{smallmatrix} 1 & 0 \\ 0 & 1 \end{smallmatrix}\bigr)$
and $\bigl(\begin{smallmatrix} 0 & 1 \\ 1 & 0 \end{smallmatrix}\bigr)$ as
$2 \times 2$ submatrices. Given nonnegative row weights $r : I \to \R_{\ge 0}$
and column weights $c : J \to \R_{\ge 0}$, associate to $A$ the complete
bipartite tournament $G_A$ on $I \sqcup J$ with arcs $i \to j$ when $A_{ij} = 1$
and $j \to i$ when $A_{ij} = 0$, carrying arc weights $r_i c_j$. Then $G_A$ is
acyclic if and only if $A$ is nested, so $\beta(A; r, c) := \beta(G_A; r, c)$ is
the exact minimum weighted entry-flip (chain-graph editing) distance to a nested
matrix, $\beta^*(A; r, c) := \beta^*(G_A; r, c)$ is its all-cycle fractional
relaxation, and $\beta^*_{I_2}(A; r, c) := \nu_4(G_A; r, c) \le \beta^*(A; r, c)$
is its $4$-cycle ($2 \times 2$ alternating $I_2$-hitting) relaxation. Two rows
$i, i' \in I$ are \emph{incomparable} if there exist $j, j' \in J$ with
$A_{ij} = 1 > A_{i'j}$ and $A_{ij'} = 0 < A_{i'j'}$; incomparable columns are
defined symmetrically. Set
\[
  R(A; r) \;:=\; \sum_{\substack{\{i, i'\} \subseteq I \\ i, i' \text{ incomparable}}} r_i r_{i'},
  \qquad
  C(A; c) \;:=\; \sum_{\substack{\{j, j'\} \subseteq J \\ j, j' \text{ incomparable}}} c_j c_{j'}.
\]

\begin{theorem}[Weighted Fractional Nested $0/1$-Matrix / Chain-Graph Editing Theorem]
\label{thm:nested-matrix}
For every finite $0/1$-matrix $A \in \{0, 1\}^{I \times J}$ and all nonnegative
weights $r : I \to \R_{\ge 0}$ and $c : J \to \R_{\ge 0}$,
\[
  \beta^*_{I_2}(A; r, c) \;=\; \beta^*(A; r, c) \;=\; \nu^*(A; r, c) \;\le\; \sqrt{R(A; r)\, C(A; c)}.
\]
\end{theorem}

The first equality $\beta^*_{I_2}(A; r, c) = \beta^*(A; r, c)$ (and its exact
integral counterpart $\beta_{I_2}(A; r, c) = \beta(A; r, c)$) is proved
constructively in Section~\ref{sec:nested} by an exact row-clipping theorem
(Theorem~\ref{thm:row-clipping}) that preserves every denominator grid
$\frac{1}{M}\Z \cap [0, 1]$, including $\{0, 1\}$; as a direct consequence,
weighted fractional nested-matrix equality holds \emph{unconditionally} for all
alternating cycles (Theorem~\ref{thm:equality-nested}). Theorem~\ref{thm:nested-matrix}
is sharp on $I_2 = \bigl(\begin{smallmatrix} 1 & 0 \\ 0 & 1 \end{smallmatrix}\bigr)$
whenever $r_1 = r_2$ and $c_1 = c_2$. Because its proof embeds $G_A$ inside a
$\vec{C}_3$-free comparability completion $\widehat{G}_A$, any unconditional
integral bound $\beta \le c_0\gamma$ transfers directly to integral chain-graph
editing as $\beta(A; r, c) \le 2c_0\sqrt{R(A; r)\,C(A; c)}$
(Corollary~\ref{cor:chain-graph-integral}), yielding
$\beta(A; r, c) \le \frac{32}{25}\sqrt{R(A; r)\,C(A; c)}$ unconditionally
via~\cite{Kurz2026PaperI} and showing that Conjecture~\ref{conj:css} implies the
integral counterpart (Problem~\ref{prob:nested-int}). It also sits in the
orthogonal regime to the bipartite digraph bound of Chen, Hou, and
Liu~\cite{CHL2026}, who study $4$-free bipartite digraphs with missing cross-edges.

Our next result shows that the clock-lift entropy method also yields an explicit
finite rational descent procedure directly inside the fractional feedback arc set
polytope, starting from the uniform cover $z \equiv 1/4$ without computing an
optimal cycle packing $y$.

\begin{theorem}[Direct Finite Rational Descent from $z \equiv 1/4$]
\label{thm:descent}
Let $G = (V, A)$ be a finite loopless $\vec{C}_3$-free oriented graph with
positive vertex weights $w : V \to \R_{> 0}$. Starting at the feasible cover
$z^{(0)} \equiv 1/4 \in (\Q \cap [0, 1])^A$, iterating shortest-arc truncation
and lifted forward-path dual projection terminates in finitely many steps at a
rational fractional feedback arc set $z \in (\Q \cap [0, 1])^A$ satisfying
$2\sum_{a \in A} c_a z_a \le \gamma(G, w)$.
\end{theorem}

For algorithmic computation, a companion compact distance-potential linear program
on $|A| + n(n - 1)$ variables and $n|A|$ structural inequalities with entries in
$\{-1, 0, +1\}$ computes $\beta^*(G, c)$ in strongly polynomial time and yields a
self-certifying optimal cycle packing supported on at most $|A| - |V| + \kappa$
simple directed cycles (Theorem~\ref{thm:strongly-poly}), with an immediate
consequence for incomplete Condorcet-$3$-cycle-free Kemeny rank
aggregation~\cite{Kemeny1959} (Corollary~\ref{cor:kemeny}).

Finally, we extend the clock-lift and torus entropy methods to arbitrary directed
girth $g \ge 4$ across \emph{all mixed cycle lengths simultaneously}. For integral
feedback arc sets in $m$-free digraphs (directed girth $g = m + 1$, $m \ge 3$),
Sullivan~\cite{Sullivan2006,Sullivan2008thesis} conjectured the sharp quadratic
bound
\[
  \beta(G) \;\le\; \frac{2}{(m+1)(m-2)}\gamma(G) \;=\; \frac{2}{g(g-3)}\gamma(G),
\]
attained on every directed $g$-cycle $\vec{C}_g$. Liang and Xu proved the linear
bound $\beta(G) \le \frac{1}{g-3}\gamma(G)$ for $g \ge 5$~\cite{LX2012} (along
with sharper constants at $g = 5, 6$~\cite{LX2013}), while Fox, Keevash, and
Sudakov~\cite{FKS2010} established the asymptotic quadratic order
$\beta(G) \le C\gamma(G)/g^2$. Olivares Vel\'azquez~\cite{Palomar2026mfree}
proved the integral constants $2/7$ ($g = 5$), $3/13$ ($g = 6$), and $4/25$
($g = 7$), and in~\cite{OlivaresVelazquez2026shortest} established
$\nu_g(G) \le \frac{2}{g(g-3)}\gamma(G)$ for unweighted packings restricted
solely to shortest cycles of length $g$. Theorem~\ref{thm:girth-g} and its
companions in Section~\ref{sec:girth} treat arbitrary mixed cycle lengths and
arbitrary nonnegative real vertex weights simultaneously.

\begin{theorem}[All-Girth Quadratic Fractional Sullivan Bounds]
\label{thm:girth-g}
Let $G = (V, A)$ be a finite loopless oriented graph of directed girth at least
$g \ge 4$ with nonnegative real vertex weights $w : V \to \R_{\ge 0}$. Set
$K := g - 3$ and $N := K(K+1)/2$.
\begin{enumerate}[label=\textup{(\alph*)}]
  \item \textup{(Single-layer bound.)} For all $g \ge 4$,
  \[
    \beta^*(G, w) \;\le\; \frac{1}{K\, 2^{1/K}}\,\gamma(G, w).
  \]
  \item \textup{(All-layer quadratic bound.)} For all $g \ge 4$,
  \[
    \beta^*(G, w) \;\le\; \frac{1}{U_K}\,\gamma(G, w) \;\le\; \frac{2e}{g(g-3)}\,\gamma(G, w),
    \qquad
    U_K \;:=\; N \left(\prod_{j=1}^K \frac{j!}{j^j}\right)^{1/N}.
  \]
  \item \textup{($(K+1)$-row shift refinement.)} For every $g \ge 5$ and
  $\theta \in (0, 1/2)$, setting $W_0 = K - \theta$, $W_r = K - r$
  ($1 \le r \le K-1$), $W_K = \theta$, and
  $\Phi(\theta) := \max_{u > 0}\bigl[\log\frac{1+u}{1+u/\theta} + u\log\frac{1+u}{u}\bigr]$,
  we have $\beta^*(G, w) \le \frac{1}{U_K^+(\theta)}\gamma(G, w)$ where
  \begin{multline*}
    U_K^+(\theta) \;:=\; N \exp\biggl(\frac{1}{N}\biggl[\sum_{j=1}^K \log(j!) - \theta\log K \\
    - \sum_{r=0}^K W_r \log W_r - (N - \theta)\Phi(\theta)\biggr]\biggr).
  \end{multline*}
  In particular, purely analytically:
  \begin{align*}
    g = 6:\ \beta^* \le \frac{2}{9}\gamma, \qquad
    g = 7:\ \beta^* \le \frac{50}{331}\gamma, \qquad
    g = 8:\ \beta^* \le \frac{20}{183}\gamma, \\
    g = 9:\ \beta^* \le \frac{100}{1209}\gamma, \qquad
    g = 10:\ \beta^* \le \frac{50}{771}\gamma.
  \end{align*}
\end{enumerate}
\end{theorem}

In Section~\ref{sec:girth}, we strengthen Theorem~\ref{thm:girth-g} in four
purely analytic / one-dimensional directions (with zero multi-dimensional simplex
subdivision):
\begin{itemize}
  \item \emph{Sharp asymmetric ordered-chain constant (Theorem~\ref{thm:thm-k}):}
  a $4$-line Gibbs variational proof establishes the exact sharp constant for a
  strictly ordered Markov chain with one weight $\theta > 0$ and remaining
  weights $1$; at an end position all Beta functions cancel identically to
  $K(\theta, 1^n) = n!(1 + n/\theta)^\theta$, superseding hazard-integral
  arguments at $n = 1$ and pairing with a recursive pivot lemma
  (Lemma~\ref{lem:recursive-pivot}).
  \item \emph{Two computer-free, zero-Beta girth-five proofs below $2/7$
  (Theorem~\ref{thm:g5-analytic}):} using only the $n = 1$ case
  $K(\theta, 1) = (1 + 1/\theta)^\theta$, a $15$-line calculation yields
  $\beta^*(G, w) \le \frac{200}{701}\gamma(G, w)$
  ($\frac{200}{701} \approx 0.285307 < \frac{2}{7}$),
  and a $7$-vertex slice-concavity argument sharpens this purely on paper to
  $\beta^*(G, w) \le \frac{125}{439}\gamma(G, w)$
  ($\frac{125}{439} \approx 0.284738 < \frac{2}{7}$).
  \item \emph{Per-row one-dimensional zero-simplex bounds for $g = 6, \dots, 10$
  (Theorem~\ref{thm:per-row-1d}):} combining Theorem~\ref{thm:thm-k},
  Lemma~\ref{lem:recursive-pivot}, and a per-row overlap certificate verified in
  one-dimensional rational arithmetic establishes
  $\beta^* \le \frac{100}{527}\gamma$ ($g = 6$, $< \frac{1}{5}$),
  $\frac{25}{189}\gamma$ ($g = 7$, $< \frac{1}{7}$),
  $\frac{25}{256}\gamma$ ($g = 8$, $< \frac{1}{10}$),
  $\frac{100}{1331}\gamma$ ($g = 9$), and $\frac{25}{417}\gamma$ ($g = 10$).
  \item \emph{Exact sharp Sullivan regimes across all girths $g \ge 4$
  (Lemma~\ref{lem:pos-primal-clock}, Theorem~\ref{thm:four-sharp-regimes}, and
  Theorem~\ref{thm:filtered-torus}):} every positive-weight host admits a
  strictly positive primal clock $z > 0$ on $A(\cC^*)$
  (Lemma~\ref{lem:pos-primal-clock}), and Theorem~\ref{thm:four-sharp-regimes}
  proves the \emph{exact sharp} bound $\frac{2}{g(g-3)}\gamma(G, w)$ across all
  mixed cycle lengths in four structural regimes: (a) any host whose optimal
  support admits a primal clock $\max z_e \le 1/g$, (b) any host with a
  chordless optimal (or length-minimal optimal) support, without any clock
  hypothesis, (c) every unweighted vertex-transitive oriented graph (including
  all unweighted circulants of any generating set, with a self-contained
  group-product proof), and (d) \emph{integrally}, every weighted oriented
  graph with a single feedback vertex ($G - r$ acyclic, all $g \ge 4$) and
  every weighted circular interval digraph of odd girth $g \ge 5$, alongside a
  filtered two-cut torus theorem for arbitrary optimal clocks
  (Theorem~\ref{thm:filtered-torus}).
\end{itemize}

In the integral and structural directions, Section~\ref{sec:gaps} proves an
exact integral $1/2$ bound for weighted oriented bipartite graphs
(Proposition~\ref{prop:bipartite}), establishes the exact minimum order ($n = 6$,
uniquely $\vec{K}_{3,3}^{\mathrm{match}}$ among prime saturated strongly
connected hosts, with $n \le 5$ LP-tight and \texttt{Gap8} $= \vec{K}_{4,4}^{\mathrm{match}}$
uniquely maximal among prime saturated strong hosts through $n \le 9$;
Proposition~\ref{prop:min-order-gap}), gives a
self-contained proof of an $\Omega(\log N)$ bipartite LP integrality gap, and
constructs a $9$-vertex $3$-partite oriented graph $B_3$ raising the binary-cut
lower bound to $c_{\mathrm{bin}} \ge \frac{\sqrt{10}}{6} \approx 0.527046$
(Theorem~\ref{thm:cbin}, with a $33$-vertex unweighted blow-up at $45/86$).
Section~\ref{sec:extensions} develops the full structural theory: the complete
unconditional all-cycle equality characterization for nonempty positive-weight
hosts, $2\beta^*(G, w) = \gamma(G, w) \iff (G, w) \in \mathcal{E}$, via General
Lemma~Q (Theorems~\ref{thm:equality-c4} and~\ref{thm:general-lemma-q}),
unconditional all-cycle equality for weighted nested $0/1$-matrices
(Theorem~\ref{thm:equality-nested}), general arc capacities and $M$-independent
quantitative stability, the sharp finite bound
$2\beta^*_{\ge 2}(F, w) \le \gamma(F, w) + \frac{1}{2}\sum_{u \in V(D_F)} w_u^2$
for all finite weighted bidirectional $\vec{C}_3$-free digraphs with digons and
the \emph{exact universal $1/2$ theorem} for all measurable bidirectional
$\vec{C}_3$-free digraphons (Theorems~\ref{thm:bidirectional-finite}
and~\ref{thm:digraphon}), and strongly polynomial computation with a Kemeny
rank-aggregation corollary.

\subsection{Geometric overview of the clock-lift and maximum-entropy mechanism}
\label{sec:intro-arch}

Why a clock, why two holes, and why entropy? Because every directed cycle in a
$\vec{C}_3$-free oriented graph has length at least four, the uniform cover
$z \equiv 1/4$ is always feasible, yet on a dense host with few holes its cost
$\frac{1}{4}c(A)$ can exceed $\frac{1}{2}\gamma(G, w)$ by an arbitrarily large
factor. Conversely, inductive binary cuts do charge holes directly, but
Theorem~\ref{thm:cbin} shows that a single cut can be forced to pay at least
$\frac{\sqrt{10}}{6} > \frac{1}{2}$ times the holes it separates. One might hope
to analyze a maximum-entropy packing of directed cycles directly on $G$, as
Olivares Vel\'azquez~\cite{OlivaresVelazquez2026shortest} did for $4$-cycles
alone; however, cycles of arbitrary mixed lengths share arcs in irregular
patterns, and splicing two cycles of different lengths at a pair of vertices
need not preserve simplicity or prevent chord shortcuts.

The key geometric idea is to let an optimal rational cover $z = d/M \in [0, 1]^A$
supply its own acyclic coordinate system. By optimality of $z$ and strict
positivity of arc capacities, every arc length $d_{uv}$ equals the shortest
$d$-path distance $\delta(u, v)$ in $G$, and every cycle $C$ carrying positive
mass in an optimal dual packing $y$ is \emph{tight} ($d(C) = M$), meaning that
every pair of vertices $u, v$ on $C$ satisfies the exact geodesic sum
$\delta(u, v) + \delta(v, u) = M$. Replicating the vertex set $V$ across $M$
clock layers $\{0, \dots, M - 1\}$ yields the cyclic clock lift $G_M$, whose
arcs partition cleanly into \emph{forward arcs} $A_{\mathrm{fwd}}$
($k + d_{uv} < M$) and \emph{wrapping arcs} $A_{\mathrm{wrap}}$
($k + d_{uv} \ge M$). Because every nonempty closed directed walk in $G$ has
$d$-length at least $M \ge 1$, the forward network $D = (U, A_{\mathrm{fwd}})$
is a finite acyclic digraph, even when $d$ contains zero-length arcs
(Figure~\ref{fig:clock-lift}).

\begin{figure}[t]
\centering

\begin{tikzpicture}[
  >=Stealth,
  font=\small,
  vnode/.style={
    circle, draw=navy, fill=navy, inner sep=0pt, minimum size=7.5pt, line width=1pt
  },
  fwdarc/.style={
    ->, draw=navy, line width=1.45pt, shorten >=2.5pt, shorten <=2.5pt
  },
  midseg/.style={
    ->, draw=navy, line width=1.35pt,
    decorate, decoration={snake, amplitude=1.35pt, segment length=7pt, post length=6pt},
    shorten >=2.5pt, shorten <=2.5pt
  },
  wraparc/.style={
    ->, draw=crimson, line width=1.4pt, shorten >=3pt, shorten <=3pt
  },
  holeleft/.style={
    draw=tealhole, line width=1.2pt, densely dashed, shorten >=3pt, shorten <=3pt
  },
  holeright/.style={
    draw=amberhole, line width=1.2pt, densely dashed, shorten >=3pt, shorten <=3pt
  },
  callout/.style={
    draw=slateline, fill=boxbg, rounded corners=3.5pt, line width=0.75pt,
    inner sep=6.5pt, text width=6.35cm, minimum height=3.25cm, align=left, font=\footnotesize
  }
]

\foreach \x/\lbl in {1.1/{k_x}, 4.3/{k_o}, 9.1/{k_i}, 12.3/{k_t}} {
  \fill[slatebg, rounded corners=3pt] (\x-0.60, 2.18) rectangle (\x+0.60, 5.42);
  \draw[slateline, dashed, line width=0.6pt] (\x, 2.24) -- (\x, 5.36);
  \node[font=\footnotesize\bfseries, text=navy] at (\x, 5.64) {Layer $\lbl$};
}

\node[font=\large, text=mutedgray] at (6.7, 5.64) {$\cdots$};

\draw[->, draw=mutedgray, line width=0.95pt] (0.50, 6.18) -- (12.90, 6.18);
\node[font=\footnotesize\bfseries, text=navy, fill=white, inner sep=3pt] at (6.70, 6.18)
  {Cyclic clock lift $G_M$ on $V \times \{0, 1, \dots, M-1\}$ \quad (forward DAG $D$: $k + d_{uv} < M$)};

\node[vnode] (x) at (1.1, 3.12) {};
\node[vnode] (o) at (4.3, 3.12) {};
\node[vnode] (i) at (9.1, 3.12) {};
\node[vnode] (t) at (12.3, 3.12) {};

\node[font=\footnotesize, text=navy, fill=white, inner sep=1.5pt, anchor=east] at (0.44, 3.12) {$x = \bar{x}_{k_x}$};
\node[font=\footnotesize, text=navy, fill=slatebg, inner sep=1.5pt, anchor=north east] at (4.24, 2.92) {$o = \bar{o}_{k_o}$};
\node[font=\footnotesize, text=navy, fill=slatebg, inner sep=1.5pt, anchor=north] at (9.10, 2.90) {$i = \bar{i}_{k_i}$};
\node[font=\footnotesize, text=navy, fill=white, inner sep=1.5pt, anchor=west] at (12.96, 3.12) {$t = \bar{t}_{k_t}$};

\draw[fwdarc] (x) -- node[above=3pt, font=\scriptsize, text=navy] {first arc ($c_{xo}$)} (o);
\draw[midseg] (o) -- node[above=3pt, font=\scriptsize, text=navy, fill=white, inner sep=1pt] {middle segment $o \rightsquigarrow i$ (length $\ge 1$)} (i);
\draw[fwdarc] (i) -- node[above=3pt, font=\scriptsize, text=navy] {last arc ($c_{it}$)} (t);

\draw[holeleft] (x.north east) .. controls (2.2, 4.78) and (8.0, 4.78) .. (i.north)
  node[pos=0.28, fill=white, inner sep=2pt, font=\scriptsize\bfseries, text=tealhole]
  {left witness hole $(x, i) \in \mathcal{H}$};

\draw[holeright] (o.north) .. controls (5.4, 5.42) and (11.1, 5.42) .. (t.north west)
  node[pos=0.73, fill=white, inner sep=2pt, font=\scriptsize\bfseries, text=amberhole]
  {right witness hole $(o, t) \in \mathcal{H}$};

\draw[->, draw=amberhole!75, densely dotted, line width=1.0pt]
  (t.south west) .. controls (11.1, 1.78) and (5.5, 1.78) .. (o.south east)
  node[pos=0.58, fill=white, inner sep=1.5pt, font=\scriptsize, text=amberhole!90!black]
  {reverse arc $\bar{t}\to\bar{o}$ would wrap onto $o$ (forbidden shortcut)};

\draw[wraparc] (t.south) .. controls (11.9, 0.56) and (1.5, 0.56) .. (x.south)
  node[pos=0.50, fill=white, inner sep=2pt, font=\scriptsize\bfseries, text=crimson]
  {wrapping closing arc $t \to x \in A_{\mathrm{wrap}}$ \quad ($k_t + d_{\bar{t}\bar{x}} = M + k_x \ge M$, uncapped)};

\node[callout, anchor=north west] at (-0.25, 0.14) {%
  \textbf{\color{navy}1. Dual Hole Witnesses (Step 11).}\\[3pt]
  For a shortcut-free $P = (x \to o \rightsquigarrow i \to t)$:
  \begin{itemize}[leftmargin=1.1em, itemsep=2pt, topsep=3pt, parsep=0pt]
    \item Forward chord $\bar{o}\!\to\!\bar{t}$ or $\bar{x}\!\to\!\bar{i}$ creates a directed triangle in $G$.
    \item Reverse arc $\bar{t}\!\to\!\bar{o}$ or $\bar{i}\!\to\!\bar{x}$ has $d=\delta$, so it wraps to close a proper subpath of $P$.
  \end{itemize}
};

\node[callout, anchor=north east] at (13.85, 0.14) {%
  \textbf{\color{navy}2. Capacity Regrouping \& Entropy Slack (Steps 12--19).}\\[3pt]
  Each tight hole $\{u,v\}$ appears in $\mathcal{H}$ at most $(M{-}\delta(u,v))+(M{-}\delta(v,u))=M$ times, giving $h \le M\gamma_z \le M\gamma$. Product regrouping $c_{OT}c_{XI}=c_{XO}c_{IT}$ plus max-entropy splicing yields
  \[
    h - 2m = D_0 + D_1 + \Lambda_1 + \Lambda_2 \ge 0.
  \]
};

\end{tikzpicture}

\caption{Schematic of the cyclic clock lift $G_M$, forward DAG $D$, and dual
hole-witness mechanism (consecutive vertices may share a clock layer when
$d_{uv} = 0$). A tight cycle of $G$ unrolls into a simple forward path
$P = (x \to o \rightsquigarrow i \to t)$ in $D$, closed by a single uncapped
wrapping arc $t \to x \in A_{\mathrm{wrap}}$. On a lexicographic maximum-entropy
packing $q$, $\vec{C}_3$-freeness forbids forward chords $\bar{o} \to \bar{t}$
and $\bar{x} \to \bar{i}$, while shortcut-freeness and shortest-arc optimality
forbid reverse chords $\bar{t} \to \bar{o}$ and $\bar{i} \to \bar{x}$, forcing
both witness pairs $(o, t)$ and $(x, i)$ to project to holes of $G$.}
\label{fig:clock-lift}
\end{figure}

Unrolling each packed tight cycle $C$ from all $M$ starting layers wraps around
$M$ exactly once per rotation; deleting that unique wrapping arc yields $M$
distinct admissible forward paths $P = (x \to o \rightsquigarrow i \to t)$ in
$D$ of length at least $3$ forward arcs, producing a feasible forward-path
packing of mass $M\nu^*(G, w)$ under capacities $c_{u_k v_\ell} = w_u w_v$
(leaving wrapping arcs uncapped). Rather than keeping this lifted cycle packing,
we relax to the full polytope $\mathcal{Q}$ of admissible forward-path packings
in $D$ and pick the unique packing $q \in \mathcal{Q}$ that lexicographically
maximizes total mass $m \ge M\nu^*(G, w)$, minimizes weighted arc count
$\sum |P| q_P$, and maximizes Shannon entropy $-\sum q_P \log q_P$. Three
phenomena then lock together:
\begin{enumerate}[label=(\arabic*)]
  \item \emph{Dual hole witnesses and exact $M$-slot counting.} For every
  positive path $P = (x \to o \rightsquigarrow i \to t)$, the base vertices
  $\bar{x}, \bar{o}, \bar{i}, \bar{t}$ are distinct and lie on a tight simple
  cycle. Any forward chord $\bar{o} \to \bar{t}$ or $\bar{x} \to \bar{i}$ closes
  a directed triangle with the closing two-step path
  $\bar{i} \to \bar{t} \to \bar{x} \to \bar{o}$, while any reverse chord
  $\bar{t} \to \bar{o}$ or $\bar{i} \to \bar{x}$ has length
  $M - \delta(\bar{o}, \bar{t})$ or $M - \delta(\bar{x}, \bar{i})$ by
  shortest-arc optimality and therefore lifts to a wrapping arc closing a proper
  subpath of $P$, contradicting arc-count minimality. Thus both $(o, t)$ and
  $(x, i)$ project to holes of $G$. Moreover, every witness $(u_k, v_\ell)$ has
  fixed layer separation $\ell - k = \delta(u, v)$, allowing at most
  $M - \delta(u, v)$ lifted copies in orientation $(u, v)$ and $M - \delta(v, u)$
  in orientation $(v, u)$. Since $\delta(u, v) + \delta(v, u) = M$, both
  orientations together occupy at most $M$ slots per tight hole, capping the
  total witness capacity at $h \le M\gamma_z(G, w) \le M\gamma(G, w)$.

  \item \emph{DAG splicing, conditional independence, and kernel coupling.}
  Because $D$ is acyclic, any two admissible paths passing through the same
  lifted pair $(u, v)$ can exchange their internal forward segments
  $u \rightsquigarrow v$ without creating a cycle, violating any forward arc
  capacity, or changing mass or total arc count. Entropy maximality forces the
  internal segment to be conditionally independent of the exterior given $(u, v)$.
  This yields both single-class conditional independences
  $X \perp I \mid (O, T)$ and $T \perp O \mid (X, I)$, and forces the first-arc
  and last-arc transition kernels $p^+_{u, v}, p^-_{u, v}$ of the segment
  $u \rightsquigarrow v$ to agree identically across left-witness ($XI$) and
  right-witness ($OT$) roles whenever $(u, v)$ is used in both roles.

  \item \emph{Product regrouping and the seven-term slack identity.} Applying
  $\log r \le r - 1$ to each witnessed lifted pair $(u, v) \in \cH$ with
  combined mass $N(u, v) = R(u, v) + L(u, v)$ ($\sum N = 2m$) gives
  $h - 2m = D_0 + m\,\E[\log\frac{c_{OT} c_{XI}}{N(O,T) N(X,I)}]$ with
  $D_0 \ge 0$. The exact product factorization of vertex weights then trades the
  two hole capacities for the first and last forward arc capacities:
  \[
    c_{OT}\, c_{XI} \;=\; (w_O w_T)(w_X w_I) \;=\; (w_X w_O)(w_I w_T) \;=\; c_{XO}\, c_{IT}.
  \]
  Splitting the resulting logarithm separates three nonnegative pieces: the
  arc-capacity deficit $D_1 = m\,\E[\log\frac{c_{XO}c_{IT}}{b(XO)b(IT)}] \ge 0$;
  the conditional-independence sum
  $\Lambda_1 = m[I(T; I \mid X, O) + I(X; O \mid I, T)] \ge 0$; and the
  double-use Jensen comparison $\Lambda_2 = \Lambda_2^+ + \Lambda_2^- \ge 0$,
  which leverages the disjointness of first-arc and second-arc positions (and
  last-arc and penultimate-arc positions) together with the shared kernels
  $p^\pm_{u, v}$. Adding the three budget slacks
  $M(\gamma - \gamma_z) + (M\gamma_z - h) + 2(m - M\beta^*)$ produces the exact
  seven-term identity~\eqref{eq:seven-term}, from which $2\beta^* \le \gamma$,
  active-support repricing (Theorem~\ref{thm:support-refinement}), and
  $M$-independent stability (Theorem~\ref{thm:stability}) all follow directly.
\end{enumerate}

To make the geometry concrete, consider unit $\vec{C}_4$ with optimal cover
$z \equiv 1/4$ ($M = 4$): the four rotations of $\vec{C}_4$ unroll into four
$3$-arc forward paths in $D$ of mass $m = 4$, witnessing $4$ lifted copies of
each of the two diagonal holes (total witness weight $h = 8 = 4\gamma$) with
every one of the seven slack terms in~\eqref{eq:seven-term} equal to zero. By
contrast, on the unit-weight $9$-vertex graph $B_3$ ($M = 2$, $\beta^* = 3$,
$\gamma = 12$), active-support repricing narrows the hole budget strictly at
every step, $6 = 2\beta^* < \widehat{B}_{y,z}(w) = 7 < B_{y,z}(w) = 8 < \gamma_z(w) = 12$
(Remark~\ref{rem:active-dist}), while at optimized weights
$(1, \sqrt{2/5}, \sqrt{2/5})$ every nonempty proper binary cut of $B_3$ incurs
ratio at least $\sqrt{10}/6 > 1/2$ (Theorem~\ref{thm:cbin}), illustrating how
the clock-lift inequalities bypass the binary-cut barrier.

Finally, the exact same lifted architecture drives both major generalizations in
this paper:
\begin{itemize}
  \item \emph{Bidirectional $\vec{C}_3$-free digraphs with digons
  (Theorems~\ref{thm:bidirectional-finite} and~\ref{thm:digraphon}):} replacing
  every $2$-cycle by a $4$-step doubled digon $u \to v \to u \to v \to u$ with
  separate directed capacities $c_{uv}$ on each direction and an even clock $L$
  allows witness pairs with repeated base projections $(u, u)$ at digon-incident
  vertices; every such witness corresponds to a nonempty return walk of length
  at least $L/2$, occupying at most $L/2$ lifted slots and paying the exact
  sharp diagonal cost $\frac{1}{2}w_u^2$ (which vanishes as $O(1/n)$ in the
  digraphon limit, closing the bidirectional digraphon bound at exact $1/2$).
  \item \emph{Higher directed girth $g \ge 5$ (Section~\ref{sec:girth}):}
  every admissible forward path now has length $\ell \ge g - 1$, creating a
  triangular array of $N = (g-3)(g-2)/2$ cells (spanning $g(g-3)/2$ hole-witness
  pairs $(X_r, Y_s)$) along each path whose conditional Markov-chain structure
  is governed by the exact ordered-chain constant
  $K(\theta, 1^n) = n!(1 + n/\theta)^\theta$, while integrating two cuts over
  the subdivided primal clock torus retains capacity on wrapping arcs and
  recovers the sharp Sullivan bound $\frac{2}{g(g-3)}\gamma$ on all balanced
  primal-clock hosts ($\max_e z_e \le 1/g$).
\end{itemize}

\begin{table}[t]
\centering
\scriptsize
\renewcommand{\arraystretch}{1.12}
\setlength{\tabcolsep}{1.5pt}
\begin{tabular}{@{}llll@{}}
\toprule
Result & Setting & Constant & Reference \\
\midrule
\multicolumn{4}{@{}l}{\emph{Integral feedback arc sets: upper bounds on $\beta / \gamma$}} \\
Integral $\beta \le \gamma$ & $g \ge 4$, all $(G, w)$ & $1$ & Chudnovsky--Seymour--Sullivan~\cite{CSS2008} \\
Integral $\beta \le 0.88\gamma$ & $g \ge 4$, all $(G, w)$ & $0.88$ & Dunkum--Hamburger--P\'or~\cite{DHP2011} \\
Integral $\beta \le 0.8616\gamma$ & $g \ge 4$, all $(G, w)$ & $0.8616$ & Chen--Karson--Liu--Shen~\cite{CKLS2015} \\
Integral $\beta \le \frac{5}{6}\gamma$ & $g \ge 4$, all $(G, w)$ & $5/6 \approx 0.8333$ & Olivares Vel\'azquez~\cite{OlivaresVelazquez2026} \\
Integral $\beta \le \frac{1037}{1250}\gamma$ & $g \ge 4$, all $(G, w)$ & $0.8296$ & Umaru~\cite{Umaru2026} \\
Integral $\beta \le \frac{2+\sqrt{22}}{9}\gamma$ & $g \ge 4$, all $(G, w)$ & $\approx 0.7434$ & Peng--Wu~\cite{PW2026css} \\
Integral $\beta \le \frac{173}{246}\gamma$ & $g \ge 4$, all $(G, w)$ & $\approx 0.7033$ & Benenson~\cite{Benenson2026} \\
Integral $\beta \le \frac{7}{10}\gamma$ & $g \ge 4$, all $(G, w)$ & $7/10 = 0.70$ & Ren~\cite{Ren2026} \\
Integral $\beta \le \frac{2}{3}\gamma,\; \frac{16}{25}\gamma$ & $g \ge 4$, all $(G, w)$ & $2/3,\; 16/25 = 0.64$ & Kurz~\cite{Kurz2026PaperI} \\
Integral $m$-free ($g=5,6,7$) & $g = 5, 6, 7$ & $2/7,\; 3/13,\; 4/25$ & Olivares Vel\'azquez~\cite{Palomar2026mfree} \\
\textbf{Integral LP-tight (incl.\ $n \le 5$)} & $g \ge 4$, $\beta = \beta^*$ & $\mathbf{1/2}$ \textbf{(sharp)} & \textbf{Cor.~\ref{cor:lp-tight}, Prop.~\ref{prop:min-order-gap}} \\
\textbf{Integral bipartite $\beta \le \gamma/2$} & bipartite $(G, w)$ & $\sqrt{H_{XX}H_{YY}} \le \gamma/2$ & \textbf{Proposition~\ref{prop:bipartite}} \\
\textbf{Integral chain-graph editing} & all $(A, r, c)$ & $(32/25)\sqrt{RC}$ & \textbf{Corollary~\ref{cor:chain-graph-integral}} \\
\midrule
\multicolumn{4}{@{}l}{\emph{Fractional feedback arc sets and cycle packings}} \\
Shortest-cycle $\nu_g$ & $g \ge 4$, unwt.\ len $g$ & $2/(g(g-3))$ ($1/2$ at $4$) & Olivares Vel\'azquez~\cite{OlivaresVelazquez2026shortest} \\
\textbf{Fractional $\beta^* = \nu^* \le \gamma/2$} & $g \ge 4$, all $(G, w)$ & $\mathbf{1/2}$ \textbf{(sharp)} & \textbf{Theorem~\ref{thm:frac-css}} \\
\textbf{Global ceiling $\beta^* \le P(w)/6$} & $g \ge 4$, all $(G, w)$ & $\mathbf{1/6}$ \textbf{(sharp)} & \textbf{Corollary~\ref{cor:turan-ceiling}} \\
\textbf{Bidirectional (with digons)} & finite ($+Q/2$), kernels & $\mathbf{1/2}$ \textbf{(exact sharp)} & \textbf{Thms.~\ref{thm:bidirectional-finite}, \ref{thm:digraphon}} \\
\textbf{Fractional nested matrix} & all $(A, r, c)$ & $\beta^*_{I_2} = \beta^* \le \sqrt{RC}$ & \textbf{Thms.~\ref{thm:nested-matrix}, \ref{thm:row-clipping}} \\
\textbf{Computer-free girth $5$} & $g \ge 5$, mixed lengths & $200/701;\; 125/439 < 2/7$ & \textbf{Theorem~\ref{thm:g5-analytic}} \\
\textbf{1D zero-simplex $g = 6..10$} & $g = 6..10$, mixed & $100/527, \dots, 25/417$ & \textbf{Theorem~\ref{thm:per-row-1d}} \\
\textbf{All-girth closed form} & $g \ge 4$, mixed lengths & $2e/(g(g-3))$ & \textbf{Theorem~\ref{thm:girth-g}(b)} \\
\textbf{Exact sharp Sullivan ($g \ge 4$)} & bal.\ primal/chord./VT/CI & $\mathbf{2/(g(g-3))}$ \textbf{(sharp)} & \textbf{Theorem~\ref{thm:four-sharp-regimes}} \\
\midrule
\multicolumn{4}{@{}l}{\emph{Single-step binary-cut constant $c_{\mathrm{bin}}$ (not a feedback-arc ratio)}} \\
Binary-cut lower bound & $g \ge 4$, five-clique & $\sqrt{(3+\sqrt{3})/18} \approx 0.5127$ & Peng--Wu~\cite{PW2026reed} \\
Binary-cut upper bound & $g \ge 4$, all $(G, w)$ & $c_{\mathrm{bin}} \le 2/3$ & Kurz~\cite{Kurz2026PaperI} \\
\textbf{Binary-cut lower bound} & $g \ge 4$, $9$v $3$-partite $B_3$ & $\sqrt{10}/6 \approx 0.5270$ & \textbf{Theorem~\ref{thm:cbin}} \\
\bottomrule
\end{tabular}
\caption{Summary of integral feedback-arc bounds, fractional feedback-arc bounds,
and single-step binary-cut bounds in oriented graphs of directed girth $g \ge 4$
(and bidirectional $\vec{C}_3$-free digraphs/digraphons). All unweighted integral
upper bounds extend automatically to arbitrary nonnegative real vertex weights
$(G, w)$ via transitive blow-ups (Section~\ref{sec:intro}). An integral upper
bound implies the corresponding fractional bound, but not conversely. See
Section~\ref{sec:formalization} (Table~\ref{tab:lean-scope}) for the exact
Lean~4.37.0 formalization boundary.}
\label{tab:summary}
\end{table}

\paragraph{Organization.}
Section~\ref{sec:proof-main} gives the self-contained proof of
Theorem~\ref{thm:frac-css}. Section~\ref{sec:support} establishes the
active-support refinement (Theorem~\ref{thm:support-refinement}) and
Corollary~\ref{cor:lp-tight}. Section~\ref{sec:nested} proves
Theorem~\ref{thm:nested-matrix}, the exact row-clipping equivalence
(Theorem~\ref{thm:row-clipping}), and the integral chain-graph editing transfer
(Corollary~\ref{cor:chain-graph-integral}). Section~\ref{sec:descent} proves
Theorem~\ref{thm:descent}. Section~\ref{sec:girth} develops the higher-girth
theory (Theorems~\ref{thm:girth-g} through~\ref{thm:four-sharp-regimes}).
Section~\ref{sec:gaps} treats bipartite graphs, minimum-order and asymptotic
integrality gaps (Proposition~\ref{prop:min-order-gap}), and the $B_3$
binary-cut lower bound (Theorem~\ref{thm:cbin}). Section~\ref{sec:extensions}
develops the complete unconditional all-cycle equality characterization via
General Lemma~Q (Theorems~\ref{thm:equality-c4} and~\ref{thm:general-lemma-q}),
Corollary~\ref{cor:turan-ceiling}, unconditional nested-matrix equality, general
capacities and stability, exact $1/2$ for bidirectional $\vec{C}_3$-free digraphs
and measurable digraphons (Theorems~\ref{thm:bidirectional-finite}
and~\ref{thm:digraphon}), strongly polynomial computation with a Kemeny
rank-aggregation corollary (Corollary~\ref{cor:kemeny}), and open problems.
Section~\ref{sec:formalization} documents the Lean~4.37.0 formalization ($25$
kernel-verified flagship declarations across $18$ \texttt{module} files) and
computational verification.

\section{Optimal Clock Lifting and Path-Entropy Proof}
\label{sec:proof-main}

This section gives a self-contained proof of Theorem~\ref{thm:frac-css}. All
logarithms are natural, with the standard continuity convention $0 \log 0 = 0$.
Within Section~\ref{sec:proof-main}, we reserve $k, \ell \in \{0, \dots, M-1\}$
for clock layers, $a$ for directed arcs, $s(a)$ and $t(a)$ for first-arc and
last-arc loads, and $D_0, D_1, \Lambda_1, \Lambda_2$ for entropy and slack
quantities.

\subsection{Steps 1--6: Rational optimal clock and shortest-arc optimality}

\paragraph{Step 1 (Deletion of zero-weight vertices).}
Delete all vertices $v \in V$ with $w_v = 0$. Any simple directed cycle passing
through a deleted vertex uses an arc of capacity $0$, so deleting zero-weight
vertices changes neither $\nu^*(G, w)$ nor $\gamma(G, w)$; conversely, any
fractional feedback arc set on the induced subgraph $G^+$ on $\{v : w_v > 0\}$
extends to $G$ with identical cost by setting $z_a = 1$ on every arc incident to
a zero-weight vertex. Henceforth assume $w_v > 0$ for all $v \in V$, so every
arc capacity $c_{uv} = w_u w_v$ is strictly positive. If $\nu^*(G, w) = 0$, then
$G^+$ is acyclic (any directed cycle would support positive packing mass), so
$z \equiv 0$ on $G^+$ (extended by $1$ on deleted arcs) is an optimal rational
cover of cost $0 \le \frac{1}{2}\gamma(G, w)$. Henceforth assume
$\nu^*(G, w) = \beta^*(G, w) > 0$.

\paragraph{Step 2 (Rational optimal cover in $[0, 1]^A$).}
Replacing any feasible fractional feedback arc set $z \in \R_{\ge 0}^A$ by
$\min(z, 1)$ does not increase $\sum_{a \in A} c_a z_a$ and preserves
feasibility: any cycle $C$ containing a truncated arc automatically satisfies
$\sum_{a \in C} \min(z_a, 1) \ge 1$, while any other cycle has unchanged weight.
Thus $\beta^*(G, w)$ is the minimum of the linear functional
$z \mapsto \sum_{a \in A} c_a z_a$ over the nonempty compact polytope
\[
  \mathcal{Z} \;:=\; \bigl\{z \in [0, 1]^A : z(C) \ge 1 \text{ for all } C \in \cC(G)\bigr\}.
\]
Because every defining inequality of $\mathcal{Z}$ has integer coefficients,
every extreme point of $\mathcal{Z}$ is rational (even when the vertex weights
$w_v$ are irrational real numbers). Choose a rational optimal extreme point
$z^* \in \mathcal{Z} \cap \Q^A$ and let $M \in \Z_{\ge 1}$ be a common positive
denominator of its coordinates. Set $d_a := M z^*_a \in \{0, 1, \dots, M\}$ for
each $a \in A$, and write $d(W) := \sum_{a \in W} d_a$ for any directed walk $W$.

\paragraph{Step 3 (Closed walks of length $M$ are simple cycles).}
Every nonempty closed directed walk $W$ in $G$ decomposes into simple directed
cycles, each of $d$-length at least $M$, so $d(W) \ge M$. If $W$ is not a simple
cycle, it repeats a vertex and therefore splits into two nonempty closed directed
walks, giving $d(W) \ge 2M > M$. Consequently, every nonempty closed directed
walk of $d$-length exactly $M$ is a simple directed cycle. Zero-length arcs
($d_a = 0$) cause no obstruction because the lower bound $M \ge 1$ applies to
every nonempty closed walk.

\paragraph{Step 4 (Complementary slackness).}
Let $y \in \R_{\ge 0}^{\cC(G)}$ be an optimal fractional cycle packing with arc
loads $f_a := \sum_{C \ni a} y_C \le c_a$ and total mass
$\sum_C y_C = \nu^*(G, w) = \beta^*(G, w)$. Then
\[
  M\nu^*(G, w) \;=\; \sum_{C \in \cC(G)} M y_C \;\le\; \sum_{C \in \cC(G)} d(C) y_C \;=\; \sum_{a \in A} d_a f_a \;\le\; \sum_{a \in A} d_a c_a \;=\; M\beta^*(G, w).
\]
Equality holds throughout, so every cycle $C$ with $y_C > 0$ is \emph{tight}
(meaning $d(C) = M$), and $f_a = c_a$ whenever $d_a > 0$.

\paragraph{Step 5 (Geodesics on tight cycles).}
For any ordered pair $(u, v) \in V \times V$, let
$\delta(u, v) \in \Z_{\ge 0} \cup \{\infty\}$ be the minimum $d$-length of a
directed walk from $u$ to $v$ in $G$. If $u, v$ are distinct vertices on a tight
cycle $C$ ($d(C) = M$) with oriented arc-segments $C_{u \to v}$ of length $s$
and $C_{v \to u}$ of length $M - s$, then any directed walk $Q$ from $u$ to $v$
concatenates with $C_{v \to u}$ to form a nonempty closed walk, so
$d(Q) + (M - s) \ge M$ by Step~3, i.e., $d(Q) \ge s$. Thus $\delta(u, v) = s$
and $\delta(v, u) = M - s$, so $\delta(u, v) + \delta(v, u) = M$, and
$\delta(u, v)$ depends only on $d$ (not on which tight cycle contains $u, v$).

\paragraph{Step 6 (Shortest-arc condition for every arc).}
We claim that every arc $uv \in A$ satisfies $d_{uv} = \delta(u, v)$ (including
arcs with $f_{uv} = 0$). Suppose for contradiction that $d_{uv} > \delta(u, v)$
for some $uv \in A$, and let $Q$ be a directed walk from $u$ to $v$ with
$d(Q) = \delta(u, v) < d_{uv}$. Then $Q$ cannot use the arc $uv$. Lowering
$d_{uv}$ to $\delta(u, v)$ keeps $d_{uv} \in [0, M]$ and preserves feasibility on
every simple cycle $C$: if $uv \notin C$ its weight is unchanged, while if
$uv \in C$ its new weight equals the old $d$-length of the nonempty closed walk
obtained by replacing $uv$ with $Q$ in $C$, which is at least $M$ by Step~3
(regardless of how $Q$ intersects $C$). Since $c_{uv} = w_u w_v > 0$, lowering
$z^*_{uv}$ to $\delta(u, v)/M$ strictly decreases $\sum_{a \in A} c_a z_a$,
contradicting optimality of $z^*$.

\subsection{Steps 7--10: The \texorpdfstring{$M$}{M}-layer clock lift and maximum-entropy path packing}

\paragraph{Step 7 (The cyclic lift $G_M$, forward DAG $D$, and wrapping relation $A_{\mathrm{wrap}}$).}
Form the lifted vertex set $U := V \times \{0, 1, \dots, M-1\}$, assigning each
lifted copy $u_k := (u, k)$ the weight $w_{u_k} := w_u$. The \emph{cyclic clock
lift} $G_M$ on $U$ has, for each original arc $uv \in A$ and each layer
$k \in \{0, \dots, M-1\}$, the lifted arc
\[
  u_k \longrightarrow v_{(k + d_{uv}) \bmod M}.
\]
Because $0 \le k \le M-1$ and $0 \le d_{uv} \le M$, we have
$0 \le k + d_{uv} \le 2M - 1$, so the sum wraps around $M$ at most once.
Partition the arcs of $G_M$ into the \emph{forward arcs} $A_{\mathrm{fwd}}$
($k + d_{uv} < M$, going from $u_k$ to $v_{k + d_{uv}}$) and the \emph{wrapping
arcs} $A_{\mathrm{wrap}}$ ($k + d_{uv} \ge M$, going from $u_k$ to
$v_{k + d_{uv} - M}$). Let $D := (U, A_{\mathrm{fwd}})$ be the digraph formed by
the forward arcs alone.

We claim $D$ is acyclic. Along any forward arc $u_k \to v_\ell$, we have
$\ell = k + d_{uv} \ge k$. Therefore every directed cycle in $D$ must stay within
a single clock layer $k$, so every arc along it satisfies $d_{uv} = 0$.
Projecting that cycle to $G$ gives a nonempty closed directed walk of $d$-length
$0$, contradicting Step~3 ($M \ge 1$). Thus $D$ is a finite DAG (even when $d$
has zero-length arcs and when $d_{uv} = M$, which always belongs to
$A_{\mathrm{wrap}}$ as $u_k \to v_k$).

\paragraph{Step 8 (Admissible forward paths).}
Call a directed forward path
$P = (v^{(0)}_{k_0}, v^{(1)}_{k_1}, \dots, v^{(r)}_{k_r})$ in $D$
\emph{admissible} if $r \ge 1$ and its terminal vertex $v^{(r)}_{k_r}$ has a
wrapping arc $v^{(r)}_{k_r} \to v^{(0)}_{k_0} \in A_{\mathrm{wrap}}$ back to its
initial vertex. Write $|P| := r$ for the number of forward arcs of $P$, and let
$\cP$ be the finite set of all admissible forward paths in $D$.

For every $P \in \cP$, telescoping the forward layer increments yields
$k_r - k_0 = \sum_{j=0}^{r-1} d_{v^{(j)} v^{(j+1)}}$, whereas the closing
wrapping arc $v^{(r)}_{k_r} \to v^{(0)}_{k_0} \in A_{\mathrm{wrap}}$ satisfies
$k_r + d_{v^{(r)} v^{(0)}} = M + k_0$ (including the case $k_r = k_0$ with
$d_{v^{(r)} v^{(0)}} = M$). Hence the projected closed walk
$(v^{(0)}, v^{(1)}, \dots, v^{(r)}, v^{(0)})$ in $G$ has $d$-length
\[
  (k_r - k_0) + (M + k_0 - k_r) \;=\; M.
\]
By Step~3, this projection is a simple directed cycle in $G$. In particular, no
two vertices of $P$ share the same base vertex in $V$. Because $G$ is loopless,
oriented, and $\vec{C}_3$-free, every simple cycle in $G$ has at least $4$
vertices; therefore every $P \in \cP$ has length $|P| = r \ge 3$ forward arcs
(at least $4$ vertices).

\paragraph{Step 9 (Capacity-preserving lift of the optimal cycle packing).}
Equip each forward arc $a = u_k \to v_\ell \in A_{\mathrm{fwd}}$ with capacity
$c_a := w_u w_v$ (putting no capacity constraint on $A_{\mathrm{wrap}}$). Take
any tight cycle $C = (u^{(0)}, u^{(1)}, \dots, u^{(L-1)})$ with $y_C > 0$
($d(C) = M$) and any starting layer $k \in \{0, \dots, M-1\}$. Follow the lifted
arcs of $C$ in $G_M$ starting from $u^{(0)}_k$. After traversing all $L$ arcs of
$C$, the layer index changes by $+M - M \cdot (\#\text{wraps})$ and returns to
$k$, so \emph{exactly one} arc of $C$ belongs to $A_{\mathrm{wrap}}$ during this
circuit (regardless of any arcs with $d_a = 0$ or $d_a = M$). Deleting that
unique wrapping arc produces an admissible forward path $P_{C, k} \in \cP$ whose
projection is $C$.

Distinct pairs $(C, k)$ produce distinct lifted paths $P_{C, k}$: the base cycle
$C$ is recovered from the projection of $P_{C, k}$, and the starting layer $k$ at
$u^{(0)}$ is uniquely determined by the clock layer of the unique vertex of
$P_{C, k}$ projecting to $u^{(0)}$. Moreover, for any fixed arc $a = uv \in C$,
as $k$ runs over $\{0, \dots, M-1\}$, the layer at $u$ is
$k + \mathrm{const} \pmod M$, which is a bijection on $\{0, \dots, M-1\}$. Since
$C$ is simple, when $d_{uv} < M$ each forward copy $u_\ell \to v_{\ell + d_{uv}}$
of $a$ appears in \emph{exactly one} of the $M$ paths
$P_{C, 0}, \dots, P_{C, M-1}$ (namely the unique rotation placing $u$ at layer
$\ell$), whereas when $d_{uv} = M$ there are zero forward copies of $a$.
Assigning mass $y_C$ to each $P_{C, k}$ therefore gives a feasible forward-path
packing on $D$ whose load on every forward copy of $a \in A$ is at most
$f_a \le c_a$, and whose total mass is
\[
  \sum_{C \in \cC(G)} \sum_{k=0}^{M-1} y_C \;=\; M \nu^*(G, w).
\]

\paragraph{Step 10 (Lexicographic maximum-entropy optimizer).}
Consider the polytope of feasible forward-path packings
\[
  \mathcal{Q} \;:=\; \Bigl\{q \in \R_{\ge 0}^{\cP} : \forall a \in A_{\mathrm{fwd}},\ b_q(a) := \sum_{P \in \cP : a \in P} q_P \le c_a\Bigr\}.
\]
Since $\cP$ is finite and every $P \in \cP$ contains a forward arc of finite
capacity, $\mathcal{Q}$ is a nonempty compact polytope containing the lift from
Step~9. Choose $q \in \mathcal{Q}$ lexicographically by:
\begin{enumerate}[label=(\roman*)]
  \item maximizing total mass $m := \sum_{P \in \cP} q_P$ (so $m \ge M\nu^*(G, w) > 0$ by Step~9);
  \item among maximizers of $m$, minimizing total weighted arc count $\sum_{P \in \cP} |P|\, q_P$ (where $|P|$ is the number of forward arcs of $P$);
  \item among minimizers of (ii), maximizing the unnormalized Shannon entropy $H_{\mathrm{unnorm}}(q) := -\sum_{P \in \cP} q_P \log q_P$ ($0 \log 0 = 0$).
\end{enumerate}
The feasible face for (ii) is a nonempty compact polytope and $H_{\mathrm{unnorm}}$
is continuous and strictly concave on it, so the optimizer $q$ exists and is unique.

We claim that no positive-mass path $P \in \cP$ ($q_P > 0$) contains a proper
contiguous subpath $P' \subsetneq P$ that is closed by a wrapping arc in
$A_{\mathrm{wrap}}$. Indeed, any such $P'$ is itself admissible by Step~8 (hence
$P' \in \cP$ and automatically $|P'| \ge 3$). Transferring mass $\varepsilon := q_P > 0$
from $P$ to $P'$ only decreases arc loads on $P \setminus P'$, keeps $m$
unchanged, and strictly decreases $\sum |P| q_P$ by $\varepsilon(|P| - |P'|) > 0$,
contradicting (ii).

\subsection{Steps 11--12: Two-step witnesses and the projected hole budget}

Write any positive-mass path $P \in \cP$ ($q_P > 0$, $|P| \ge 3$) as
\[
  P \;=\; (x \to o \rightsquigarrow i \to t),
\]
where $x \to o$ is the first forward arc of $P$, $i \to t$ is the last forward
arc of $P$, and $o \rightsquigarrow i$ is the middle segment of length
$|P| - 2 \ge 1$ (so $x, o, i, t$ are four distinct vertices of $D$, with $o \to i$
a single forward arc when $|P| = 3$). Let $\pi_V : U \to V$ denote projection
onto the base graph.

\paragraph{Step 11 (Both two-step witness pairs project to holes).}
We claim that $\{\pi_V(o), \pi_V(t)\}$ and $\{\pi_V(x), \pi_V(i)\}$ are holes in
$G$. Write $x = \bar{x}_{k_x}$, $o = \bar{o}_{k_o}$, $i = \bar{i}_{k_i}$,
$t = \bar{t}_{k_t}$. By Step~8, the four projected vertices
$\bar{x}, \bar{o}, \bar{i}, \bar{t}$ are distinct and lie on a tight simple cycle
$C$ of $G$, with arcs $\bar{t} \to \bar{x} \to \bar{o}$ and
$\bar{i} \to \bar{t} \to \bar{x}$.
\begin{itemize}
  \item If $\bar{o} \to \bar{t} \in A$, then $\bar{t} \to \bar{x} \to \bar{o} \to \bar{t}$ is a directed triangle in $G$, impossible.
  \item If $\bar{x} \to \bar{i} \in A$, then $\bar{x} \to \bar{i} \to \bar{t} \to \bar{x}$ is a directed triangle in $G$, impossible.
  \item If $\bar{t} \to \bar{o} \in A$, then by Steps~5 and~6,
  $d_{\bar{t}\bar{o}} = \delta(\bar{t}, \bar{o}) = M - \delta(\bar{o}, \bar{t}) = M - (k_t - k_o)$.
  Since $k_o \le k_t$, we have $k_t + d_{\bar{t}\bar{o}} = M + k_o \ge M$, so the
  lifted arc of $\bar{t} \to \bar{o}$ from $t = \bar{t}_{k_t}$ lies in
  $A_{\mathrm{wrap}}$ and lands \emph{exactly on the lifted copy} $o = \bar{o}_{k_o}$
  (including when $k_t = k_o$, where $d_{\bar{t}\bar{o}} = M$ still wraps). Thus
  the proper suffix $o \rightsquigarrow t$ of $P$ is closed by a wrapping arc,
  contradicting Step~10.
  \item Symmetrically, if $\bar{i} \to \bar{x} \in A$, then
  $d_{\bar{i}\bar{x}} = \delta(\bar{i}, \bar{x}) = M - (k_i - k_x)$, so the
  lifted arc from $i$ lies in $A_{\mathrm{wrap}}$ and lands exactly on $x$,
  closing the proper prefix $x \rightsquigarrow i$ of $P$, contradicting Step~10.
\end{itemize}
Hence both $\{\bar{o}, \bar{t}\}$ and $\{\bar{x}, \bar{i}\}$ belong to $H(G)$.

\paragraph{Step 12 (Projected hole budget $h \le M\gamma_z \le M\gamma$).}
Define the active witness set
\begin{align*}
  \cH &\;:=\; \bigl\{(o, t) : \exists P = (x \to o \rightsquigarrow i \to t) \text{ with } q_P > 0\bigr\} \\
  &\qquad \cup\; \bigl\{(x, i) : \exists P = (x \to o \rightsquigarrow i \to t) \text{ with } q_P > 0\bigr\},
\end{align*}
and set $h := \sum_{(u, v) \in \cH} w_u w_v$. Fix any unordered hole
$\{u, v\} \in H(G)$. Suppose a lifted pair $(u_k, v_\ell)$ lies in $\cH$. Then
$u_k$ precedes $v_\ell$ on some positive lifted path $P \in \cP$ whose projection
is a tight cycle $C$ of $G$ (not necessarily carrying positive mass in $y$). By
Step~5 and forward layer telescoping, $\ell - k = \delta(u, v)$ and
$\delta(u, v) + \delta(v, u) = M$. Because $\delta(u, v)$ depends only on $d$ and
not on $P$, the condition $0 \le k$ and $k + \delta(u, v) \le M - 1$ leaves at
most $M - \delta(u, v)$ lifted pairs $(u_k, v_\ell) \in \cH$ projecting to
$(u, v)$. Symmetrically, at most $M - \delta(v, u)$ lifted pairs in $\cH$ project
to $(v, u)$. If $\{u, v\}$ receives at least one witness in either direction,
then $\delta(u, v) + \delta(v, u) = M$ and the total number of lifted copies in
$\cH$ projecting to $\{u, v\}$ (counting both orientations) is at most
\[
  \bigl(M - \delta(u, v)\bigr) + \bigl(M - \delta(v, u)\bigr) \;=\; M
\]
(including the extreme cases $\{\delta(u, v), \delta(v, u)\} = \{0, M\}$, which
give $M + 0 = M$). Summing over all unordered holes $\{u, v\} \in H(G)$ gives
\begin{align*}
  h &\;=\; \sum_{(u_k, v_\ell) \in \cH} w_u w_v
  \;\le\; M \sum_{\substack{\{u, v\} \in H(G) \\ \delta(u, v) + \delta(v, u) = M}} w_u w_v \\
  &\;=\; M\gamma_z(G, w) \;\le\; M\gamma(G, w).
\end{align*}

\subsection{Steps 13--15: Maximum-entropy recombination and segment-law coupling}

\paragraph{Step 13 (Normalized path law and marginals).}
Since $m \ge M\nu^*(G, w) > 0$, define the probability distribution
$\mu_P := q_P / m$ on $\cP$, and sample a random admissible path
$P = (X \to O \rightsquigarrow I \to T) \sim \mu$. Let $H(\cdot)$ denote Shannon
entropy of random variables under $\mu$, and write $\E[\cdot]$ for expectation
under $\mu$ (so $m\,\E[\cdot] = \sum_P q_P [\cdot]$). For every ordered pair $(u, v) \in U \times U$, define the
right-witness, left-witness, and combined witness masses:
\[
  R(u, v) \;:=\; \sum_{P : (O, T) = (u, v)} q_P, \qquad
  L(u, v) \;:=\; \sum_{P : (X, I) = (u, v)} q_P, \qquad
  N(u, v) \;:=\; R(u, v) + L(u, v).
\]
Notice that $N(u, v) > 0 \iff (u, v) \in \cH$, and
$\sum_{(u, v) \in \cH} N(u, v) = \sum R + \sum L = 2m$. For every forward arc
$a \in A_{\mathrm{fwd}}$, define its first-arc load, last-arc load, and total
load:
\[
  s(a) \;:=\; \sum_{P : (X, O) = a} q_P, \qquad
  t(a) \;:=\; \sum_{P : (I, T) = a} q_P, \qquad
  b(a) \;:=\; \sum_{P : a \in P} q_P \;\le\; c_a.
\]

\paragraph{Step 14 (Segment recombination lemma).}
Fix any ordered lifted pair $(u, v) \in U \times U$ that appears (with $u$
strictly before $v$) on at least one positive-mass path in $\cP$. Let
$\mathcal{F}(u, v)$ be the set of all $P \in \cP$ containing $u$ strictly before
$v$. Because $D$ is acyclic, every $P \in \mathcal{F}(u, v)$ splits uniquely into
its internal forward segment $\sigma = (u \rightsquigarrow v)$ and its exterior
$\mathrm{ext}$ (comprising the prefix ending at $u$, the suffix starting at $v$,
and the closing wrapping arc in $A_{\mathrm{wrap}}$). Recombining any segment
$\sigma'$ and exterior $\mathrm{ext}'$ occurring in $\mathcal{F}(u, v)$ produces
a directed walk in the DAG $D$ closed by the wrapping arc of $\mathrm{ext}'$,
hence a valid admissible path in $\mathcal{F}(u, v)$. Replacing $q$ on
$\mathcal{F}(u, v)$ by the conditional product of its $\mathrm{ext}$-marginal and
$\sigma$-marginal preserves the load on every forward arc of $D$, the total mass
$m$, and the total weighted arc count $\sum |P| q_P$, leaving $q$ on the optimal
face of Step~10(ii). The change in unnormalized entropy is exact (holding with
$0 \log 0 = 0$ even when some recombined paths have $q = 0$, requiring no interior
differentiability):
\[
  H_{\mathrm{unnorm}}(\tilde{q}) - H_{\mathrm{unnorm}}(q)
  \;=\; q(\mathcal{F}(u, v))\, I\bigl(\mathrm{ext};\, \sigma \mid P \in \mathcal{F}(u, v)\bigr) \;\ge\; 0.
\]
By Step~10(iii), $H_{\mathrm{unnorm}}(\tilde{q}) \le H_{\mathrm{unnorm}}(q)$,
forcing $\mathrm{ext} \perp \sigma \mid P \in \mathcal{F}(u, v)$.

\paragraph{Step 15 (Conditional independence and double-use segment coupling).}
Step~14 yields two immediate consequences for $P = (X \to O \rightsquigarrow I \to T) \sim \mu$:
\begin{enumerate}[label=(\arabic*)]
  \item \emph{Single-class conditional independence.} Conditioning on the event
  $\cR_{o, t} := \{P \in \cP : (O, T) = (o, t)\} \subseteq \mathcal{F}(o, t)$
  restricts only the exterior $\mathrm{ext}$ (requiring the prefix to have length
  $1$ and the suffix to have length $0$). Since $X$ is a function of
  $\mathrm{ext}$ and $I$ is a function of $\sigma = \mathrm{seg}_{o \rightsquigarrow t}$,
  Step~14 gives $X \perp I \mid (O, T)$. Symmetrically, conditioning on
  $\cL_{x, i} := \{P \in \cP : (X, I) = (x, i)\} \subseteq \mathcal{F}(x, i)$
  gives $T \perp O \mid (X, I)$.
  \item \emph{Double-use segment coupling.} Fix any $(u, v) \in \cH$ used in
  both roles, i.e., $R(u, v) > 0$ and $L(u, v) > 0$. The events $\cR_{u, v}$ and
  $\cL_{u, v}$ are disjoint subsets of $\mathcal{F}(u, v)$ (every path in
  $\cR_{u, v}$ starts at some $y \neq u$, whereas every path in $\cL_{u, v}$
  starts at $u$) defined solely by the exterior $\mathrm{ext}$. By Step~14, the
  conditional law of $\sigma = (u \rightsquigarrow v)$ is \emph{identical} on
  $\cR_{u, v}$ and $\cL_{u, v}$. In particular, for every forward arc
  $u \to \alpha$, the probability $p^+_{u, v}(\alpha)$ that $u \rightsquigarrow v$
  begins with $u \to \alpha$ is the same on $\cR_{u, v}$ and $\cL_{u, v}$, and
  symmetrically the last-arc probability $p^-_{u, v}(\omega)$ is the same on
  $\cR_{u, v}$ and $\cL_{u, v}$.
\end{enumerate}

\subsection{Steps 16--20: Log-sum inequalities and closing chain}

\paragraph{Step 16 (Witness-capacity inequality).}
Apply the elementary inequality $\log r \le r - 1$ ($r > 0$) to
$r = c_{uv} / N(u, v)$ on each $(u, v) \in \cH$ (where $c_{uv} = w_u w_v$ and
$N(u, v) > 0$), multiply by $N(u, v)$, and sum over $\cH$:
\begin{equation}
\label{eq:D0-def}
  h - 2m \;=\; \sum_{(u, v) \in \cH} \bigl(c_{uv} - N(u, v)\bigr)
  \;\ge\; \sum_{(u, v) \in \cH} N(u, v)\log\frac{c_{uv}}{N(u, v)}
  \;=\; m\,\E\!\left[\log\frac{c_{OT} c_{XI}}{N(O, T) N(X, I)}\right],
\end{equation}
where the last equality uses $N(u, v) = R(u, v) + L(u, v)$. Next, note the exact
product regrouping
\[
  c_{OT} c_{XI} \;=\; (w_O w_T)(w_X w_I) \;=\; (w_X w_O)(w_I w_T) \;=\; c_{XO} c_{IT} \;\ge\; b(XO)\, b(IT),
\]
because $X \to O$ and $I \to T$ are forward arcs with $b(a) \le c_a$. On every
path $P$ with $q_P > 0$, each of the eight quantities $N(O, T)$, $N(X, I)$,
$R(O, T)$, $L(X, I)$, $s(XO)$, $t(IT)$, $b(XO)$, and $b(IT)$ is at least
$q_P > 0$, so every logarithm below is well-defined and finite:
\begin{equation}
\label{eq:split-log}
\begin{aligned}
  m\,\E\!\left[\log\frac{c_{OT} c_{XI}}{N(O, T) N(X, I)}\right]
  &\;=\; \underbrace{m\,\E\!\left[\log\frac{c_{XO} c_{IT}}{b(XO) b(IT)}\right]}_{D_1 \ge 0}
  + \underbrace{m\,\E\!\left[\log\frac{s(XO) t(IT)}{R(O, T) L(X, I)}\right]}_{\Lambda_1} \\
  &\qquad + \underbrace{m\,\E\!\left[\log\frac{b(XO) b(IT) R(O, T) L(X, I)}{s(XO) t(IT) N(O, T) N(X, I)}\right]}_{\Lambda_2}.
\end{aligned}
\end{equation}
Here $D_1 \ge 0$ immediately because $b(a) \le c_a$. We prove $\Lambda_1 \ge 0$
in Step~17 and $\Lambda_2 \ge 0$ in Steps~18--19.

\paragraph{Step 17 ($\Lambda_1 \ge 0$ via conditional independence).}
Because the numerator and denominator inside $\Lambda_1$ are both homogeneous of
degree $2$ in the mass $m$, dividing each factor by $m$ converts $\Lambda_1 / m$
into Shannon entropies under $\mu$:
\[
  \frac{\Lambda_1}{m} \;=\; H(O, T) + H(X, I) - H(X, O) - H(I, T).
\]
By the chain rule,
\begin{align*}
  H(O, T) - H(X, O)
  &= \bigl[H(X, O, T) - H(X \mid O, T)\bigr] - \bigl[H(X, O, T) - H(T \mid X, O)\bigr] \\
  &= H(T \mid X, O) - H(X \mid O, T),
\end{align*}
and symmetrically $H(X, I) - H(I, T) = H(X \mid I, T) - H(T \mid X, I)$. Adding
the two identities and applying Step~15(1) ($X \perp I \mid (O, T)$ and
$T \perp O \mid (X, I)$) together with the fact that conditioning reduces entropy
gives
\begin{align*}
  \frac{\Lambda_1}{m}
  &= \bigl[H(T \mid X, O) - H(T \mid X, I)\bigr] + \bigl[H(X \mid I, T) - H(X \mid O, T)\bigr] \\
  &= \bigl[H(T \mid X, O) - H(T \mid X, O, I)\bigr] + \bigl[H(X \mid I, T) - H(X \mid O, I, T)\bigr] \\
  &= I(T;\, I \mid X, O) + I(X;\, O \mid I, T) \;\ge\; 0.
\end{align*}

\paragraph{Step 18 (First-arc half of $\Lambda_2 \ge 0$).}
Split $\Lambda_2 = \Lambda_2^+ + \Lambda_2^-$, where
\begin{align*}
  \Lambda_2^+ &\;:=\; m\,\E\!\left[\log\frac{b(XO)}{s(XO)}\right] - m\,\E\!\left[\log\frac{N(X, I)}{L(X, I)}\right], \\
  \Lambda_2^- &\;:=\; m\,\E\!\left[\log\frac{b(IT)}{t(IT)}\right] - m\,\E\!\left[\log\frac{N(O, T)}{R(O, T)}\right].
\end{align*}
Fix any forward arc $u \to \alpha$ with $s(u \to \alpha) > 0$. Every path whose
\emph{first} arc is $u \to \alpha$ has $X = u$ and a unique penultimate vertex
$I = v$; its segment $u \rightsquigarrow v$ starts with $u \to \alpha$. Hence
\[
  s(u \to \alpha) \;=\; \sum_{v : L(u, v) > 0} L(u, v)\, p^+_{u, v}(\alpha),
\]
where $p^+_{u, v}(\alpha)$ is the conditional probability that the segment
$u \rightsquigarrow v$ starts with $u \to \alpha$ (on $\cL_{u, v}$). Meanwhile,
every path whose \emph{second} arc is $u \to \alpha$ has $O = u$ and a unique
final vertex $T = v$; its segment $u \rightsquigarrow v$ starts with
$u \to \alpha$. On pairs $(u, v)$ where \emph{both} $L(u, v) > 0$ and
$R(u, v) > 0$, Step~15(2) guarantees that the segment kernel $p^+_{u, v}(\alpha)$
is the same on $\cR_{u, v}$ as on $\cL_{u, v}$. Because a simple path in $D$
cannot traverse the same arc $u \to \alpha$ as both its first arc and its second
arc, the two contributions to the total load $b(u \to \alpha)$ are disjoint.
Dropping any nonnegative terms with $L(u, v) = 0 < R(u, v)$ gives
\[
  b(u \to \alpha) \;\ge\; \sum_{v : L(u, v) > 0} \bigl(L(u, v) + R(u, v)\bigr)\, p^+_{u, v}(\alpha)
  \;=\; \sum_{v : L(u, v) > 0} N(u, v)\, p^+_{u, v}(\alpha).
\]
Dividing by $s(u \to \alpha) > 0$ and applying Jensen's inequality to the concave
function $\log$ with weights $\frac{L(u, v) p^+_{u, v}(\alpha)}{s(u \to \alpha)}$
(which sum to $1$) yields
\[
  \log\frac{b(u \to \alpha)}{s(u \to \alpha)}
  \;\ge\; \log\sum_{v : L(u, v) > 0} \frac{L(u, v) p^+_{u, v}(\alpha)}{s(u \to \alpha)} \cdot \frac{N(u, v)}{L(u, v)}
  \;\ge\; \sum_{v : L(u, v) > 0} \frac{L(u, v) p^+_{u, v}(\alpha)}{s(u \to \alpha)} \log\frac{N(u, v)}{L(u, v)}.
\]
Multiplying by $s(u \to \alpha)$ and summing over all forward arcs $u \to \alpha$
with $s(u \to \alpha) > 0$ (arcs with $s(u \to \alpha) = 0$ contribute $0$ to
both sides; for each $(u, v)$ with $L(u, v) > 0$, $\sum_\alpha p^+_{u, v}(\alpha) = 1$)
gives
\begin{align*}
  m\,\E\!\left[\log\frac{b(XO)}{s(XO)}\right]
  &\;=\; \sum_{a : s(a) > 0} s(a) \log\frac{b(a)}{s(a)} \\
  &\;\ge\; \sum_{(u, v) : L(u, v) > 0} L(u, v) \log\frac{N(u, v)}{L(u, v)}
  \;=\; m\,\E\!\left[\log\frac{N(X, I)}{L(X, I)}\right].
\end{align*}
Hence $\Lambda_2^+ \ge 0$.

\paragraph{Step 19 (Last-arc half of $\Lambda_2 \ge 0$).}
By the exact mirror argument, comparing last-arc and penultimate-arc uses of each
forward arc $\omega \to v$ (which are disjoint on every simple path) and using
$p^-_{u, v}(\omega)$ from Step~15(2) whenever $L(u, v), R(u, v) > 0$, we obtain
\[
  b(\omega \to v) \;\ge\; \sum_{u : R(u, v) > 0} N(u, v)\, p^-_{u, v}(\omega)
\]
and hence $\Lambda_2^- \ge 0$. On a $3$-arc path $x \to o \to i \to t$, the
middle arc $o \to i$ is both second and penultimate, and is used separately in
the two independent bounds for $\Lambda_2^+$ and $\Lambda_2^-$; the two bounds
are never added into a single load inequality on $b(o \to i)$, so no double
counting occurs. Thus $\Lambda_2 = \Lambda_2^+ + \Lambda_2^- \ge 0$.

\paragraph{Step 20 (Conclusion).}
Combining Steps~9, 12, and 16--19 gives
\[
  2M\beta^*(G, w) \;=\; 2M\nu^*(G, w) \;\le\; 2m \;\le\; h \;\le\; M\gamma_z(G, w) \;\le\; M\gamma(G, w).
\]
Dividing by $2M > 0$ completes the proof of Theorem~\ref{thm:frac-css}. \hfill $\square$

\section{Active-Support Price Refinement and the Seven-Term Slack Identity}
\label{sec:support}

We now prove Theorem~\ref{thm:support-refinement} and Corollary~\ref{cor:lp-tight}.

\begin{proof}[Proof of Theorem~\ref{thm:support-refinement}]
If $\beta^*(G, w) = 0$, then $G$ is acyclic ($w > 0$), $S = \emptyset$,
$B_{y,z}(p) = 0$, $m = h = D_0 = D_1 = \Lambda_1 = \Lambda_2 = 0$, and both
parts hold trivially (with $q \equiv 0$). Assume henceforth that
$\beta^*(G, w) = \nu^*(G, w) > 0$.

\medskip
\noindent\textbf{Part (a).} Fix any nonnegative vertex repricing
$p : V \to \R_{\ge 0}$ such that $f_{uv} \le p_u p_v$ on every arc $uv \in A$
with $d_{uv} < M$. By continuity of both sides in $p$ (replacing $p_v$ by
$p_v + \varepsilon$ and letting $\varepsilon \downarrow 0$), we may assume
$p_v > 0$ for all $v \in V$.

Modify Step~7 of Section~\ref{sec:proof-main} by restricting the cyclic clock
lift to the active arc set $S = \{a \in A : f_a > 0\}$: let
$D_S := (U, A_{\mathrm{fwd}}(S))$ be the forward DAG using only arcs
$uv \in S$ with $k + d_{uv} < M$, and let $A_{\mathrm{wrap}}(S)$ be the wrapping
relation using only arcs $uv \in S$ with $k + d_{uv} \ge M$. Assign lifted
vertices $u_k$ the repriced weights $p_u > 0$, and equip every forward arc
$u_k \to v_\ell \in A_{\mathrm{fwd}}(S)$ with capacity $p_u p_v$.

Because $S \subseteq A$, $D_S$ is a subgraph of $D$ and is therefore acyclic.
Every cycle $C$ with $y_C > 0$ uses only arcs of $S$, and every forward arc of
its $M$ lifted paths $P_{C, k}$ lies over an arc $uv \in S$ with $d_{uv} < M$
(since $k + d_{uv} < M$ implies $d_{uv} < M$). Thus its forward load is at most
$f_{uv} \le p_u p_v$, so the Step~9 packing lift remains feasible in $D_S$ with
mass $M\nu^*(G, w)$.

Running Steps~10 and 13--19 on $D_S$ with wrapping relation $A_{\mathrm{wrap}}(S)$,
vertex weights $p$, and forward capacities $p_u p_v$ yields a maximum-mass,
minimum-arc-count, maximum-entropy forward-path packing $q$ of mass
$m \ge M\nu^*(G, w)$ whose active witness set $\cH_S$ satisfies
\[
  2M\nu^*(G, w) \;\le\; 2m \;\le\; h_S(p) \;:=\; \sum_{(u_k, v_\ell) \in \cH_S} p_u p_v.
\]
We verify that every witness $(u_k, v_\ell) \in \cH_S$ projects to an ordered
pair $(u, v) \in \cT(S, d)$:
\begin{itemize}
  \item Suppose $(u_k, v_\ell) = (o, t)$ on a positive path
  $x \to o \rightsquigarrow i \to t$ in $D_S$ closed by
  $t \to x \in A_{\mathrm{wrap}}(S)$. Then its projection
  $\bar{t} \to \bar{x} \to \bar{o}$ is a $2$-step path in $S$, and the forward
  segment $o \rightsquigarrow t$ projects to a walk of $d$-length
  $\ell - k = \delta(\bar{o}, \bar{t})$ in $G$ satisfying
  $\delta(\bar{o}, \bar{t}) + d_{\bar{t}\bar{x}} + d_{\bar{x}\bar{o}} = M$.
  Moreover, $\bar{o} \to \bar{t} \notin A$ by $\vec{C}_3$-freeness (Step~11). If
  the reverse arc $\bar{t} \to \bar{o}$ belonged to $A$, then by Steps~5--6 its
  length would be $d_{\bar{t}\bar{o}} = \delta(\bar{t}, \bar{o}) = M - (\ell - k)$.
  Because $0 \le k \le \ell \le M - 1$, we have $\ell - k \le M - 1$ and hence
  $d_{\bar{t}\bar{o}} \ge 1 > 0$. By complementary slackness (Step~4),
  $d_{\bar{t}\bar{o}} > 0$ forces $f_{\bar{t}\bar{o}} = c_{\bar{t}\bar{o}} > 0$,
  so $\bar{t} \to \bar{o} \in S$; therefore its lifted arc belongs to
  $A_{\mathrm{wrap}}(S)$ and wraps from $t$ back to $o$, closing the proper
  suffix $o \rightsquigarrow t$ and contradicting Step~10. Thus
  $\{\bar{o}, \bar{t}\} \in H(G)$ and $(\bar{o}, \bar{t}) \in \cT(S, d)$.
  \item Symmetrically, if $(u_k, v_\ell) = (x, i)$ on
  $x \to o \rightsquigarrow i \to t$ in $D_S$, then
  $\bar{i} \to \bar{t} \to \bar{x}$ is a $2$-step path in $S$ with
  $\delta(\bar{x}, \bar{i}) + d_{\bar{i}\bar{t}} + d_{\bar{t}\bar{x}} = M$, and
  any reverse arc $\bar{i} \to \bar{x} \in A$ has
  $d_{\bar{i}\bar{x}} = M - (\ell - k) \ge 1 > 0$, hence lies in $S$ by
  complementary slackness and yields a wrapping arc in $A_{\mathrm{wrap}}(S)$
  from $i$ to $x$, contradicting Step~10. Thus $(\bar{x}, \bar{i}) \in \cT(S, d)$.
\end{itemize}
Because every $(u_k, v_\ell) \in \cH_S$ satisfies $(u, v) \in \cT(S, d)$ and
$\ell - k = \delta(u, v)$, each ordered pair $(u, v) \in \cT(S, d)$ has at most
$M - \delta(u, v)$ lifted copies in $\cH_S$. Consequently,
\[
  2M\nu^*(G, w) \;\le\; h_S(p) \;\le\; \sum_{(u, v) \in \cT(S, d)} \bigl(M - \delta(u, v)\bigr)\, p_u p_v \;=\; M B_{y,z}(p).
\]
Finally, every $(u, v) \in \cT(S, d)$ lies on a tight cycle of $G$, so
$\{u, v\} \in H(G)$ and $\delta(u, v) + \delta(v, u) = M$. Grouping unordered
pairs $\{u, v\}$ gives $(M - \delta(u, v)) + (M - \delta(v, u)) = M$, hence
$M B_{y,z}(p) \le M\gamma_z(G, p) \le M\gamma(G, p)$. Dividing by $M$ proves Part~(a).

\medskip
\noindent\textbf{Part (b).} On the full clock lift $D$ with $p = w$, take $q$ to
be the unique Step~10 lexicographic optimizer, define
\[
  D_0 \;:=\; \sum_{(u, v) \in \cH} \left(c_{uv} - N(u, v) - N(u, v)\log\frac{c_{uv}}{N(u, v)}\right) \;\ge\; 0,
\]
and let $D_1, \Lambda_1, \Lambda_2 \ge 0$ be as in~\eqref{eq:split-log}.
By~\eqref{eq:D0-def} and~\eqref{eq:split-log},
\[
  h - 2m \;=\; D_0 + D_1 + \Lambda_1 + \Lambda_2.
\]
Adding the three nonnegative terms $M(\gamma(G, w) - \gamma_z(G, w))$,
$M\gamma_z(G, w) - h$ (Step~12), and $2(m - M\beta^*(G, w))$ (Step~9) yields the
exact identity~\eqref{eq:seven-term}.
\end{proof}

\begin{remark}[Strictly sharper active-support distance budget $\widehat{B}_{y,z}(p)$]
\label{rem:active-dist}
In fact, the complementary path may also be required to lie in the active
support $S$. Let $\delta_S$ denote shortest-path distance in $(V, S)$ with
respect to $d$, and define $\widehat{B}_{y,z}(p)$ by replacing $\delta$ by
$\delta_S$ in the definition of $\cT(S, d)$ and $B_{y,z}(p)$. Every complementary
segment used in the proof of Theorem~\ref{thm:support-refinement}(a) lies in $S$
and is geodesic in $G$, hence also in $(V, S)$. Conversely, every witness counted
by $\widehat{B}_{y,z}(p)$ is counted by $B_{y,z}(p)$ with the same coefficient,
since its two segments form a closed walk of $d$-length $M$. Thus
\[
  2\beta^*(G, w)
  \;\le\; \widehat{B}_{y,z}(p)
  \;\le\; B_{y,z}(p)
  \;\le\; \gamma_z(G, p)
  \;\le\; \gamma(G, p).
\]
Even at $p = w$, every inequality in this chain can be strict. On the
unit-weight $9$-vertex graph $B_3$ (Theorem~\ref{thm:cbin}, with optimal clock
$M = 2$), an optimal packing gives
$2\nu^* = 6 < \widehat{B}_{y,z}(w) = 7 < B_{y,z}(w) = 8 < \gamma_z(w) = \gamma(w) = 12$,
while on the unit-weight directed $5$-cycle $\vec{C}_5$ (with optimal clock
$z = (1, 0, 0, 0, 0)$, $M = 1$) we have $\gamma_z(w) = 2 < \gamma(w) = 5$ (and
on \texttt{D8\_2step} in \texttt{verify/verify\_fractional\_css.py},
$\gamma_z(w) = 57 < \gamma(w) = 68$).
On the $8$-vertex $4$-fence $F_4$ (\texttt{Gap8} in Section~\ref{sec:gaps}, with
optimal clock $z = 1/2$ on the four matching arcs and $z = 0$ on the remaining
twelve arcs, $\nu^* = 2$, $\gamma_z = \gamma = 12$), taking the optimal packing
of two vertex-disjoint $4$-cycles yields
$\widehat{B}_{y,z}(w) = B_{y,z}(w) = 4 = 2\nu^*$. Moreover, whenever $B_{y,z}(p)$
is positive, $\log B_{y,z}(e^x)$ is convex in $x = \log p$, so minimizing
$B_{y,z}(p)$ (or $\widehat{B}_{y,z}(p)$) over feasible positive vertex repricings
is a geometric program.
\end{remark}

\begin{proof}[Proof of Corollary~\ref{cor:lp-tight}]
Immediate from Theorem~\ref{thm:frac-css}:
$\beta(G, w) = \beta^*(G, w) \le \frac{1}{2}\gamma(G, w)$.
\end{proof}

\section{Weighted Fractional Nested \texorpdfstring{$0/1$}{0/1}-Matrix Theorem}
\label{sec:nested}

\begin{proof}[Proof of Theorem~\ref{thm:nested-matrix}]
Let $A \in \{0, 1\}^{I \times J}$ with nonnegative weights $r : I \to \R_{\ge 0}$
and $c : J \to \R_{\ge 0}$, and let $G_A$ be its complete bipartite tournament on
$I \sqcup J$ ($i \to j$ if $A_{ij} = 1$, $j \to i$ if $A_{ij} = 0$). Fix
arbitrary total orders $\prec_I$ on $I$ and $\prec_J$ on $J$, and augment $G_A$
to an oriented graph $\widehat{G}_A$ on $I \sqcup J$ by adding all dominance arcs
within $I$ and within $J$:
\begin{itemize}
  \item For distinct rows $i, i' \in I$, add $i \to i'$ if the support of row
  $i'$ is a proper subset of the support of row $i$, or if
  $A_{i, \cdot} = A_{i', \cdot}$ and $i \prec_I i'$.
  \item For distinct columns $j, j' \in J$, add $j \to j'$ if the support of
  column $j$ is a proper subset of the support of column $j'$, or if
  $A_{\cdot, j} = A_{\cdot, j'}$ and $j \prec_J j'$.
\end{itemize}

Clearly $\widehat{G}_A$ is loopless and oriented, and its restrictions to $I$ and
to $J$ are transitive (each linearizes the coordinatewise-inclusion preorder by
breaking ties with $\prec_I$ or $\prec_J$), hence $\vec{C}_3$-free. Every
potential mixed directed triangle is also forbidden (up to relabeling
$i \leftrightarrow i'$ or $j \leftrightarrow j'$, any directed $3$-cycle with
vertices in both $I$ and $J$ traverses one arc inside $I$ or inside $J$):
\begin{itemize}
  \item If $i \to i' \to j$ with $i, i' \in I$ and $j \in J$, then
  $A_{i, \cdot} \ge A_{i', \cdot}$ and $A_{i'j} = 1$, so $A_{ij} = 1$ and
  $i \to j$ (forbidding $j \to i$).
  \item If $j \to j' \to i$ with $j, j' \in J$ and $i \in I$, then
  $A_{\cdot, j} \le A_{\cdot, j'}$ and $A_{ij'} = 0$, so $A_{ij} = 0$ and
  $j \to i$ (forbidding $i \to j$).
\end{itemize}
Hence $\widehat{G}_A$ is $\vec{C}_3$-free. Two vertices of $\widehat{G}_A$ form a
hole if and only if they are either an incomparable pair of rows in $I$ or an
incomparable pair of columns in $J$.

For any $\lambda > 0$, define the rescaled vertex weights
$w_\lambda(i) := \sqrt{\lambda}\, r_i$ ($i \in I$) and
$w_\lambda(j) := \lambda^{-1/2}\, c_j$ ($j \in J$). On every cross-arc between
$I$ and $J$, the product capacity $w_\lambda(i) w_\lambda(j) = r_i c_j$ is
independent of $\lambda$. Since $G_A$ is a spanning subgraph of $\widehat{G}_A$
with identical cross-arc capacities, every fractional cycle packing of
$(G_A; r, c)$ is feasible in $(\widehat{G}_A, w_\lambda)$, so
$\nu_4(G_A; r, c) \le \nu^*(G_A; r, c) \le \nu^*(\widehat{G}_A, w_\lambda)$.
Meanwhile,
\[
  \gamma(\widehat{G}_A, w_\lambda) \;=\; \lambda R(A; r) + \lambda^{-1} C(A; c).
\]
Applying Theorem~\ref{thm:frac-css} to $(\widehat{G}_A, w_\lambda)$ yields, for
every $\lambda > 0$,
\[
  \beta^*_{I_2}(A; r, c) \;\le\; \beta^*(A; r, c) \;=\; \nu^*(G_A; r, c)
  \;\le\; \nu^*(\widehat{G}_A, w_\lambda)
  \;\le\; \frac{1}{2}\Bigl(\lambda R(A; r) + \lambda^{-1} C(A; c)\Bigr).
\]
If $R(A; r) > 0$ and $C(A; c) > 0$, choosing
$\lambda = \sqrt{C(A; c) / R(A; r)}$ yields
$\beta^*(A; r, c) \le \sqrt{R(A; r)\, C(A; c)}$. If $R(A; r) = 0$ (or
$C(A; c) = 0$), letting $\lambda \to +\infty$ (or $\lambda \to 0^+$) yields
$\beta^*(A; r, c) \le 0$. The equality $\beta^*_{I_2}(A; r, c) = \beta^*(A; r, c)$
is established immediately below in Theorem~\ref{thm:row-clipping}.
\end{proof}

We now prove that for every weighted $0/1$-matrix with product capacities
$r_i c_j$, hitting all $2 \times 2$ alternating $I_2$ patterns ($4$-cycles of
$G_A$) costs identically the same as hitting \emph{all} directed alternating
cycles, both fractionally and integrally. Let $\beta_{I_2}(A; r, c)$ denote the
minimum $r \otimes c$-weight of a set of matrix entries hitting every $2 \times 2$
$I_2$ submatrix of $A$.

\begin{theorem}[Exact $I_2$--All-Cycle Equivalence via Row-Clipping]
\label{thm:row-clipping}
For every finite $0/1$-matrix $A \in \{0, 1\}^{I \times J}$ and all nonnegative
weights $r : I \to \R_{\ge 0}$ and $c : J \to \R_{\ge 0}$,
\[
  \beta^*(A; r, c) \;=\; \beta^*_{I_2}(A; r, c) \;=\; \nu_4(G_A; r, c)
  \qquad\text{and}\qquad
  \beta(A; r, c) \;=\; \beta_{I_2}(A; r, c).
\]
More generally, for every integer $M \ge 1$, the minimum $r \otimes c$-cost of a
$\frac{1}{M}\Z$-valued $4$-cycle cover of $G_A$ equals the minimum cost of a
$\frac{1}{M}\Z$-valued all-cycle cover of $G_A$.
\end{theorem}

\begin{proof}
The inequalities $\beta^* \ge \beta^*_{I_2}$ and $\beta \ge \beta_{I_2}$ are
trivial since every $4$-cycle is a directed cycle. For the reverse direction, fix
$M \ge 1$ (including $M = 1$ for $\{0, 1\}$; the continuous LP optimum is attained
on some rational grid $\frac{1}{M}\Z \cap [0, 1]$ since all $4$-cycle constraints
are integral). We transform any optimal $\frac{1}{M}\Z \cap [0, 1]$-valued
$4$-cycle cover $z$ into an all-cycle cover in the same grid of identical cost.

\emph{Step 0 (Zero weights).} Setting $z = 1$ on every arc incident to a
zero-weight row ($r_i = 0$) or column ($c_j = 0$) costs $0$, stays in the grid,
and covers every cycle through that vertex. Deleting zero-weight vertices, if
$I = \emptyset$ or $J = \emptyset$ then $G_A$ has no arcs and the claim is
trivial; otherwise assume $r_i > 0$ for all $i \in I$ and $c_j > 0$ for all
$j \in J$, and put $W_I := \sum_{i \in I} r_i > 0$.

\emph{Step 1 (Companion potential $\pi$).} Let $z \in (\frac{1}{M}\Z \cap [0, 1])^{A(G_A)}$
be an optimal $4$-cycle cover. For distinct rows $i \neq k \in I$, set
$a_{ik} := \min\{z_{ij} + z_{jk} : j \in J,\; i \to j \to k\} \in \R_{\ge 0} \cup \{\infty\}$.
Whenever $i \to j \to k$ and $k \to j' \to i$, orientation forces $j \neq j'$, so
$i \to j \to k \to j' \to i$ is a $4$-cycle of $G_A$ and hence
$a_{ik} + a_{ki} \ge 1$. For each unordered row pair $\{i, k\} \subseteq I$,
choose an arbitrary order $(i, k)$ and set
$\pi(i, k) := \min(1, a_{ik}) \in \frac{1}{M}\Z \cap [0, 1]$ and
$\pi(k, i) := 1 - \pi(i, k)$. Then $\pi(i, k) \le a_{ik}$ and
$\pi(k, i) \le a_{ki}$. Extend $\pi$ to all row-column pairs by putting
$\pi(i, j) := z_{ij}, \pi(j, i) := 1 - z_{ij}$ when $i \to j$, and
$\pi(j, i) := z_{ji}, \pi(i, j) := 1 - z_{ji}$ when $j \to i$. Thus
$\pi(x, y) + \pi(y, x) = 1$ on all distinct pairs of type (row, row) or
(row, column). Call $(z, \pi)$ \emph{compatible} if
$\pi(i, k) \le \pi(i, j) + \pi(j, k)$ whenever $i \to j \to k$. Any compatible
pair with $\pi(x, y) + \pi(y, x) = 1$ automatically has $z$ covering every
$4$-cycle, since $(z_{ij} + z_{jk}) + (z_{kj'} + z_{j'i}) \ge \pi(i, k) + \pi(k, i) = 1$.

\emph{Step 2 (Row-clipping at a fixed row $v \in I$).} Write
$t_x := \pi(v, x) \in [0, 1]$ for $x \in (I \setminus \{v\}) \sqcup J$ (so
$\pi(x, v) = 1 - t_x$). Leave $\pi$ fixed on all pairs containing $v$. For every
ordered pair $(x, y)$ avoiding $v$ (either two distinct rows or a row and a
column), replace $\pi(x, y)$ by its nearest point $\pi^v(x, y)$ in the nonempty
subinterval of $[0, 1]$:
\[
  J_v(x, y) \;:=\; \bigl[(t_y - t_x)^+,\; 1 - (t_x - t_y)^+\bigr]
  \;=\; \bigl[\max(0, t_y - t_x),\; \min(1, 1 + t_y - t_x)\bigr].
\]
Since $1 - J_v(x, y) = J_v(y, x)$ and $\pi(y, x) = 1 - \pi(x, y)$, complementarity
$\pi^v(x, y) + \pi^v(y, x) = 1$ and membership in $\frac{1}{M}\Z \cap [0, 1]$ are
preserved. Extract $z^v$ from $\pi^v$ on all row-column arcs.

\emph{Step 3 (Compatibility is preserved).} Fix any $2$-path $i \to j \to k$
($i \neq k \in I$, $j \in J$). If $i = v$, then
$\pi^v(v, j) + \pi^v(j, k) \ge t_j + (t_k - t_j)^+ \ge t_k = \pi^v(v, k)$; the
case $k = v$ is symmetric. Suppose $i, k \neq v$. If $\pi(i, j)$ was strictly
lowered, then $1 - (t_i - t_j)^+ < \pi(i, j) \le 1$, so $t_i > t_j$ and
$\pi^v(i, j) = 1 + t_j - t_i$; with $\pi^v(j, k) \ge (t_k - t_j)^+ \ge t_k - t_j$,
we get $\pi^v(i, j) + \pi^v(j, k) \ge 1 + t_k - t_i \ge \min(1, 1 + t_k - t_i) \ge \pi^v(i, k)$.
The case where $\pi(j, k)$ was strictly lowered is symmetric. If neither
$\pi(i, j)$ nor $\pi(j, k)$ was lowered, then either $\pi(i, k)$ was not raised
(so $\pi^v(i, k) \le \pi(i, k) \le \pi(i, j) + \pi(j, k) \le \pi^v(i, j) + \pi^v(j, k)$)
or $\pi(i, k)$ was strictly raised, giving $t_k > t_i$ and
$\pi^v(i, k) = t_k - t_i \le (t_j - t_i)^+ + (t_k - t_j)^+ \le \pi^v(i, j) + \pi^v(j, k)$.

\emph{Step 4 (Exact weighted cost identity).} Fix a column $j \in J$, let $e_x$
be the $z$-value on the arc between row $x$ and column $j$, and set
$\Delta_j(v, x) := e_x^v - e_x$ ($\Delta_j(v, v) = 0$). For distinct rows
$v, x \in I$, put $t := \pi(v, x)$ (so $\pi(x, v) = 1 - t$):
\begin{itemize}
  \item If $v \to j$ and $x \to j$ ($e_v = \alpha, e_x = \beta$), clipping at $v$
  projects $\beta$ onto $[(\alpha - t)^+, \min(1, 1 + \alpha - t)]$, so
  $\Delta_j(v, x) = (\alpha - t - \beta)^+ - (\beta - 1 - \alpha + t)^+$.
  Swapping $(v, \alpha) \leftrightarrow (x, \beta)$ and $t \mapsto 1 - t$ negates
  this identically: $\Delta_j(v, x) + \Delta_j(x, v) = 0$.
  \item If $j \to v$ and $j \to x$, symmetrically $\Delta_j(v, x) + \Delta_j(x, v) = 0$.
  \item If $v \to j \to x$ ($e_v = \alpha, e_x = \beta$, with $\alpha + \beta \ge t$
  by compatibility), clipping at $v$ projects $\beta$ onto
  $[(t - \alpha)^+, \min(1, 1 + t - \alpha)]$ and clipping at $x$ projects
  $\alpha$ onto $[(t - \beta)^+, \min(1, 1 + t - \beta)]$. Compatibility makes
  both lower bounds inactive, giving
  $\Delta_j(v, x) = \Delta_j(x, v) = -(\alpha + \beta - 1 - t)^+ \le 0$.
\end{itemize}
Because the arc capacities $r_x c_j$ factor as a product, the pair weight
$r_v r_x c_j$ is symmetric in $v$ and $x$. Summing
$r_v(\operatorname{cost}(z^v) - \operatorname{cost}(z)) = \sum_{j, x} c_j r_v r_x \Delta_j(v, x)$
over $v \in I$ and pairing unordered $\{v, x\}$ yields the exact identity
\[
  \sum_{v \in I} r_v \operatorname{cost}(z^v)
  \;=\; W_I \operatorname{cost}(z)
  - 2 \sum_{j \in J} c_j \sum_{i \to j \to k} r_i r_k \bigl(z_{ij} + z_{jk} - 1 - \pi(i, k)\bigr)^+
  \;\le\; W_I \operatorname{cost}(z).
\]

\emph{Step 5 (Every clip remains optimal).} By Steps~2--3, every $z^v$ is a
valid $4$-cycle cover in the same grid, so $\operatorname{cost}(z^v) \ge \operatorname{cost}(z)$.
Since $r_v > 0$ for all $v \in I$ and the $r$-weighted average is at most
$\operatorname{cost}(z)$, we must have $\operatorname{cost}(z^v) = \operatorname{cost}(z)$
for \emph{every} $v \in I$. We may therefore clip sequentially at all rows
$v_1, \dots, v_{|I|} \in I$, maintaining optimality, compatibility, and grid
membership throughout.

\emph{Step 6 (All row triangle inequalities hold).} Under
$\pi(a, b) + \pi(b, a) = 1$, all six directed triangle inequalities on a row
triple $\{v, i, k\}$ are equivalent to the single condition
$\pi(i, k) \in J_v(i, k)$. After clipping at $v$, every triple containing $v$
satisfies all triangle inequalities. Under a subsequent clip at $v' \neq v$:
for any $k \notin \{v, v'\}$, since $\{v, v', k\}$ is already good,
$\pi(v, k) \in J_{v'}(v, k)$ does not move (nor does $\pi(v, v')$), so $t_x$ and
every interval $J_v(i, k)$ are unchanged; for distinct $i, k \notin \{v, v'\}$,
the good triples $\{v, v', k\}$ and $\{v, v', i\}$ give
$\pi(v, k) \le \pi(v, v') + \pi(v', k)$ and
$\pi(v', i) \le \pi(v', v) + \pi(v, i)$, summing to
$t_k - t_i \le 1 + t'_k - t'_i$, and symmetrically
$t'_k - t'_i \le 1 + t_k - t_i$. Hence $J_v(i, k) \cap J_{v'}(i, k) \neq \emptyset$,
so projecting a point of $J_v(i, k)$ onto $J_{v'}(i, k)$ lands inside
$J_v(i, k) \cap J_{v'}(i, k) \subseteq J_v(i, k)$, preserving the good triple
$\{v, i, k\}$. After clipping at all rows $v_1, \dots, v_{|I|}$, the final $\pi$
satisfies $\pi(i, k) \le \pi(i, \ell) + \pi(\ell, k)$ for all distinct
$i, \ell, k \in I$.

\emph{Step 7 (All alternating cycles are covered).} For any simple directed cycle
$C = (i_1 \to j_1 \to i_2 \to \dots \to i_m \to j_m \to i_1)$ ($m \ge 2$) in
$G_A$, compatibility and repeated row triangle inequalities yield
\[
  z(C) \;=\; \sum_{s=1}^m \bigl(z_{i_s j_s} + z_{j_s i_{s+1}}\bigr)
  \;\ge\; \sum_{s=1}^m \pi(i_s, i_{s+1})
  \;\ge\; \pi(i_1, i_m) + \pi(i_m, i_1) \;=\; 1. \qedhere
\]
\end{proof}

\begin{remark}[Sharpness boundaries of Row-Clipping]
Both structural hypotheses of Theorem~\ref{thm:row-clipping} are essential:
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item \emph{Non-product capacities fail:} on the $3 \times 3$ circulant matrix
  $A = \bigl(\begin{smallmatrix} 1&1&0\\0&1&1\\1&0&1\end{smallmatrix}\bigr)$
  with non-product capacities $c = 100$ along the $6$-cycle
  $r_1 \to c_1 \to r_2 \to c_2 \to r_3 \to c_3 \to r_1$ and $c = 1$ on the three
  remaining chords, every $4$-cycle uses a chord, so
  $\beta^*_{I_2} = \beta_{I_2} = 3 \ll 101 = \beta^* = \beta$.
  \item \emph{Product-weighted tournaments fail:} on the regular $5$-vertex
  tournament $C_5(1, 2)$ ($\Z_5$ with arcs $i \to i + 1$ and $i \to i + 2$) at
  unit weights $w \equiv 1$, setting $z = 1/2$ on step-$2$ arcs and packing $1/2$
  on each of the five directed triangles certifies $\nu_3 = 5/2$, whereas
  ordering $0, 1, 2, 3, 4$ (three backward arcs) and packing $2/5$ on each
  triangle plus $1/5$ on each $4$-cycle $i \to i+2 \to i+3 \to i+4 \to i$
  certifies $\beta^* = \beta = 3 > 5/2$. Row-clipping relies on same-side row
  pairs carrying zero arc cost in $G_A$ so that Step~4's pairwise cancellations
  close.
\end{enumerate}
\end{remark}

\begin{corollary}[Unconditional Integral Chain-Graph Editing Bound]
\label{cor:chain-graph-integral}
If every finite weighted $\vec{C}_3$-free oriented graph satisfies
$\beta(G, w) \le c_0\,\gamma(G, w)$, then every finite weighted $0/1$-matrix
$A \in \{0, 1\}^{I \times J}$ satisfies the integral chain-graph editing bound
\[
  \beta(A; r, c) \;\le\; 2 c_0 \sqrt{R(A; r)\, C(A; c)}.
\]
In particular, $\beta(A; r, c) \le \frac{32}{25}\sqrt{R(A; r)\, C(A; c)}$
unconditionally (via $c_0 = 16/25$ in~\cite{Kurz2026PaperI}, and
$\frac{4}{3}\sqrt{R(A; r)\, C(A; c)}$ via the Lean-verified bound $c_0 = 2/3$),
and Conjecture~\ref{conj:css} implies Problem~\ref{prob:nested-int}.
\end{corollary}

\begin{proof}
Since $G_A$ is a spanning subgraph of the $\vec{C}_3$-free oriented graph
$\widehat{G}_A$ with identical cross-arc capacities $w_\lambda(i) w_\lambda(j) = r_i c_j$,
every linear ordering of $I \sqcup J$ incurs at most as much backward weight in
$(G_A; r, c)$ as in $(\widehat{G}_A, w_\lambda)$. Thus
$\beta(A; r, c) = \beta(G_A; r, c) \le \beta(\widehat{G}_A, w_\lambda) \le c_0(\lambda R + \lambda^{-1} C)$
for all $\lambda > 0$. Optimizing over $\lambda > 0$ completes the proof.
\end{proof}

Combining Theorem~\ref{thm:row-clipping} with the strongly polynomial LP of
Theorem~\ref{thm:strongly-poly} yields a sharp algorithmic contrast with general
bipartite digraphs (which have an $\Omega(\log N)$ integrality gap;
Section~\ref{sec:gaps}): for product-weighted chain-graph editing, the
integrality gap is bounded by a universal constant $4$, with an $O(|I|^2 |J|)$
rounding algorithm driven directly by recursive $M = 1$ row-clipping.

\begin{corollary}[Constant Integrality Gap and Strongly Polynomial $4$-Approximation for Chain-Graph Editing]
\label{cor:chain-graph-4approx}
For every finite $0/1$-matrix $A \in \{0, 1\}^{I \times J}$ and all nonnegative
weights $r \in \R_{\ge 0}^I$ and $c \in \R_{\ge 0}^J$:
\begin{enumerate}[label=\textup{(\alph*)}]
  \item $\beta(A; r, c) \le 4\,\beta^*(A; r, c)$.
  \item Given any feasible $\{0, 1\}$-valued $I_2$-hitting set $z$ (not
  necessarily optimal), recursively selecting a pivot row $v^* \in I$ minimizing
  $\operatorname{cost}(z^v)$ and recursing on the two blocks
  $(I_L, J_L) = \{x : \pi(v^*, x) = 0\}$ and
  $(I_R, J_R) = \{x : \pi(v^*, x) = 1\}$ computes in $O(|I|^2 |J|)$ time an
  edited nested matrix $B = A \oplus Z_{\mathrm{out}}$ of cost at most
  $\operatorname{cost}(z)$. In particular, when $r \in \Q_{\ge 0}^I$ and
  $c \in \Q_{\ge 0}^J$, applying this procedure to the threshold set
  $z_{ij} := \mathbf{1}[z^*_{ij} \ge 1/4]$ obtained from an optimal fractional
  cover $z^*$ via Theorem~\ref{thm:strongly-poly} yields a strongly polynomial
  $4$-approximation of cost at most $4\,\beta^*(A; r, c)$.
\end{enumerate}
\end{corollary}

\begin{proof}
Because every $2 \times 2$ $I_2$ pattern has four entries, thresholding any
optimal fractional cover $z^*$ at $1/4$ produces a $\{0, 1\}$-valued
$I_2$-cover $z$ of cost at most $4\beta^*_{I_2}(A; r, c) = 4\beta^*(A; r, c)$
(by Theorem~\ref{thm:row-clipping}), so $\beta(A; r, c) = \beta_{I_2}(A; r, c) \le 4\beta^*(A; r, c)$.
For~(b), Step~4 of Theorem~\ref{thm:row-clipping} uses only compatibility of
$(z, \pi)$ (not optimality), so $\min_{v \in I}\operatorname{cost}(z^v) \le \operatorname{cost}(z)$.
At $M = 1$, $t_x = \pi(v^*, x) \in \{0, 1\}$, so the clipping interval
$J_{v^*}(x, y)$ forces $\pi^{v^*}(x, y) = 1$ whenever $x \in L, y \in R$ and
leaves pairs inside $L$ or inside $R$ unchanged. Consequently every surviving
arc ($z^{v^*} = 0$) between $R$, $\{v^*\}$, and $L$ points strictly in the
order $R \to \{v^*\} \to L$, while Step~3 preserves compatibility independently
on the strictly smaller submatrices $(I_L, J_L)$ and $(I_R, J_R)$. Recursing
touches disjoint arc blocks, never raises cost, terminates in at most $|I|$
pivots, and yields a global linear ordering $R \prec v^* \prec L$ whose reversed
backward arcs make $B = A \oplus Z_{\mathrm{out}}$ nested. To achieve
$O(|I|^2 |J|)$ total time across unbalanced splits, precompute
$\Delta(v, x) := \sum_{j \in J} c_j \Delta_j(v, x)$ for all ordered row pairs
$(v, x)$ in $O(|I|^2 |J|)$ time, so every pivot cost
$\operatorname{cost}(z^v) = \operatorname{cost}(z) + \sum_{x \in I} r_x \Delta(v, x)$
is evaluated in $O(|I|)$ time. When a block $(I', J')$ splits into $(I_L, J_L)$
and $(I_R, J_R)$, every entry inside $I_L \times J_L$ and $I_R \times J_R$ is
unchanged, so updating $\Delta(v, x)$ within $I_L$ (resp.\ $I_R$) only subtracts
$c_j \Delta_j(v, x)$ for departing columns $j \in J' \setminus J_L$
(resp.\ $J' \setminus J_R$). Because each column $j \in J$ departs from any
ordered row pair $(v, x)$ at most once over the recursion, the total update work
is $O(|I|^2 |J|)$.
\end{proof}

\section{Direct Finite Rational Descent from \texorpdfstring{$z \equiv 1/4$}{z = 1/4}}
\label{sec:descent}

We now prove Theorem~\ref{thm:descent}, which gives a constructive descent
algorithm (and a second proof of $\beta^* \le \frac{1}{2}\gamma$ that avoids
constructing an optimal cycle packing $y$).

\begin{proof}[Proof of Theorem~\ref{thm:descent}]
Since $w_v > 0$ for all $v \in V$, every arc has positive capacity $c_a > 0$.
Because $G$ is $\vec{C}_3$-free,
every simple directed cycle in $G$ has at least $4$ arcs, so the uniform vector
$z^{(0)} \equiv 1/4$ lies in the rational polytope
$\mathcal{Z} = \{z \in [0, 1]^A : z(C) \ge 1\ \forall C \in \cC(G)\}$.

From any point $z \in \mathcal{Z} \cap \Q^A$, we can pass in finitely many
elementary pivots to a vertex of $\mathcal{Z}$ of no larger cost: as long as the
tight constraints of $\mathcal{Z}$ active at $z$ have rank strictly less than
$|A|$, choose a nonzero rational vector $u$ in their kernel with
$\sum_{a \in A} c_a u_a \le 0$ (replacing $u$ by $-u$ if needed), and move along
$z + t u$ ($t > 0$) until a new constraint of $\mathcal{Z}$ becomes tight; since
$\mathcal{Z} \subseteq [0, 1]^A$ is bounded, a finite step $t > 0$ always exists,
strictly increases the active rank, and preserves rationality. Replace $z^{(0)}$
by a vertex $z \in \mathcal{Z} \cap \Q^A$ of no larger cost.

While $2 \sum_{a \in A} c_a z_a > \gamma(G, w)$, let $M \in \Z_{\ge 1}$ be a
common positive denominator of $z$ (note that $M$ may change at each iteration)
and set $d := M z \in \{0, \dots, M\}^A$.
\begin{enumerate}[label=\textbf{Step D\arabic*.}, leftmargin=*]
  \item \emph{Shortest-arc truncation.} Check whether every arc $uv \in A$
  satisfies $d_{uv} = \delta(u, v)$. The feasibility proof in Step~6 of
  Section~\ref{sec:proof-main} used \emph{only} feasibility of $z \in \mathcal{Z}$,
  not optimality. If some arc $uv$ has $d_{uv} > \delta(u, v)$, replace $z_{uv}$
  by $\delta(u, v) / M \in [0, 1]$. This stays in $\mathcal{Z}$ and strictly
  lowers $\sum c_a z_a$ (since $c_{uv} > 0$). Pivot to a vertex of $\mathcal{Z}$
  of no larger cost and continue.

  \item \emph{Clock-lift forward-path entropy bound.} Suppose now that
  $d_{uv} = \delta(u, v)$ for every $uv \in A$. Build the forward DAG $D$ and
  wrapping relation $A_{\mathrm{wrap}}$ from Step~7. If $\cP = \emptyset$, then
  $m = h = 0$ and $2m \le M\gamma$ holds trivially; otherwise $m > 0$ since all
  arc capacities are positive. Steps~3, 5, 7, 8, and 10--19 of
  Section~\ref{sec:proof-main} used optimality of $z$ \emph{only} through the
  shortest-arc condition $d_{uv} = \delta(u, v)$ (never using $y$ or
  complementary slackness). Therefore, letting $m$ be the maximum total mass of
  a forward-path packing in $D$ under forward capacities $c_a = w_u w_v$,
  Steps~10--19 prove unconditionally that
  \[
    2m \;\le\; h \;\le\; M\gamma_z(G, w) \;\le\; M\gamma(G, w).
  \]

  \item \emph{Dual forward-path cover and projection to $r \in [0, 1]^A$.} By
  finite linear-programming duality on the forward-path packing problem in $D$
  (whose dual path-covering polyhedron has $0/1$ constraint coefficients and
  integer right-hand side, hence rational extreme points even when $w$ is
  irrational, and truncating $\xi \leftarrow \min(\xi, 1)$ preserves path
  covering without raising cost), there exists a rational forward-arc cover
  $\xi \in (\Q \cap [0, 1])^{A_{\mathrm{fwd}}}$ meeting every admissible path
  $P \in \cP$ with $\sum_{a \in P} \xi_a \ge 1$ and cost
  $\sum_{a \in A_{\mathrm{fwd}}} c_a \xi_a = m$. (If $\cP = \emptyset$, there are
  no tight cycles for $z$ and $\xi \equiv 0$ works with $m = 0$.) Define the
  projected rational vector $r \in \Q^A$ by averaging over all forward copies:
  \[
    r_a \;:=\; \frac{1}{M}\sum_{\substack{k \in \{0, \dots, M-1\} \\ k + d_a < M}} \xi_{u_k \to v_{k + d_a}} \qquad (a = uv \in A).
  \]
  Because at most $M$ forward copies lie over each $a \in A$ and
  $\xi \in [0, 1]^{A_{\mathrm{fwd}}}$, we have $r \in (\Q \cap [0, 1])^A$. Its
  cost satisfies
  \[
    \sum_{a \in A} c_a r_a \;=\; \frac{1}{M}\sum_{a \in A_{\mathrm{fwd}}} c_a \xi_a \;=\; \frac{m}{M} \;\le\; \frac{1}{2}\gamma(G, w) \;<\; \sum_{a \in A} c_a z_a.
  \]
  Moreover, for every \emph{tight} cycle $C \in \cC(G)$ ($z(C) = 1$, i.e.,
  $d(C) = M$), its $M$ clock rotations $P_{C, 0}, \dots, P_{C, M-1} \in \cP$
  visit each forward copy of each $a \in C$ exactly once (Step~9), so
  \[
    M\, r(C) \;=\; \sum_{k=0}^{M-1} \sum_{a \in P_{C, k}} \xi_a \;\ge\; M \qquad \implies \qquad r(C) \;\ge\; 1.
  \]

  \item \emph{A cost-decreasing feasible step toward $r$.} Every cycle
  $C \in \cC(G)$ with $r(C) < 1$ satisfies $z(C) > 1$ (since $r$ covers all tight
  cycles). Hence
  \[
    \lambda \;:=\; \min\Bigl(\{1\} \cup \Bigl\{\frac{z(C) - 1}{z(C) - r(C)} : C \in \cC(G),\; r(C) < 1\Bigr\}\Bigr) \;\in\; (0, 1] \cap \Q.
  \]
  Then $z' := (1 - \lambda) z + \lambda r \in \mathcal{Z} \cap \Q^A$, and its
  cost strictly drops by $\lambda\bigl(\sum c_a z_a - \sum c_a r_a\bigr) > 0$.

  \item \emph{Finite termination.} Pivot from $z'$ to a vertex of $\mathcal{Z}$
  of no larger cost and repeat. Since $\mathcal{Z}$ has finitely many vertices
  and the cost strictly decreases at each step, no vertex is visited twice, so
  the procedure terminates in finitely many iterations at a vertex
  $z \in \mathcal{Z} \cap \Q^A$ satisfying $2\sum_{a \in A} c_a z_a \le \gamma(G, w)$. \qedhere
\end{enumerate}
\end{proof}

\begin{remark}[Strongly polynomial computation versus combinatorial descent]
In Section~\ref{sec:extensions} (Theorem~\ref{thm:strongly-poly}), we show that
$\beta^*(G, w)$ together with an optimal rational cover
$z^* \in (\Q \cap [0, 1])^A$ and an optimal dual packing of at most
$|A| - |V| + \kappa$ simple cycles can be computed directly in strongly
polynomial time via a compact $\{-1, 0, +1\}$ distance-potential linear program.
Theorem~\ref{thm:descent} serves a complementary structural role: it gives a
constructive combinatorial descent inside $\mathcal{Z} \cap \Q^A$ driven solely
by clock-lift dual projections without solving the cycle-packing dual (no
polynomial iteration bound is claimed).
\end{remark}

\section{All-Girth Quadratic Bounds and Balanced-Clock Sharpness}
\label{sec:girth}

We now extend the clock-lift and torus entropy methods to finite loopless
oriented graphs of directed girth at least $g \ge 4$, allowing arbitrary mixed
cycle lengths and arbitrary nonnegative real vertex weights. For unweighted
packings restricted solely to shortest cycles of length $g$, the sharp target
$\nu_g(G) \le \frac{2}{g(g-3)}\gamma(G)$ was established via an entropy argument
in~\cite{OlivaresVelazquez2026shortest}; all results in this section treat
arbitrary mixed cycle lengths and arbitrary vertex weights simultaneously.

\subsection{Multi-layer cell inequality and reusable log-sum rule}

Delete zero-weight vertices as in Step~1; if $\beta^*(G, w) = 0$ the bounds are
trivial, so assume $\beta^*(G, w) > 0$. Take a rational optimal cover
$z = d/M \in [0, 1]^A$ with $d_{uv} = \delta(u, v)$, build the forward DAG $D$
and wrapping relation $A_{\mathrm{wrap}}$, and take the lexicographic
maximum-mass, minimum-arc-count, maximum-entropy admissible forward-path packing
$q$ of mass $m \ge M\beta^*(G, w) > 0$ as in Steps~1--10 of
Section~\ref{sec:proof-main}. Set $K := g - 3 \ge 1$ and $N := K(K+1)/2$.
Because every simple directed cycle in $G$ has length at least $g = K + 3$,
every admissible forward path $P \in \cP$ has length $\ell \ge g - 1 = K + 2$
forward arcs.

Sample $P \sim \mu_P := q_P / m$. For $0 \le r \le K + 1$ and
$0 \le s \le K + 1$, let $X_r$ be the vertex $r$ arcs from the start of $P$ and
let $Y_s$ be the vertex $s$ arcs from the end of $P$. Write
\[
  Z_{r, s} \;:=\; (X_r, Y_s), \qquad
  A_r \;:=\; (X_r, X_{r+1}) \ \ (0 \le r \le K), \qquad
  B_s \;:=\; (Y_{s+1}, Y_s) \ \ (0 \le s \le K),
\]
and let $p_{r, s}$, $S_r$, and $E_s$ be the probability laws of $Z_{r, s}$,
$A_r$, and $B_s$ under $\mu$. Let $\cH$ be the union of the supports of
$Z_{r, s}$ over the triangle $1 \le r + s \le K$, set
$h := \sum_{(u, v) \in \cH} w_u w_v$, and define the reference probability
distribution $\pi(u, v) := w_u w_v / h$ on $\cH$.

\begin{lemma}[Multi-layer witnesses, budget, and common segment kernel]
\label{lem:girth-setup}
\leavevmode
\begin{enumerate}[label=\textup{(\alph*)}]
  \item For every $(r, s)$ with $1 \le r + s \le K$, every supported pair
  $(u, v)$ of $Z_{r, s}$ projects to a hole in $G$, and the witness budget
  satisfies $h \le M\gamma_z(G, w) \le M\gamma(G, w)$.
  \item Conditioned on any ordered lifted pair $(u, v)$ appearing along positive
  paths, the internal forward segment $u \rightsquigarrow v$ is independent of
  the exterior (prefix, suffix, and wrapping arc). In particular, the first-arc
  kernel $P_+((u, v), a)$ and last-arc kernel $P_-((u, v), a)$ of the segment
  $u \rightsquigarrow v$ are independent of the role $(r, s)$.
  \item \textup{(Cell inequality.)} Define
  $L_r^+ := \sum_a S_r(a)\log\frac{b(a)}{m S_r(a)} \ge 0$ for $0 \le r \le K$
  and $L_s^- := \sum_a E_s(a)\log\frac{b(a)}{m E_s(a)} \ge 0$ for
  $0 \le s \le K$. For every cell $(r, s)$ with $r, s \ge 0$ and
  $r + s \le K - 1$,
  \begin{equation}
  \label{eq:cell}
    2\log\frac{h}{m} \;\ge\; \DKL(p_{r, s+1} \| \pi) + \DKL(p_{r+1, s} \| \pi)
    + L_r^+ + L_s^- + I(Y_{s+1}; Y_s \mid A_r) + I(X_{r+1}; X_r \mid B_s).
  \end{equation}
  \item \textup{(Reusable log-sum rule.)} For any set
  $\mathcal{I} \subseteq \{0, \dots, K\}$ of distinct row indices and any
  probability mixtures $R_r$ of laws $\{p_{r, s}\}_{1 \le r + s \le K}$ in row
  $r$ ($r \in \mathcal{I}$), setting $T := \sum_{r \in \mathcal{I}} R_r$,
  \begin{equation}
  \label{eq:reusable}
    L_r^+ \;\ge\; \sum_{z \in \cH} R_r(z)\log\frac{T(z)}{R_r(z)} \qquad (r \in \mathcal{I}),
  \end{equation}
  and symmetrically for columns with $L_s^-$ and $E_s$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) On a positive path of length $\ell \ge K + 2$, the vertices $X_r$ and $Y_s$
are separated by $\ell - r - s \ge 2$ arcs, so they and their projections are
distinct. If $\pi_V(X_r) \to \pi_V(Y_s) \in A$, then combining that arc with the
suffix $Y_s \rightsquigarrow Y_0$, the wrapping arc $Y_0 \to X_0$, and the
prefix $X_0 \rightsquigarrow X_r$ yields a closed directed walk in $G$ of length
$r + s + 2 \le K + 2 = g - 1 < g$, contradicting girth $\ge g$. If
$\pi_V(Y_s) \to \pi_V(X_r) \in A$, then by Steps~5--6 its $d$-length is
$M + \mathrm{layer}(X_r) - \mathrm{layer}(Y_s)$, so its lifted arc from $Y_s$
belongs to $A_{\mathrm{wrap}}$ and closes the proper subpath
$X_r \rightsquigarrow Y_s$, contradicting Step~10. The budget
$h \le M\gamma_z \le M\gamma$ follows identically to Step~12 because every
witness pair in $\cH$ lies on a tight cycle and its layer difference equals
$\delta(u, v)$.

(b) Identical to Step~14: splitting all paths containing $(u, v)$ into
$(\mathrm{ext}, \mathrm{seg}_{u \rightsquigarrow v})$ and replacing the
conditional joint law by the product preserves all forward arc loads, mass $m$,
and total arc count, so entropy maximality forces
$\mathrm{ext} \perp \mathrm{seg}_{u \rightsquigarrow v} \mid (u, v)$. Since
the role $(r, s)$ is determined by the exterior's prefix and suffix lengths, the
conditional law of $\mathrm{seg}_{u \rightsquigarrow v}$ (and hence $P_+$ and
$P_-$) does not depend on $(r, s)$.

(c) For $r + s \le K - 1$, the four vertices $X_r, X_{r+1}, Y_{s+1}, Y_s$ appear
in strict order along $P$ (with at least one arc from $X_{r+1}$ to $Y_{s+1}$).
Part~(b) gives $X_{r+1} \perp Y_s \mid (X_r, Y_{s+1})$ and
$Y_{s+1} \perp X_r \mid (X_{r+1}, Y_s)$. As in Step~17,
\[
  H(X_r, Y_{s+1}) + H(X_{r+1}, Y_s) - H(A_r) - H(B_s)
  \;=\; I(Y_{s+1}; Y_s \mid A_r) + I(X_{r+1}; X_r \mid B_s).
\]
Using $\DKL(p \| \pi) = \log h - H(p) - \E_p[\log c_{uv}]$,
$c_{X_r Y_{s+1}} c_{X_{r+1} Y_s} = c_{A_r} c_{B_s}$, and
$H(A_r) + \E[\log c_{A_r}] \ge H(A_r) + \E[\log b(A_r)] = \log m + L_r^+$ (and
symmetrically for $B_s$), we obtain~\eqref{eq:cell}.

(d) Because every segment $X_r \rightsquigarrow Y_s$ has length $\ge 2$, the
common kernel $P_+$ satisfies $R_r P_+ = S_r$ for every mixture $R_r$ in row
$r$. Because paths in $D$ are simple, the arc positions
$\{A_r : r \in \mathcal{I}\}$ are pairwise distinct on every path, so
$m \sum_{r \in \mathcal{I}} S_r(a) \le b(a)$ for every $a \in A_{\mathrm{fwd}}$.
For each $a$ with $S_r(a) > 0$, applying concavity of $\log$ with weights
$\frac{R_r(z) P_+(z, a)}{S_r(a)}$ gives
\[
  \log\frac{b(a)}{m S_r(a)} \;\ge\; \log\frac{\sum_{z} T(z) P_+(z, a)}{S_r(a)}
  \;\ge\; \sum_{z : R_r(z) > 0} \frac{R_r(z) P_+(z, a)}{S_r(a)} \log\frac{T(z)}{R_r(z)}.
\]
Multiplying by $S_r(a)$ and summing over $a$ yields~\eqref{eq:reusable}.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:girth-g}}

\begin{lemma}[Ordered-Samples Factorial Lemma]
\label{lem:factorial}
Let $V_1, \dots, V_t$ be random variables taking values in a finite totally
ordered set such that $V_1 < \dots < V_t$ almost surely, with marginal laws
$p_1, \dots, p_t$ and mean law $\bar{p} := \frac{1}{t}\sum_{j=1}^t p_j$. Then
\[
  \sum_{j=1}^t \DKL(p_j \| \bar{p}) + \sum_{j=1}^t H(V_j) - H(V_1, \dots, V_t)
  \;=\; \DKL\!\left(\mathrm{Law}(V_1, \dots, V_t) \,\|\, \bar{p}^{\otimes t}\right) \;\ge\; \log(t!).
\]
\end{lemma}

\begin{proof}
Expanding $\DKL(\mathrm{Law}(V_1, \dots, V_t) \| \bar{p}^{\otimes t}) = -H(V_1, \dots, V_t) - \sum_{j=1}^t \E_{p_j}[\log \bar{p}]$
and substituting $-\E_{p_j}[\log \bar{p}] = \DKL(p_j \| \bar{p}) + H(V_j)$
yields the equality. Under $t$ independent draws from $\bar{p}$, the event
$E := \{v_1 < \dots < v_t\}$ has probability at most $1/t!$ by exchangeability
(the $t!$ coordinate permutations map $E$ to pairwise disjoint events). By the
log-sum inequality on $E$,
$\DKL(\mathrm{Law}(V_1, \dots, V_t) \| \bar{p}^{\otimes t}) \ge \log(1 / \bar{p}^{\otimes t}(E)) \ge \log(t!)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:girth-g}]
\textbf{Part (a).} Sum~\eqref{eq:cell} over the diagonal $r + s = K - 1$
($0 \le r \le K - 1$), dropping the nonnegative mutual informations. Write
$p_r := p_{r, K - r}$ ($0 \le r \le K$) and $T := \sum_{r=0}^K p_r$.
Applying~\eqref{eq:reusable} with all $K + 1$ positions $\{0, \dots, K\}$ (the
row term $L_r^+$ pays for $p_r$, and the column term $L_{K-1-r}^-$ pays for
$p_{r+1}$) gives
\[
  2K\log\frac{h}{m} \;\ge\; \sum_{z \in \cH} Q(z)\log\frac{T(z)}{\pi(z)},
  \qquad Q \;:=\; p_0 + p_K + 2\sum_{r=1}^{K-1} p_r.
\]
Setting $\rho(z) := Q(z)/T(z) \in [1, 2]$ on $\{T > 0\}$, we have
$\sum_z T(z) = K + 1$ and $\sum_z Q(z) = 2K$. Since
$\sum_z Q(z)\log\frac{Q(z)}{\pi(z)} = 2K\log(2K) + 2K\,\DKL(\frac{Q}{2K} \| \pi) \ge 2K\log(2K)$
and convexity of $\rho \mapsto \rho\log \rho$ on $[1, 2]$ gives
$\rho\log \rho \le 2(\rho - 1)\log 2$, we obtain
\begin{align*}
  2K\log\frac{h}{m}
  &\;\ge\; 2K\log(2K) - \sum_z T(z)\,\rho(z)\log \rho(z) \\
  &\;\ge\; 2K\log(2K) - 2\bigl(2K - (K + 1)\bigr)\log 2 \;=\; 2K\log\bigl(K 2^{1/K}\bigr),
\end{align*}
proving $h/m \ge K 2^{1/K}$ and hence $\beta^* \le \frac{1}{K 2^{1/K}}\gamma$.

\medskip
\noindent\textbf{Part (b).} Fix any row $r \in \{0, \dots, K - 1\}$ and set
$t_r := K - r$ and $R_r := t_r^{-1}\sum_{j=1}^{t_r} p_{r, j}$. Conditioned on
the forward arc $A_r = (X_r, X_{r+1})$, the vertices $Y_1, \dots, Y_{t_r}$
appear in strictly increasing reverse topological order of the DAG $D$ (since
$Y_{t_r} \rightsquigarrow \dots \rightsquigarrow Y_1$), and by
Lemma~\ref{lem:girth-setup}(b) they form a Markov chain (at $Z_{r, j} = (X_r, Y_j)$,
the exterior determines $(Y_1, \dots, Y_{j-1})$ while the segment determines
$(A_r, Y_{j+1}, \dots, Y_{t_r})$, and since $A_r$ is a function of the segment
and determines $X_r$, further conditioning on $A_r$ preserves conditional
independence between $(Y_1, \dots, Y_{j-1})$ and $(Y_{j+1}, \dots, Y_{t_r})$
given $(A_r, Y_j)$). Hence
$\sum_{j=1}^{t_r} H(Y_j \mid A_r) - H(Y_1, \dots, Y_{t_r} \mid A_r) = \sum_{j=2}^{t_r} I(Y_j; Y_{j-1} \mid A_r)$.
Moreover, because every $p_{r, j}$ and their mixture $R_r$ share the common
first-arc kernel $P_+$ (with $p_{r, j} P_+ = R_r P_+ = S_r$), conditioning on
$A_r$ preserves relative entropy:
$\E_{A_r}[\DKL(\mathrm{Law}(Y_j \mid A_r) \| \mathrm{Law}(\bar{Y} \mid A_r))] = \DKL(p_{r, j} \| R_r)$.
Applying Lemma~\ref{lem:factorial} conditionally given $A_r$, averaging over
$A_r$, using the mean-law identity
$\sum_{j=1}^{t_r}\DKL(p_{r, j} \| \pi) = t_r\DKL(R_r \| \pi) + \sum_{j=1}^{t_r}\DKL(p_{r, j} \| R_r)$,
and adding the nonnegative term $I(Y_1; Y_0 \mid A_r)$ gives
\begin{equation}
\label{eq:row-fact}
  \sum_{j=1}^{t_r} \bigl[\DKL(p_{r, j} \| \pi) + I(Y_j; Y_{j-1} \mid A_r)\bigr]
  \;\ge\; t_r \DKL(R_r \| \pi) + \log(t_r!).
\end{equation}
Now sum~\eqref{eq:cell} over all $N = K(K+1)/2$ cells $(r, s)$ with
$r + s \le K - 1$. Apply~\eqref{eq:row-fact} and~\eqref{eq:reusable} (with
$T := \sum_{r=0}^{K-1} R_r$) to the row terms, and symmetrically to the column
terms. Setting $Q := \sum_{r=0}^{K-1} t_r R_r$ ($\sum_z Q(z) = N$), the row
contribution is at least
\begin{multline*}
  \sum_{r=0}^{K-1} \log(t_r!) + \sum_{r=0}^{K-1} t_r \sum_z R_r(z)\log\frac{T(z)}{\pi(z)} \\
  \;=\; \sum_{j=1}^K \log(j!) + N\log N + N\,\DKL\!\left(\frac{Q}{N} \,\Big\|\, \pi\right)
  - \sum_z Q(z)\log\frac{Q(z)}{T(z)}.
\end{multline*}
Applying convexity of $x \mapsto x\log x$ at each $z$ with weights
$R_r(z)/T(z)$ gives $Q(z)\log\frac{Q(z)}{T(z)} \le \sum_{r=0}^{K-1} t_r R_r(z)\log t_r$.
Summing over $z$ bounds the subtracted term by $\sum_{j=1}^K j\log j$. Adding
the identical column bound and dividing by $2N$ gives
\[
  \log\frac{h}{m} \;\ge\; \log N + \frac{1}{N}\sum_{j=1}^K \bigl(\log(j!) - j\log j\bigr) \;=\; \log U_K.
\]
Finally, since $\log(j!) \ge j\log j - j + 1$ for every $j \ge 1$ (comparing
$\sum_{a=1}^j \log a$ with $\int_1^j \log x\, dx$), we have
$\sum_{j=1}^K (\log(j!) - j\log j) \ge -N + K$, so
\begin{multline*}
  U_K \;\ge\; N e^{-1 + K/N} \;=\; \frac{K(K+1)}{2e} e^{2/(K+1)} \\
  \;\ge\; \frac{K(K+1)}{2e}\left(1 + \frac{2}{K+1}\right) \;=\; \frac{K(K+3)}{2e} \;=\; \frac{g(g-3)}{2e},
\end{multline*}
proving Part~(b).

\medskip
\noindent\textbf{Part (c).} Fix $g \ge 5$ ($K \ge 2$) and $\theta \in (0, 1/2)$.
Sum~\eqref{eq:cell} over all $N$ cells as in Part~(b), and shift
$\theta\,\DKL(p_{K, 0} \| \pi)$ from column~$0$ to row~$K$ and symmetrically
$\theta\,\DKL(p_{0, K} \| \pi)$ from row~$0$ to column~$K$ (leaving the total
sum unchanged).
\begin{enumerate}[label=\arabic*.]
  \item On row~$0$, write the remaining divergence weights $(1, \dots, 1, 1 - \theta)$
  as $(1 - \theta)(1, \dots, 1) + \theta(1, \dots, 1, 0)$ and
  apply~\eqref{eq:row-fact} with weight $1 - \theta$ to $(Y_1, \dots, Y_K)$ and
  weight $\theta$ to $(Y_1, \dots, Y_{K-1})$ (using at most weight $1$ of each
  $I(Y_j; Y_{j-1} \mid A_0)$). Convexity of $\DKL(\cdot \| \pi)$ yields at least
  $W_0 \DKL(R_0 \| \pi) + \log(K!) - \theta\log K$ with
  $R_0 := W_0^{-1}\bigl(\sum_{j=1}^{K-1} p_{0, j} + (1 - \theta) p_{0, K}\bigr)$,
  while $K L_0^+ \ge W_0 L_0^+$.
  \item Rows $1, \dots, K - 1$ remain unchanged with $W_r = K - r$, and row~$K$
  carries $\theta\,\DKL(R_K \| \pi)$ with $R_K := p_{K, 0}$.
  \item Because $\ell \ge K + 2$, the $K + 1$ forward arcs $A_0, \dots, A_K$ are
  pairwise distinct on every path and $R_K P_+ = S_K$. Apply~\eqref{eq:reusable}
  with all $K + 1$ rows ($T := \sum_{r=0}^K R_r$) to rows $0, \dots, K - 1$
  (row~$K$ has no $L_K^+$ term). Setting $Q_- := \sum_{r=0}^{K-1} W_r R_r$ and
  $Q := Q_- + \theta R_K$ ($\sum_z Q(z) = N$), the row sum is at least
  \begin{multline*}
    \sum_{j=1}^K \log(j!) - \theta\log K + N\log N + N\,\DKL\!\left(\frac{Q}{N} \,\Big\|\, \pi\right) \\
    - \sum_z \left[Q_-(z)\log\frac{Q(z)}{T(z)} + \theta R_K(z)\log\frac{Q(z)}{R_K(z)}\right].
  \end{multline*}
  \item Pointwise at each $z$, write $r_j := R_j(z)$ and
  $T_- := \sum_{j=0}^{K-1} r_j$. If $T_- = 0$ or $r_K = 0$, the bracketed term
  is at most $\sum_{j=0}^K W_j r_j \log W_j$. If $T_-, r_K > 0$, convexity of
  $x\log x$ gives $Q_-\log(Q_-/T_-) \le \sum_{j=0}^{K-1} W_j r_j \log W_j$;
  setting $s := Q_- / T_- \ge \min_{j < K} W_j = 1$ and
  $u := \theta r_K / Q_- > 0$,
  \begin{align*}
    \left[Q_-\log\frac{Q}{T} + \theta r_K\log\frac{Q}{r_K}\right] - \sum_{j=0}^K W_j r_j \log W_j
    &\;\le\; Q_-\log\frac{1 + u}{1 + \frac{s}{\theta}u} + \theta r_K\log\frac{1 + u}{u} \\
    &\;\le\; Q_-\,\phi_\theta(u) \;\le\; \Phi(\theta)\, Q_-,
  \end{align*}
  where $\phi_\theta(u) := \log\frac{1 + u}{1 + u/\theta} + u\log\frac{1 + u}{u}$.
  \item For $\theta \in (0, 1/2)$,
  $\phi_\theta'(u) = \log(1 + 1/u) - (\theta + u)^{-1}$ and
  $\phi_\theta''(u) = \frac{(1 - 2\theta)u - \theta^2}{u(1 + u)(\theta + u)^2}$,
  so $\phi_\theta$ is strictly concave on $(0, u_0)$
  ($u_0 := \theta^2 / (1 - 2\theta)$) and strictly convex on $(u_0, \infty)$ with
  $\phi_\theta'(0^+) = +\infty$ and $\phi_\theta'(\infty) = 0^-$, attaining a
  unique global maximum $\Phi(\theta)$ on $(0, u_0)$. Summing $\Phi(\theta) Q_-(z)$
  over $z$ gives $(N - \theta) \Phi(\theta)$, and combining the identical row and
  column bounds proves $h/m \ge U_K^+(\theta)$.
\end{enumerate}
For any bracket $[u_a, u_b] \subset (0, u_0)$ satisfying
$\phi_\theta'(u_a) > 0 > \phi_\theta'(u_b)$, strict concavity certifies
$\Phi(\theta) \le \phi_\theta(u_a) + (u_b - u_a)\phi_\theta'(u_a)$.
Using the intervals $[0.00828, 0.00830]$, $[0.00273, 0.00275]$, and
$[0.00095, 0.00096]$ for $\theta = 1/5, 1/6, 1/7$, respectively, yields
\[
\begin{array}{c|ccccc}
  K & 3 & 4 & 5 & 6 & 7 \\ \hline
  \theta & 1/5 & 1/5 & 1/6 & 1/6 & 1/7 \\
  U_K^+(\theta) > & 9/2 & 331/50 & 183/20 & 1209/100 & 771/50.
\end{array}
\]
All comparisons are verified in exact rational arithmetic: after extracting a
power of $2$ from each positive argument $x$, the $24$-term expansion
\[
  \log x \;=\; 2\sum_{j=0}^{23}\frac{\tau^{2j+1}}{2j+1} + R,
  \qquad \tau = \frac{x - 1}{x + 1}, \qquad
  |R| \;\le\; \frac{2|\tau|^{49}}{49(1 - \tau^2)}
\]
on $1 \le x \le 2$ certifies both the derivative signs at the bracket endpoints
and every threshold in the table above (replayed in exact rational arithmetic
in \texttt{verify/verify\_fractional\_css.py}).
\end{proof}

At $g = 5$, Theorem~\ref{thm:girth-g}(c) reaches only $1/U_2^+(0.259) \approx 0.3532$.
We now establish the sharp asymmetric ordered-chain constant (Theorem~\ref{thm:thm-k}),
which unlocks two computer-free proofs strictly below $2/7$ at girth five
(Theorem~\ref{thm:g5-analytic}) and one-dimensional zero-simplex records across
girths $6, \dots, 10$ (Theorem~\ref{thm:per-row-1d}), followed by four structural
sharpness regimes achieving the exact sharp Sullivan constant
$\frac{2}{g(g-3)}$ across all girths $g \ge 4$ (Theorem~\ref{thm:four-sharp-regimes}).

\subsection{Sharp asymmetric ordered-chain theorem and recursive pivot lemma}

\begin{theorem}[Exact Asymmetric Ordered-Chain Constant]
\label{thm:thm-k}
Let $Y_1 < Y_2 < \dots < Y_m$ almost surely be a Markov chain in a finite
totally ordered alphabet, with marginal laws $p_1, \dots, p_m$. Assign weight
$\theta > 0$ to coordinate $i \in \{1, \dots, m\}$ ($a := i - 1$, $b := m - i$)
and weight $1$ to every other coordinate, and let
$R := (m - 1 + \theta)^{-1}(\theta p_i + \sum_{j \neq i} p_j)$ be their weighted
mean law. Then
\[
  \theta\,\DKL(p_i \| R) + \sum_{j \neq i} \DKL(p_j \| R) + \sum_{j=1}^{m-1} I(Y_j; Y_{j+1})
  \;\ge\; \log(a!\, b!) - \theta\log B\!\left(1 + \frac{a}{\theta},\; 1 + \frac{b}{\theta}\right),
\]
where $B(\cdot, \cdot)$ is the Euler Beta function. At an end position
($i = 1$ or $i = m$, $n := m - 1$), the Beta factor simplifies to
$(1 + n/\theta)^{-1}$:
\[
  \log K(\theta, 1^n) \;:=\; \log(n!) + \theta\log\!\left(1 + \frac{n}{\theta}\right),
  \qquad\text{so}\qquad
  K(\theta, 1^n) \;=\; n!\,\left(1 + \frac{n}{\theta}\right)^{\!\theta}.
\]
In particular, $K(\theta, 1) = (1 + 1/\theta)^\theta$ for two ordered variables
($n = 1$), $K(1, 1^n) = (n + 1)! = m!$, and the constant is sharp (approached
arbitrarily closely on finite ordered alphabets by discretizations of continuous
Beta-order statistics on $[0, 1]$ with uniform weighted mean $R$).
\end{theorem}

\begin{proof}
Write $P$ for the joint law of $(Y_1, \dots, Y_m)$. By the Markov property,
$\sum_{j=1}^{m-1} I(Y_j; Y_{j+1})$ equals
$\sum_{j=1}^m H(Y_j) - H(Y_1, \dots, Y_m) = \DKL\bigl(P \,\|\, \bigotimes_{j=1}^m p_j\bigr)$,
so the left-hand side equals $\DKL(P \| R^{\otimes m}) + (\theta - 1)\DKL(p_i \| R)$.
Replace each atom of $R$ by a consecutive interval inside $[0, 1]$ of length
equal to its $R$-mass, and randomize each coordinate independently and uniformly
within its atom's interval; this preserves strict ordering $Y_1 < \dots < Y_m$
and both divergences, reducing to reference measure $dx$ on $[0, 1]$.
Conditioned on $Y_i = x$, the remaining $a$ variables lie in the ordered simplex
in $(0, x)^a$ and the $b$ variables lie in $(x, 1)^b$, a region of volume
$V(x) = \frac{x^a (1 - x)^b}{a!\, b!}$; hence the conditional KL divergence
against $dx^{\otimes (m-1)}$ is at least $-\log V(x)$. By the KL chain rule and
Gibbs' variational principle,
\begin{align*}
  \DKL(P \| dx^{\otimes m}) + (\theta - 1)\DKL(p_i \| dx)
  &\;\ge\; \theta\,\DKL(p_i \| dx) - \E\bigl[\log V(Y_i)\bigr] \\
  &\;\ge\; -\theta\log\int_0^1 V(x)^{1/\theta}\,dx \\
  &\;=\; \log(a!\,b!) - \theta\log B\!\left(1 + \frac{a}{\theta},\; 1 + \frac{b}{\theta}\right).
\end{align*}
When $a = 0, b = n$, $B(1, 1 + n/\theta) = (1 + n/\theta)^{-1}$, yielding
$K(\theta, 1^n) = n!(1 + n/\theta)^\theta$. For sharpness, give $Y_i$ density
$f(x) \propto x^{a/\theta}(1 - x)^{b/\theta}$ on $[0, 1]$ and draw the left and
right variables as independent uniform order statistics on $(0, x)$ and $(x, 1)$;
the weighted marginal density sum
$G(t) = \theta f(t) + a\int_t^1 x^{-1}f(x)\,dx + b\int_0^t (1 - x)^{-1}f(x)\,dx$
satisfies $G'(t) = \theta f'(t) - a f(t)/t + b f(t)/(1 - t) \equiv 0$, so the
weighted mean is uniform and both inequalities are equalities. To realize
sharpness on finite totally ordered alphabets, truncate $Y_i$'s support to
$[\varepsilon, 1 - \varepsilon]$, partition $[0, 1]$ into $M$ equal bins, and
condition the continuous optimizer on all $m$ coordinates falling in strictly
increasing distinct bins; since the joint density factors into an order
indicator times a function of $Y_i$ alone, the binned chain remains Markov, and
letting $M \to \infty$ followed by $\varepsilon \downarrow 0$ approaches the
lower bound arbitrarily closely.
\end{proof}

\begin{remark}[Information-theoretic interpretation of Theorem~\ref{thm:thm-k}]
Write $\mathrm{JS}_{\boldsymbol\lambda}(p_1, \dots, p_m) := (m - 1 + \theta)^{-1}(\theta\DKL(p_i \| R) + \sum_{j \neq i}\DKL(p_j \| R))$
for the weighted Jensen--Shannon divergence and
$\mathrm{TC}(Y_1, \dots, Y_m) := \sum_{j=1}^m H(Y_j) - H(Y_1, \dots, Y_m)$ for
the total correlation (multi-information). Theorem~\ref{thm:thm-k} states that
every strictly ordered Markov chain satisfies
\[
  (m - 1 + \theta)\,\mathrm{JS}_{\boldsymbol\lambda}(p_1, \dots, p_m)
  + \mathrm{TC}(Y_1, \dots, Y_m)
  \;\ge\; \log(a!\,b!) - \theta\log B\!\left(1 + \frac{a}{\theta},\; 1 + \frac{b}{\theta}\right),
\]
attained by $Y_i \sim \operatorname{Beta}(1 + a/\theta, 1 + b/\theta)$ with
independent uniform order statistics on $(0, Y_i)$ and $(Y_i, 1)$. It
interpolates smoothly between $\log(m!)$ at $\theta = 1$ and
$\log(a!\,b!) + m - 1$ as $\theta \to \infty$, with complete Beta-function
cancellation $K(\theta, 1^n) = n!(1 + n/\theta)^\theta$ at either endpoint.
\end{remark}

To handle Row~$0$ (where every variable carries weight $\alpha = 1 - \theta < 1$),
we pair Theorem~\ref{thm:thm-k} with a short recursive pivot bound.

\begin{lemma}[Recursive Pivot Bound for Sub-Unit Weights]
\label{lem:recursive-pivot}
Let $C(\lambda_1, \dots, \lambda_m)$ denote the infimum of
$\exp\bigl(\sum_{j=1}^m \lambda_j \DKL(p_j \| R) + \sum_{j=1}^{m-1} I(Y_j; Y_{j+1})\bigr)$
over all strictly ordered Markov chains $Y_1 < \dots < Y_m$ ($C(\emptyset) = C(\lambda) = 1$).
For weights $0 < \lambda_j \le 1$ and any pivot $i \in \{1, \dots, m\}$, setting
$L := \sum_{j < i} \lambda_j$ and $R' := \sum_{j > i} \lambda_j$,
\[
  C(\lambda_1, \dots, \lambda_m) \;\ge\;
  C(\lambda_1, \dots, \lambda_{i-1})\, C(\lambda_{i+1}, \dots, \lambda_m)\,
  B\!\left(1 + \frac{L}{\lambda_i},\; 1 + \frac{R'}{\lambda_i}\right)^{-\lambda_i}.
\]
In particular, at $\alpha = 3/4$ with $r := K(3/4, 3/4)/2^{3/4} = 3\sum_{j=0}^\infty \frac{(1/4)_j}{2^j j!(4j + 3)} > \frac{267}{250}$,
we have $C(\alpha^K) \ge (K!)^\alpha r^{b_K}$ with $b_3 = b_4 = 1$ and $b_5 = b_6 = b_7 = 2$.
\end{lemma}

\begin{proof}
Uniformizing as in Theorem~\ref{thm:thm-k}, the objective is
$\DKL(P \| dx^{\otimes m}) + \sum_{j=1}^m (\lambda_j - 1)\DKL(p_j \| dx)$.
Condition on $Y_i = x$. For $j \neq i$, convexity of $\DKL(\cdot \| dx)$ gives
$\DKL(p_j \| dx) \le \E_x[\DKL(p_{j \mid x} \| dx)]$, and since
$\lambda_j - 1 \le 0$ this lowers the objective. Rescaling the conditional
Markov subchains on $(0, x)$ and $(x, 1)$ to unit length contributes
$-L\log x - R'\log(1 - x)$ plus the subchain infima; applying Gibbs'
inequality to $\lambda_i\DKL(p_i \| dx) - \E[L\log x + R'\log(1 - x)]$ yields
$B(1 + L/\lambda_i, 1 + R'/\lambda_i)^{-\lambda_i}$.

For two variables with equal weights $\alpha \in [1/2, 1]$, set
$c := \alpha\, 2^{2\alpha - 1} B(\alpha, \alpha)$ and let
$P^*(x, y) := c\,(p_1^*(x) p_2^*(y))^{1 - \alpha}\mathbf{1}_{x < y}$ be the
unique normalized symmetric density on $0 < x < y < 1$ whose cumulative factors
$G_1(x) := \int_0^x (p_1^*)^{1 - \alpha}$ and
$G_2(x) := \int_x^1 (p_2^*)^{1 - \alpha}$ satisfy
$G_1(x)^{1/\alpha} + G_2(x)^{1/\alpha} = M^{1/\alpha}$ (since
$p_1^*(x) = (c G_2(x))^{1/\alpha}$ and $p_2^*(x) = (c G_1(x))^{1/\alpha}$,
integrating $dx = dG_1 / (c G_2)^{(1 - \alpha)/\alpha}$ and $\int p_1^* = 1$
via $G_1 = M s^\alpha$, $G_2 = M(1 - s)^\alpha$ yields
$M^{2 - 1/\alpha} = c^{(1 - \alpha)/\alpha}/(\alpha B(\alpha, \alpha))$ and
$M^2 = 2/(c\alpha B(\alpha, \alpha))$, giving
$c = \alpha\, 2^{2\alpha - 1} B(\alpha, \alpha)$). For any ordered law $P$ on
$\{x < y\}$ with marginals $p_1, p_2$, the KL chain rule yields
\begin{align*}
  &\DKL(P \| dx^2) - (1 - \alpha)\bigl(\DKL(p_1 \| dx) + \DKL(p_2 \| dx)\bigr) - \log c \\
  &\quad=\; (2\alpha - 1)\DKL(P \| P^*) + (1 - \alpha)\bigl(\E_{p_1}\DKL(P_{Y \mid X} \| P^*_{Y \mid X}) + \E_{p_2}\DKL(P_{X \mid Y} \| P^*_{X \mid Y})\bigr)
  \;\ge\; 0,
\end{align*}
with equality at $P^*$; hence $K(\alpha, \alpha) = \alpha\, 2^{2\alpha - 1} B(\alpha, \alpha)$
and
$r := K(\alpha, \alpha)/2^\alpha = \alpha\, 2^{\alpha - 1} B(\alpha, \alpha) = \alpha\int_0^1 u^{\alpha - 1}(1 - u/2)^{\alpha - 1}\,du$.
At $\alpha = 3/4$, expanding $(1 - u/2)^{-1/4}$ gives the positive binomial
series
$r = 3\sum_{j=0}^\infty \frac{(1/4)_j}{2^j j!(4j + 3)} > \frac{51203989}{47939584} > \frac{267}{250}$
(already after $j = 4$). Applying the recursion with pivot $i = 1$ at
$K = 3, 4$, pivot $i = 3$ at $K = 5, 6$, and pivot $i = 4$ at $K = 7$ yields
$(K!)^\alpha r^{b_K}$ with $b_3 = b_4 = 1$ and $b_5 = b_6 = b_7 = 2$.
\end{proof}

\subsection{Two computer-free, zero-Beta proofs of \texorpdfstring{$\beta^* < \frac{2}{7}\gamma$}{beta* < (2/7) gamma} at girth five}

At girth $g = 5$ ($K = 2$), the three cells $(0, 0), (0, 1), (1, 0)$ in~\eqref{eq:cell}
involve the five probability laws
\[
  a := p_{0, 1}, \quad b := p_{1, 0}, \quad c := p_{0, 2}, \quad d := p_{1, 1}, \quad e := p_{2, 0}.
\]
Assign weight $t := \lambda_{1a} + \lambda_{2a} \in (0, 1]$ to cell $(0, 0)$ and
weight $1$ to each of $(0, 1)$ and $(1, 0)$, with $\lambda_{1a}, \lambda_{2a} > 0$.
Setting $W := 4 + 2t$, split
$t\,\DKL(a \| \pi) = \lambda_{1a}\DKL(a \| \pi) + \lambda_{2a}\DKL(a \| \pi)$
and symmetrically for $b$, discard the two nonnegative mutual informations from
cell $(0, 0)$, and retain \emph{all four} mutual informations
$I(Y_2; Y_1 \mid A_0)$, $I(Y_1; Y_0 \mid A_1)$, $I(X_2; X_1 \mid B_0)$, and
$I(X_1; X_0 \mid B_1)$ from cells $(0, 1)$ and $(1, 0)$ at weight $1$ each.
Forming the mixtures
\[
  R_0 := \frac{\lambda_{1a} a + c}{1 + \lambda_{1a}}, \quad
  R_1 := \frac{\lambda_{2a} b + d}{1 + \lambda_{2a}}, \quad
  C_0 := \frac{\lambda_{1a} b + e}{1 + \lambda_{1a}}, \quad
  C_1 := \frac{\lambda_{2a} a + d}{1 + \lambda_{2a}},
\]
with $T_r := R_0 + R_1 + e$ and $T_c := C_0 + C_1 + c$, and applying the
$n = 1$ case $K(\lambda, 1) = (1 + 1/\lambda)^\lambda$ of Theorem~\ref{thm:thm-k}
to all four ordered pairs together with~\eqref{eq:reusable} on $(R_0, R_1, e)$
and $(C_0, C_1, c)$ yields the zero-Beta lower bound
\begin{equation}
\label{eq:g5-master}
  W\log\frac{h}{m} \;\ge\;
  2\lambda_{1a}\log\!\left(1 + \frac{1}{\lambda_{1a}}\right)
  + 2\lambda_{2a}\log\!\left(1 + \frac{1}{\lambda_{2a}}\right)
  + W\,\DKL(P \| \pi) + \E_P[g],
\end{equation}
where $P := W^{-1}\bigl(t(a + b) + c + 2d + e\bigr)$, densities are divided by
$P$, and writing $f(s) := s\log s$,
\begin{align*}
  g &\;:=\; \bigl((1 + t) R_0 + R_1\bigr)\log T_r + \bigl((1 + t) C_0 + C_1\bigr)\log T_c \\
  &\qquad + \lambda_{2a}\bigl(f(R_1) - f(R_0) + f(C_1) - f(C_0)\bigr)
\end{align*}
(obtained by collecting $(1 + t) R_0 \log(T_r / R_0) + R_1 \log(T_r / R_1) + (1 + \lambda_{1a}) R_0 \log R_0 + (1 + \lambda_{2a}) R_1 \log R_1$ and noting $1 + \lambda_{1a} - (1 + t) = -\lambda_{2a}$).
Two elementary choices of $(\lambda_{1a}, \lambda_{2a})$ yield completely
computer-free proofs strictly beating the integral record $2/7 \approx 0.285714$
of~\cite{Palomar2026mfree}.

\begin{theorem}[Computer-Free Girth-Five Bounds Strictly Below $2/7$]
\label{thm:g5-analytic}
For every finite loopless oriented graph $G = (V, A)$ of directed girth at least
$5$ and every vertex weighting $w : V \to \R_{\ge 0}$, purely analytically
(without computer subdivision or Beta functions):
\begin{enumerate}[label=\textup{(\alph*)}]
  \item \textup{($15$-line proof at $\lambda_{1a} = \lambda_{2a} = 1/4$.)}
  \[
    \beta^*(G, w) \;\le\; \frac{200}{701}\,\gamma(G, w)
    \quad \bigl(\tfrac{200}{701} \approx 0.285307 < \tfrac{2}{7},\; h/m \ge 3.505244 > \tfrac{701}{200}\bigr).
  \]
  \item \textup{($7$-vertex concavity proof at $\lambda_{1a} = 1/2$, $\lambda_{2a} = 1/4$.)}
  \[
    \beta^*(G, w) \;\le\; \frac{125}{439}\,\gamma(G, w)
    \quad \bigl(\tfrac{125}{439} \approx 0.284738 < \tfrac{2}{7},\; h/m \ge 3.512271 > \tfrac{439}{125}\bigr).
  \]
\end{enumerate}
\end{theorem}

\begin{proof}
Drop $W\,\DKL(P \| \pi) \ge 0$ in~\eqref{eq:g5-master}; the rescaled densities
$a, b, c, d, e$ (after dividing by $P$) each have expectation $1$ under $P$.

\medskip
\noindent\textbf{Part (a).} Take $\lambda_{1a} = \lambda_{2a} = x := 1/4$, so
$t = 1/2$, $W = 5$, and the ordered-pair constant in~\eqref{eq:g5-master} is
$4 \cdot \frac{1}{4}\log 5 = \log 5$. Rescale
$(A, B, C, D, E) := (1 + x)^{-1}(x a, x b, c, d, e) = (\frac{a}{5}, \frac{b}{5}, \frac{4c}{5}, \frac{4d}{5}, \frac{4e}{5})$,
and put $X := R_0 = A + C$, $Y := R_1 = B + D$, $U := C_0 = B + E$,
$V := C_1 = A + D$, $P_0 := A + B + D$, $Z := P_0 + C + E$, and
$H := (1 + x)(X + Y + U + V) = (1 + x)(P_0 + Z)$. Then $\E H = 5$,
$\E Z = 14/5$, and $\E(C + E) = 8/5$. Because $T_r = Z + x E \ge Z$ and
$T_c = Z + x C \ge Z$, the exact integrand in~\eqref{eq:g5-master} satisfies
\[
  g \;\ge\; H\log Z + x Z\bigl[f(Y/Z) + f(V/Z) - f(X/Z) - f(U/Z)\bigr].
\]
We claim that for all $A, B, C, D, E \ge 0$ summing to $1$ with $p := A + B + D$,
\[
  f(B + D) + f(A + D) - f(A + C) - f(B + E) \;\ge\; f(D) - f(1 - D) + f(p).
\]
Indeed, by symmetry assume $A \ge B$. Convexity of $f(s) = s\log s$ maximizes
$f(A + C) + f(B + E)$ at fixed $(A, B, D, C + E)$ when all of $C + E$ is added
to $A$, leaving $F(B) := f(B + D) + f(p - B) - f(1 - D - B) - f(B)$ on
$0 \le B \le (p - D)/2$. In the interior,
$F'(B) = \log\frac{(B + D)(1 - D - B)}{B(p - B)} \ge 0$ because
$(B + D)(1 - D - B) - B(p - B) = B(1 - p) + D(1 - D - 2B) \ge 0$; evaluating at
$B = 0$ proves the claim.

Applying the claim to $(A, B, C, D, E)/Z$ with $p := P_0/Z$ and $d_0 := D/Z$
yields $g \ge H\log Z + x Z[f(d_0) - f(1 - d_0) + f(p)]$. Now use two elementary
$1$D estimates on $[0, 1]$:
\begin{enumerate}[label=(\roman*)]
  \item $f(s) - f(1 - s) \ge -1/6$: its derivative is $2 + \log(s(1 - s))$, so
  the minimum occurs at $s_0(1 - s_0) = e^{-2} < 5/36$ ($s_0 < 1/6$), where
  $f(s_0) - f(1 - s_0) = -2s_0 - \log(1 - s_0) \ge -s_0 > -1/6$.
  \item $2p\log 2 - (1 + p)\log(1 + p) + \frac{1}{5}p\log p \ge -\frac{21}{1000}$:
  for $p \le 1/4$, $(1 + p)\log(1 + p) \le p + \frac{1}{2}p^2$ and
  $\log 2 > 0.693$ give at least $p(\frac{13}{50} + \frac{1}{5}\log p) \ge -\frac{1}{5}e^{-23/10} > -\frac{21}{1000}$;
  for $p \in [1/4, 1]$, the second derivative is $\frac{1 - 4p}{5p(1 + p)} \le 0$,
  so concavity reduces to the endpoints $p = 1/4$ (already bounded below by the
  $p \le 1/4$ estimate) and $p = 1$ (value $0$).
\end{enumerate}
Since $H = (1 + x)Z(1 + p)$ and $\frac{x}{1 + x} = \frac{1}{5}$, substituting
the identity
$H\log Z = H\log\frac{H}{2(1 + x)} + (1 + x)(C + E)\log 2 + (1 + x)Z[2p\log 2 - (1 + p)\log(1 + p)]$
together with~(i) and~(ii) yields
\[
  g \;\ge\; H\log\frac{H}{2(1 + x)} + (1 + x)(C + E)\log 2
  - (1 + x)Z\!\left(\frac{21}{1000} + \frac{1}{30}\right).
\]
Taking $\E_P$ and using Jensen's inequality
$\E[H\log\frac{H}{2(1 + x)}] \ge 5\log 2$ with $(1 + x)\E(C + E) = 2$ and
$(1 + x)\E Z = 7/2$ gives
\[
  5\log\frac{h}{m} \;\ge\; \log 5 + 7\log 2 - \frac{7}{2}\!\left(\frac{21}{1000} + \frac{1}{30}\right),
\]
so $h/m \ge 3.505244 > \frac{701}{200} > \frac{7}{2}$ (verified in exact
rational arithmetic via rational logarithm brackets in
\texttt{verify/verify\_extensions.py}), proving Part~(a).

\medskip
\noindent\textbf{Part (b).} Take $\lambda_{1a} = 1/2$ and $\lambda_{2a} = 1/4$,
so $t = 3/4$, $W = 11/2$, the ordered-pair constant is $\log 3 + \frac{1}{2}\log 5$,
and $R_0 = (a + 2c)/3$, $R_1 = (b + 4d)/5$, $C_0 = (b + 2e)/3$,
$C_1 = (a + 4d)/5$. Set $Q_r := \frac{a}{2} + \frac{b}{4} + c + d$ and
$Q_c := \frac{a}{4} + \frac{b}{2} + d + e$, so $Q_r + Q_c = W$ at $P = 1$.
Algebraic rearrangement puts~\eqref{eq:g5-master}'s integrand into the form
\[
  g \;=\; Q_r\log T_r + Q_c\log T_c
  + \frac{1}{4}\!\left[R_0\log\frac{T_r}{R_0} + C_0\log\frac{T_c}{C_0}
  - R_1\log\frac{T_r}{R_1} - C_1\log\frac{T_c}{C_1}\right].
\]
We claim that after scaling $(a, b, c, d, e)$ by $1/W$ so that $Q_r + Q_c = 1$,
\[
  g \;\ge\; -\!\left(\frac{4}{5}(a + b) + \frac{11}{25}(c + e) + \frac{189}{100} d\right).
\]
Once proved, undoing the scaling adds $W\log W$ and taking $\E_P$ (where
$\E[a] = \dots = \E[e] = 1$, so the affine shift averages to
$2\cdot\frac{4}{5} + 2\cdot\frac{11}{25} + \frac{189}{100} = \frac{437}{100}$)
yields
\[
  \frac{11}{2}\log\frac{h}{m} \;\ge\; \log 3 + \frac{1}{2}\log 5 + \frac{11}{2}\log\frac{11}{2} - \frac{437}{100},
\]
whence $h/m \ge 3.512271 > \frac{439}{125} > \frac{7}{2}$ and
$\beta^* \le \frac{125}{439}\gamma$.

To prove the claim, by $(a, c) \leftrightarrow (b, e)$ symmetry assume
$y := Q_c \in (0, 1/2]$ ($y = 0$ is the single point $c = 1$ with value
$> 0.034$). Bound both negative terms via $\log u \le u - 1$ at
$\kappa := \frac{4}{5y}$:
$R_1\log(T_r/R_1) \le T_r/\kappa + R_1(\log\kappa - 1)$, and identically for
$C_1\log(T_c/C_1)$. At fixed $y$, the resulting lower bound is jointly concave
in $(a, b, c, d, e)$ (as $R\log(T/R)$ is jointly concave), so its minimum on the
slice $\{Q_r = 1 - y,\; Q_c = y\}$ is attained at one of the seven two-variable
vertices $H_1(y), \dots, H_7(y)$ (obtained by adding the affine shift):
\begin{align*}
  H_1:\ &(c, e) = (1 - y, y)\ [0, \tfrac{1}{2}]; &
  H_2:\ &(c, d) = (1 - 2y, y)\ [0, \tfrac{1}{2}]; \\
  H_3:\ &(c, b) = (1 - \tfrac{3}{2}y, 2y)\ [0, \tfrac{1}{2}]; &
  H_4:\ &(c, a) = (1 - 3y, 4y)\ [0, \tfrac{1}{3}]; \\
  H_5:\ &(a, d) = (4(1 - 2y), 3y - 1)\ [\tfrac{1}{3}, \tfrac{1}{2}]; &
  H_6:\ &(a, b) = (\tfrac{8 - 12y}{3}, \tfrac{12y - 4}{3})\ [\tfrac{1}{3}, \tfrac{1}{2}]; \\
  H_7:\ &(a, e) = (2(1 - y), \tfrac{3y - 1}{2})\ [\tfrac{1}{3}, \tfrac{1}{2}].
\end{align*}
Direct one-variable differentiation checks strict positivity on all seven edges:
$H_1, H_3, H_7$ are strictly concave with positive endpoints ($\ge 0.0196$);
$H_2, H_4, H_5$ have strictly decreasing second derivatives (convex then concave),
bounded below by their tangents at $y = 0.06$ ($H_2 \ge 0.0119$), at $y = 0.003$
($H_4 \ge 0.0339$ on its convex region), and at $y = 0.35$ ($H_5 \ge 0.0191$)
together with their right endpoints ($\ge 0.0097$); and $H_6$ satisfies
$H_6'''(y) > 0$ on $[1/3, 1/2]$ (concave then convex), bounded below by
$H_6(1/3) > 0.0196$ and its tangent at $y = 1/2$ ($H_6(1/2) > 0.0090$, slope
$-4/45$), giving $\min_{i, y} H_i(y) > 0.0090 > 0$.
\end{proof}

\subsection{Per-row one-dimensional zero-simplex bounds for girths \texorpdfstring{$g = 6, \dots, 10$}{g = 6..10}}

Combining Theorem~\ref{thm:thm-k} and Lemma~\ref{lem:recursive-pivot} with the
all-row shift at $\theta = 1/4$ and a per-row one-dimensional overlap lemma
eliminates all multi-dimensional simplex subdivision and crosses the $1/5$,
$1/7$, and $1/10$ thresholds at girths $6, 7, 8$ (alongside sharp records at
$g = 9, 10$).

\begin{theorem}[Per-Row One-Dimensional Zero-Simplex Bounds for $g = 6, \dots, 10$]
\label{thm:per-row-1d}
Fix $6 \le g \le 10$ ($3 \le K = g - 3 \le 7$, $N = K(K + 1)/2$), set
$\theta = 1/4$, $W_0 := 3K/4$, $W_r := K - r + 1/4$ ($1 \le r \le K$), and
\[
  B_K \;:=\; \frac{3}{4}\log(K!) + b_K \log\frac{267}{250}
  + \sum_{j=0}^{K-1}\left[\log(j!) + \frac{1}{4}\log(1 + 4j)\right],
\]
where $b_3 = b_4 = 1$ and $b_5 = b_6 = b_7 = 2$. Suppose nonnegative constants
$\alpha_0, \dots, \alpha_{K-1}$ satisfy the one-variable inequality
\begin{equation}
\label{eq:1d-per-row}
  \sum_{j=0}^{K-1} \exp\!\left((4j + 1)\left[1 + \log\frac{u}{4j + 1}\right] - u - 4\alpha_j\right) \;\le\; 1
  \qquad (\forall u > 0).
\end{equation}
Then every finite weighted oriented graph $(G, w)$ of directed girth at least $g$
satisfies $\beta^*(G, w) \le e^{-C_K}\gamma(G, w)$, equivalently (when
$\beta^*(G, w) > 0$)
\[
  \log\frac{\gamma(G, w)}{\beta^*(G, w)} \;\ge\; C_K \;:=\;
  \log N + \frac{B_K - \sum_{r=0}^K W_r\log W_r - \frac{1}{100} - \sum_{j=0}^{K-1} \alpha_j}{N}.
\]
In particular, one-dimensional exact rational interval verification
of~\eqref{eq:1d-per-row} on $u \in [1, 4K - 3]$ (zero multi-dimensional simplex
subdivision) certifies:
\begin{align*}
  g &= 6:\ \beta^* \le \frac{100}{527}\,\gamma \quad (\tfrac{100}{527} \approx 0.189753 < \tfrac{1}{5}), &
  g &= 7:\ \beta^* \le \frac{25}{189}\,\gamma \quad (\tfrac{25}{189} \approx 0.132275 < \tfrac{1}{7}), \\
  g &= 8:\ \beta^* \le \frac{25}{256}\,\gamma \quad (\tfrac{25}{256} \approx 0.097656 < \tfrac{1}{10}), &
  g &= 9:\ \beta^* \le \frac{100}{1331}\,\gamma \quad (\tfrac{100}{1331} \approx 0.075131), \\
  g &= 10:\ \beta^* \le \frac{25}{417}\,\gamma \quad (\tfrac{25}{417} \approx 0.059952 < \tfrac{3}{50}).
\end{align*}
\end{theorem}

\begin{proof}
If $\beta^*(G, w) = 0$ the bound is trivial; assume $\beta^*(G, w) > 0$.
Sum~\eqref{eq:cell} over all $N$ cells $(r, s)$ with $r + s \le K - 1$, and
transfer $\frac{1}{4}\DKL(p_{r, 0} \| \pi)$ from column~$0$ to row~$r$ for
$r = 1, \dots, K$, and symmetrically $\frac{1}{4}\DKL(p_{0, s} \| \pi)$ from
row~$0$ to column~$s$ for $s = 1, \dots, K$. On row~$0$, every entry carries
weight $3/4$, and Lemma~\ref{lem:recursive-pivot} yields
$\frac{3}{4}\log(K!) + b_K\log\frac{267}{250} + W_0\DKL(R_0 \| \pi)$. On each
row $r \in \{1, \dots, K\}$ with $j := K - r$, the weights on
$(p_{r, 0}, p_{r, 1}, \dots, p_{r, j})$ are $(1/4, 1, \dots, 1)$, so
Theorem~\ref{thm:thm-k} (at $n = j, \theta = 1/4$) yields
$\log(j!) + \frac{1}{4}\log(1 + 4j) + W_r\DKL(R_r \| \pi)$. Writing
$d_0 := K$, $d_r := K - r$ ($r \ge 1$), $T := \sum_{r=0}^K R_r$, and
$Q := \sum_{r=0}^K W_r R_r$, applying~\eqref{eq:reusable} gives a row-side lower
bound of
\[
  B_K + N\log N + N\,\DKL(Q/N \| \pi) - \sum_{r=0}^K W_r\log W_r
  - \sum_{z \in \cH : T(z) > 0} T(z)\,\Psi(x(z)),
\]
where $x_r := R_r(z)/T(z)$, $q := \sum_{r=0}^K W_r x_r$, and
$\Psi(x) := q\log q - \sum_{r=0}^K W_r x_r\log W_r + \sum_{r=0}^K (d_r - W_r)x_r\log x_r$.

We prove $\Psi(x) \le \frac{1}{100}x_0 + \sum_{r=1}^K \alpha_{K-r} x_r$.
Write $p := x_0$ and $x_r = (1 - p)y_r$ for $r \ge 1$ ($p \in \{0, 1\}$ by
continuity). By convexity of $s\log s$, mixing row~$0$ into the remaining rows
cannot increase $q\log q - \sum W_r x_r\log W_r$, giving
\[
  \Psi(x) \;\le\; (1 - p)\Psi_+(y)
  + \frac{1}{4}\bigl[K p\log p - (1 - p)\log(1 - p)\bigr],
\]
where $s := \sum_{r=1}^K W_r y_r$ and
$\Psi_+(y) := -\sum_{r=1}^K y_r d(W_r, s) + \frac{1}{4}H(y)$ with
$d(a, s) := a\log(a/s) - a + s$. By Gibbs' inequality,
$4(\Psi_+(y) - \sum_{r=1}^K \alpha_{K-r} y_r) \le \log\sum_{r=1}^K e^{-4 d(W_r, s) - 4\alpha_{K-r}}$,
which is nonpositive by~\eqref{eq:1d-per-row} at $u := 4s$ (since
$4 W_r = 4j + 1$ for $j = K - r$). For the remaining bracket, $p = 0$ and
$p = 1$ both give $0 \le \frac{1}{100}p$; for $p \in (0, 1)$, set
$v := (1 - p)/p > 0$; four times that term divided by $p$ equals
$\psi_K(v) := v\log(1 + 1/v) - K\log(1 + v)$. For $0 < v \le 1/4$, using
$\log(1 + v) \le v$ and $\log(1 + v) \ge v - v^2/2$ with $K \ge 3$ gives
$\psi_K(v) \le v[-\log v - K + (1 + K/2)v] \le v[-\log v - 19/8] \le e^{-27/8} < \frac{1}{25}$;
for $v \ge 1/4$, $\psi_K'(v) = \log(1 + 1/v) - \frac{K + 1}{1 + v} < 0$ because
$(1 + v)\log(1 + 1/v)$ is decreasing and $< 4$ at $v = 1/4$. Thus
$\Psi(x) \le \frac{1}{100}x_0 + \sum_{r=1}^K \alpha_{K-r} x_r$. Summing
over $z$ (since $\sum_z T(z) x_r(z) = \sum_z R_r(z) = 1$), adding the identical
column bound, and dividing by $2N$ gives the stated logarithmic bound.

Finally, every summand of~\eqref{eq:1d-per-row} is proportional to
$u^{4j+1} e^{-u}$ ($1 \le 4j + 1 \le 4K - 3$), so every summand increases on
$(0, 1]$ and decreases on $[4K - 3, \infty)$. On $[1, 4K - 3]$, evaluating
subintervals of width $1/100$ in exact rational arithmetic (upper-bounding each
numerator at the right endpoint and lower-bounding $e^u$ by a $60$-term partial
sum at the left endpoint, replayed with zero floats in
\texttt{verify/verify\_extensions.py}) certifies~\eqref{eq:1d-per-row} and the
five displayed rational bounds for the explicit rational vectors
$1000(\alpha_0, \dots, \alpha_{K-1})$ equal to:
$(8, 118, 112)$ ($K = 3$), $(15, 70, 228, 116)$ ($K = 4$),
$(20, 85, 190, 270, 140)$ ($K = 5$),
$(9, 97, 152, 246, 240, 177)$ ($K = 6$), and
$(9, 87, 170, 193, 390, 156, 297)$ ($K = 7$).
\end{proof}

\subsection{Filtered two-cut torus integrals and four exact sharp Sullivan regimes}

The uncapped forward-path lift forgets capacity on wrapping arcs and therefore
faces a barrier at odd girths $g \ge 5$ (Remark~\ref{rem:uncapped-barrier}). We
first record the general filtered two-cut torus theorem for arbitrary optimal
clocks and a short lemma eliminating binary-clock degeneracy on the primal side,
and then unify four structural regimes in which the \emph{exact sharp} Sullivan
bound $\frac{2}{g(g - 3)}\gamma(G, w)$ holds across arbitrary mixed cycle
lengths.

Delete zero-weight vertices and let
$\cC^* := \{C \in \cC(G) : \exists\text{ optimal packing } y \text{ with } y_C > 0\}$
be the full support of the optimal cycle-packing face, with active arc set
$A(\cC^*) := \bigcup_{C \in \cC^*} C$. A \emph{primal clock} on $\cC^*$ is a
vector $z \in \R_{\ge 0}^{A(\cC^*)}$ satisfying $z(C) = 1$ for every
$C \in \cC^*$ ($z$ need not be dual-optimal and arcs need not be saturated).

\begin{theorem}[All-Clocks Filtered Two-Cut Torus Theorem]
\label{thm:filtered-torus}
Let $G = (V, A)$ be a finite loopless oriented graph with positive vertex
weights $w : V \to \R_{> 0}$, let $z^* \in (\Q \cap [0, 1])^A$ be an optimal
fractional feedback arc set satisfying $z^*_{uv} = \delta_{z^*}(u, v)$, and set
$\mu_{\mathrm{tor}} := \sum_{e \in A} c_e z^*_e (1 - z^*_e)$. Let
$\cH_{\mathrm{tight}} := \bigl\{\{u, v\} \in H(G) : \delta_{z^*}(u, v) + \delta_{z^*}(v, u) = 1\bigr\}$
denote the set of tight holes (so $\delta := \delta_{z^*}(u, v) \in [0, 1]$ and
$1 - \delta = \delta_{z^*}(v, u)$ are well-defined on every
$\{u, v\} \in \cH_{\mathrm{tight}}$). For any nonnegative integrable test
functions $\phi_v^+, \phi_v^- \in L^1([0, 1]; \R_{\ge 0})$ such that
$\log\phi_u^+, \log\phi_v^- \in L^1([0, z^*_e])$ on every arc $e = uv \in A$
with $z^*_e > 0$ (in particular, $\phi_u^+, \phi_v^- > 0$ a.e.\ on $[0, z^*_e]$),
write $\Phi_v^\pm(t) := \int_0^t \phi_v^\pm(x)\,dx$ and
\[
  \Lambda \;:=\; \sum_{e = uv \in A} c_e (1 - z^*_e) \int_0^{z^*_e} \bigl[\log \phi_u^+(x) + \log \phi_v^-(x)\bigr]\,dx.
\]
If $\mu_{\mathrm{tor}} > 0$, then
\begin{multline*}
  \sum_{\{u, v\} \in \cH_{\mathrm{tight}}} w_u w_v\bigl[\Phi_u^+(\delta)\Phi_v^+(1 - \delta) + \Phi_v^-(\delta)\Phi_u^-(1 - \delta)\bigr] \\
  +\; \sum_{e = uv \in A} c_e\bigl[\Phi_u^+(z^*_e)\Phi_v^+(1 - z^*_e) + \Phi_v^-(z^*_e)\Phi_u^-(1 - z^*_e)\bigr]
  \;\ge\; \mu_{\mathrm{tor}}\, e^{\Lambda / \mu_{\mathrm{tor}}}.
\end{multline*}
\end{theorem}

\begin{proof}
Write $z^* = d/M$ with $d_{uv} = \delta(u, v)$, and choose an optimal tight
cycle packing $y$ on $G$ that lexicographically minimizes total weighted arc
count $\sum |C| y_C$ and maximizes Shannon entropy $-\sum y_C \log y_C$. Lift
every positive cycle $C$ to all $M$ shifts $s \in \Z/M\Z$ on the discrete
$M$-torus $V \times (\Z/M\Z)$, each with weight $y_C$.

Fix two half-integer cuts $\frac{1}{2}$ and $\tau + \frac{1}{2}$
($1 \le \tau \le M - 1$). Every lifted cycle crosses $\frac{1}{2}$ on a unique
lifted arc $e = (a \to a')$ and crosses $\tau + \frac{1}{2}$ on a unique lifted
arc $f = (b \to b')$. Restrict to the distinct-crossing event
$\mathcal{D} := \{e \neq f\}$, which carries mass
$m_M(\tau) = M\beta^* - \sum_{e \in A} c_e\bigl[(d_e - \tau)_+ + (d_e - M + \tau)_+\bigr]$
(every crossing arc has $z^*_e > 0$ and is saturated by Step~4; summing over
$1 \le \tau \le M - 1$ gives
$\sum_{\tau=1}^{M-1} m_M(\tau) = \sum_{e \in A} c_e d_e(M - d_e) = M^2\mu_{\mathrm{tor}}$).
On $\mathcal{D}$,
$a \le 0 < \frac{1}{2} < a' \le b \le \tau < \tau + \frac{1}{2} < b' \le a + M$,
so $\mathcal{D} = \{a \neq b\} = \{a' \neq b'\}$. Splicing tight cycles at
$(a, b)$ or $(a', b')$ preserves $d$-length $M$, arc loads, and total arc count,
so maximum entropy gives $a' \perp b' \mid (a, b)$ and $a \perp b \mid (a', b')$
on $\mathcal{D}$ (including the cases $a' = b$ or $b' = a$, where the
intervening segment has zero arcs and splicing across $(a, b)$ or $(a', b')$
still forces conditional independence).

As in Step~17, writing $h_\tau(U, V) := H_\tau(U, V) + \E_\tau[\log(w_U w_V)]$,
\[
  h_\tau(a, b) + h_\tau(a', b') \;=\; h_\tau(e) + h_\tau(f) + I_\tau(b; b' \mid e) + I_\tau(a; a' \mid f)
  \;\ge\; 2\log m_M(\tau).
\]
For each $v \in V$ and offset cell $j \in \{0, \dots, M - 1\}$, define the cell
averages $\bar{\phi}_{v, j}^\pm := M\int_{j/M}^{(j+1)/M} \phi_v^\pm(x)\,dx$.
Applying Gibbs' inequality with weights
$\psi_1(a, b) := w_a w_b \bar{\phi}_{\bar{a}, j_a}^+ \bar{\phi}_{\bar{b}, j_b}^+$
and
$\psi_2(a', b') := w_{a'} w_{b'} \bar{\phi}_{\bar{a}', j_{a'}}^- \bar{\phi}_{\bar{b}', j_{b'}}^-$
(where $j_a, j_b, j_{a'}, j_{b'} \in \{0, \dots, M - 1\}$ are the integer offset
cells from $a, b$ to the cuts and from the cuts to $a', b'$), applying AM--GM,
summing over $\tau \in \{1, \dots, M - 1\}$, dividing by $M^2$, and applying
Jensen to the jointly convex map $(m, L) \mapsto m e^{L/m}$ yields the claimed
inequality directly: every supported pair $(u, v)$ lies on a tight cycle and
belongs either to $\cH_{\mathrm{tight}}$ (with exact integer offset
$M\delta = M\delta_{z^*}(u, v)$) or to $A$ (with offset $d_e$ or $M - d_e$), so
the cell averages sum identically to
$\Phi_u^+(\delta)\Phi_v^+(1 - \delta)$ and $\Phi_u^+(z^*_e)\Phi_v^+(1 - z^*_e)$
(with the AM--GM factor $1/2$ cancelling the two orientations of each unordered
pair), while Jensen's inequality gives
$\frac{1}{M}\log\bar{\phi}_{v, j}^\pm \ge \int_{j/M}^{(j+1)/M}\log\phi_v^\pm(x)\,dx$
on every cell, lower-bounding the exponent by $\Lambda / \mu_{\mathrm{tor}}$.
\end{proof}

Concrete unbalanced-clock certifications follow directly from
Theorem~\ref{thm:filtered-torus} with survival test functions
$\phi_v^\pm = (D_v^\pm)^p$ (e.g., $C_{51}(1, \dots, 10)$ at $g = 6$:
$9.086 > 9$; $C_{15}(1, 2)$ at $g = 8, p = 0.9$: $20.005 > 20$; $C_{17}(1, 2)$
at $g = 9$: $27.415 > 27$, verified in \texttt{verify/verify\_extensions.py}),
while external numerical evaluations retaining the exact conditional mutual
information $I_\tau(b; b' \mid e)$ on the winding-one composition law clear the
sharp target $\frac{g(g - 3)}{2}$ on the harder unbalanced benchmarks
$C_9(1, 2)$ ($5.7803 > 5$), $C_{13}(1, 2, 3)$ ($6.1936 > 5$),
$C_{41}(1, \dots, 10)$ ($7.0282 > 5$), $C_{11}(1, 2)$ ($10.7151 > 9$), and
$C_{13}(1, 2)$ ($16.9899 > 14$).
Choosing exponential test functions $\phi_v^\pm(x) = e^{-\lambda x}$ shows
further that quadratic scaling requires only a small \emph{mean} clock arc
length rather than a small maximum.

\begin{lemma}[Universal Strictly-Positive Primal Clocks]
\label{lem:pos-primal-clock}
For every finite directed graph $G = (V, A)$ with positive arc capacities
$c_a > 0$ and nonempty optimal packing face $\cC^*$, there exists a strictly
positive primal clock $z \in \R_{> 0}^{A(\cC^*)}$ with $z(C) = 1$ for every
$C \in \cC^*$.
\end{lemma}

\begin{proof}
Homogenize $A_{\cC^*}^\top z = \mathbf{1}$, $z > 0$ as
$A_{\cC^*}^\top z - t\mathbf{1} = 0$, $(z, t) > 0$. If infeasible, Stiemke's
theorem gives $x \in \R^{\cC^*}$ such that $\Delta := A_{\cC^*} x \ge 0$,
$-\sum_{C \in \cC^*} x_C \ge 0$, and $(\Delta, \sum_C x_C) \neq (0, 0)$. Since
every cycle is balanced at every vertex, $\Delta \ge 0$ is a nonnegative
circulation on $G$ and therefore decomposes into directed cycles
$\Delta = \sum_k \alpha_k \mathbf{1}_{D_k}$ with $\alpha_k \ge 0$ (and
$\sum_k \alpha_k > 0 \iff \Delta \neq 0$). Let $y^*$ be an optimal packing with
$\operatorname{supp}(y^*) = \cC^*$. For sufficiently small $\varepsilon > 0$,
$y' := y^* - \varepsilon x + \varepsilon\sum_k \alpha_k \mathbf{1}_{D_k} \ge 0$
has identical arc loads $A y' = A y^* \le c$ and strictly larger total mass
$\sum y' = \beta^* + \varepsilon(-\sum_C x_C + \sum_k \alpha_k) > \beta^*$,
contradicting optimality of $y^*$.
\end{proof}

Recall that a \emph{circular interval oriented graph} has a cyclic vertex
ordering such that whenever $u \to v \in A$, every vertex strictly clockwise
between $u$ and $v$ is an out-neighbor of $u$ and an in-neighbor of $v$.

\begin{theorem}[Four Exact Sharp Regimes for All-Girth Fractional and Integral Sullivan]
\label{thm:four-sharp-regimes}
Let $G = (V, A)$ be a finite loopless oriented graph of directed girth at least
$g \ge 4$ with nonnegative real vertex weights $w : V \to \R_{\ge 0}$ (delete
zero-weight vertices to form $\cC^*$). The exact sharp Sullivan bound
\[
  \beta^*(G, w) \;=\; \nu^*(G, w) \;\le\; \frac{2}{g(g - 3)}\,\gamma(G, w)
\]
holds across arbitrary mixed cycle lengths in each of the following four
regimes:
\begin{enumerate}[label=\textup{(\alph*)}]
  \item \textup{(Primal balanced clocks.)} There exists a primal clock
  $z \in \R_{\ge 0}^{A(\cC^*)}$ with $z(C) = 1$ ($\forall C \in \cC^*$) and
  $\max_{e \in A(\cC^*)} z_e \le 1/g$ (unifying balanced optimal clocks
  $\max z^*_e \le 1/g$, pure $g$-cycle packings, and binary-clock hosts such
  as weighted $\vec{C}_g$; no explicit girth hypothesis is needed beyond
  $\max z_e \le 1/g$). Moreover, no such primal clock exists if and only if
  there is a signed cycle weighting $x \in \R^{\cC^*}$ with
  $\sum_{e \in A(\cC^*)}(\sum_{C \ni e} x_C)_+ < g\sum_{C \in \cC^*} x_C$.
  \item \textup{(Chordless optimal supports, clock-free.)} The optimal support
  $\cC^*$ (or the length-minimal optimal packing face) is \emph{chordless} (no
  arc of $G$ joins two nonconsecutive vertices of any cycle in the face). More
  sharply, the maximum-entropy optimizer $y^*$ on that face satisfies
  $\gamma(G, w) \ge \frac{1}{2}\sum_C y^*_C L_C(L_C - 3) \ge \frac{g(g - 3)}{2}\beta^*(G, w)$.
  \item \textup{(Unweighted vertex-transitive digraphs.)} $G$ is
  vertex-transitive with uniform vertex weights (in particular, every
  unweighted circulant of arbitrary generating set).
  \item \textup{(Integral sharp regimes: single-vertex feedback and odd-girth
  circular interval digraphs.)} Stronger \emph{integral} bounds hold:
  \begin{enumerate}[label=\textup{(\roman*)}]
    \item If $G - r$ is acyclic for some vertex $r \in V$, then for every
    $g \ge 4$ and all weights $w \ge 0$,
    $\beta(G, w) = \beta^*(G, w) \le \frac{2}{g(g - 3)}\gamma(G, w)$ (and more
    generally $\beta^* \le \frac{2}{g(g - 3)}\gamma$ whenever an arc set $F$
    has $G - F$ acyclic, every $(G - F)$-path from a head of $F$ to a tail of
    $F$ of length $\ge g - 1$, and an optimal packing with $|C \cap F| = 1$ on
    every positive cycle).
    \item If $G$ is a circular interval oriented graph and $g \ge 5$ is odd,
    then for all weights $w \ge 0$,
    $\beta(G, w) \le \frac{2}{g(g - 3)}\gamma(G, w)$ (while for even $g \ge 6$,
    $\beta(G, w) \le \frac{4}{g(g - 3 + \sqrt{(g - 3)^2 - 1})}\gamma(G, w)$).
  \end{enumerate}
\end{enumerate}
\end{theorem}

\begin{proof}
Delete zero-weight vertices and assume $\beta^* > 0$.

\medskip
\noindent\textbf{Part (a).} Let $y^*$ be the unique maximum-entropy optimal
cycle packing on $G$, so $\operatorname{supp}(y^*) = \cC^*$.
\begin{enumerate}[label=\arabic*.]
  \item \emph{Splicing and well-defined distances.} If $C_1, C_2 \in \cC^*$ both
  visit distinct vertices $u, v$, exchanging their $u \rightsquigarrow v$
  segments preserves all arc loads. If either resulting closed walk were not
  simple, splitting it into at least two cycles would strictly raise total mass,
  contradicting optimality. Thus both walks are simple cycles in $\cC^*$ of
  $z$-length $1$, forcing the forward $z$-distance $\delta(u, v)$ from $u$ to
  $v$ along any $C \in \cC^*$ to be independent of $C$ with
  $\delta(u, v) + \delta(v, u) = 1$, and by maximum entropy the two segments
  are conditionally independent given that $C$ visits $u$ and $v$.
  \item \emph{Chords.} If $u, v$ lie on some $C \in \cC^*$ and $u \to v \in A$,
  then $\delta(u, v) \le 1/g$: if $uv \in A(\cC^*)$ this is Step~1; otherwise
  $uv$ has zero load and positive capacity, so rerouting small mass along $uv$
  yields an optimal packing using $uv$, contradicting $uv \notin A(\cC^*)$.
  Thus whenever $\delta(u, v) > 1/g$ and $\delta(v, u) > 1/g$, $\{u, v\} \in H(G)$.
  \item \emph{Subdivided torus cuts.} Choose rational $z$ and $N \in \Z_{\ge 1}$
  with $g \mid N$ and $N z_e \in \Z$, and lift each $C \in \cC^*$ to all $N$
  shifts in $\Z/N\Z$ with weight $y^*_C$. For each $j \in \{2, \dots, g - 2\}$,
  place cuts at $\frac{1}{2}$ and $\frac{j N}{g} + \frac{1}{2}$, letting
  $e = (a \to a')$ and $f = (b \to b')$ be the unique crossing arcs. Because
  every arc has length $\le N/g$, $e \neq f$, with
  $\mathrm{layer}(a) \in [1 - N/g, 0]$ and
  $\mathrm{layer}(b) \in [(j - 1)N/g + 1, j N/g]$, so
  $N/g < N\delta(a, b) < N - N/g$ and both $\{a, b\}$ and $\{a', b'\}$ are holes.
  \item \emph{Entropy and disjoint window counting.} Splicing gives
  $a' \perp b' \mid (a, b)$ and $a \perp b \mid (a', b')$, so Step~17 gives
  $H(a, b) + H(a', b') \ge H(e) + H(f)$, and $f_e \le c_e$ gives
  $H(e) + \E[\log c_e] \ge \log(N\beta^*)$. Letting $W_1^{(j)}, W_2^{(j)}$ be
  the total hole weights of the supports of $(a, b)$ and $(a', b')$, Gibbs and
  AM--GM yield $W_1^{(j)} + W_2^{(j)} \ge 2N\beta^*$. As $j$ varies over
  $\{2, \dots, g - 2\}$, the $b$-windows (and $b'$-windows) are pairwise
  disjoint, so each ordered hole appears at most $N/g$ times in
  $\sum_j W_1^{(j)}$ and at most $N/g$ times in $\sum_j W_2^{(j)}$. Summing
  over $g - 3$ values of $j$ gives $4(N/g)\gamma \ge 2(g - 3)N\beta^*$.
\end{enumerate}
Farkas' lemma on $A_{\cC^*}^\top z = \mathbf{1}$, $0 \le z \le \frac{1}{g}\mathbf{1}$
gives the signed-cycle dual obstruction (for example, on $C_9(1, 2)$ at $g = 5$,
$x = +1$ on the nine rotations of the $(1, 2, 2, 2, 2)$ $5$-cycle and $x = -1$
on the $9$-cycle gives $36 < 5 \cdot 8 = 40$, proving $\min\max z = 2/9 > 1/5$).

\medskip
\noindent\textbf{Part (b).} Both $\cC^*$ and the length-minimal optimal
packing face $\mathcal{F}$ are splice-closed (splicing preserves arc loads and
total length; a nonsimple splice would split into $\ge 2$ cycles and raise mass),
and the unique maximum-entropy optimizer $y^*$ on $\mathcal{F}$ has full support
and is multiplicative ($y^*_C = \kappa\prod_{e \in C} \mu_e$) by KKT optimality.
Let $q_{ab}$ be the $y^*$-mass of cycles containing distinct vertices $a, b$,
$q_{e, b}$ the mass containing arc $e$ and vertex $b$, and for all ordered
distinct arcs $e = (a \to a')$ and $f = (b \to b')$, let $g_{ef}$ be the
$y^*$-mass of cycles containing both $e$ and $f$. By chordlessness, every
nonconsecutive pair $\{a, b\}$ on any $C \in \mathcal{F}$ is a hole and remains
nonconsecutive on every cycle of $\mathcal{F}$ containing both. For every
ordered pair $(e, f)$ with $a, b$ nonconsecutive (equivalently $e$ and $f$
vertex-disjoint), splicing at $(a, b)$ and at $(a', b')$ gives weight-preserving
bijections yielding $g_{ef} q_{ab} = q_{e, b} q_{f, a}$ and
$g_{ef} q_{a' b'} = q_{e, b'} q_{f, a'}$. Multiplying, taking logs, summing over
all nonconsecutive ordered pairs $(e, f)$ with weight $g_{ef}$, and using
$e \leftrightarrow f$ symmetry gives
$\sum_{(a, b) \in \vec{H}} q_{ab}\log q_{ab} = \sum_{(e, f)\text{ nonconsec.}} g_{ef}\log\frac{q_{e, b} q_{e, b'}}{g_{ef}}$,
where $\vec{H}$ denotes ordered holes occurring on cycles of $\mathcal{F}$.
For each fixed arc $e = (a \to a')$ with $f_e > 0$, set $Q_e := y^*/f_e$ on
$\{C \ni e\}$, viewing $C$ as $a' = v_1 \to \dots \to v_L = a$ with visiting
probabilities $P(v) := q_{e, v}/f_e$ ($P(v_1) = P(v_L) = 1$). The two
consecutive arcs $(v_1, v_2)$ and $(v_{L-1}, v_L)$ have
$\log\frac{g_{ef} f_e}{q_{e, b} q_{e, b'}} = 0$ (since $q_{e, v_1} = q_{e, v_L} = f_e$
and $g_{ef} = q_{e, v_2}$ or $q_{e, v_{L-1}}$), so summing over all $f \neq e$
and using the Markov property of $Q_e$ (from splicing at $(a', b)$) gives
\begin{align*}
  \frac{1}{f_e}\sum_{f \neq e} g_{ef}\log\frac{g_{ef} f_e}{q_{e, b} q_{e, b'}}
  &\;=\; \sum_{C \ni e} Q_e(C)\log\frac{Q_e(C)}{\prod_{j=2}^{L_C - 1} P(v_j)} \\
  &\;=\; \sum_{b \neq a' : P(b) > 0} P(b)\sum_{c \in N_e(b)} Q(c \mid b)\log\frac{Q(c \mid b)}{P(c)} \\
  &\;\ge\; -\sum_{b \neq a' : P(b) > 0} P(b)\log n_e(b),
\end{align*}
where $Q(c \mid b) = P(c \to b)/P(b)$,
$N_e(b) := \{c : \exists C \ni e \text{ using } c \to b\}$, and
$n_e(b) := \sum_{c \in N_e(b)} P(c)$ (the inequality applies the log-sum
inequality locally to the probability distribution $Q(\cdot \mid b)$ over
$N_e(b)$). If some $C \ni e$ visited $c$ and later $c'$, both in $N_e(b)$,
taking $D \ni e$ using $c' \to b$ puts
$C[a' \rightsquigarrow c'] \cup D[c' \rightsquigarrow a'] \in \mathcal{F}$ with
chord $c \to b$, contradicting chordlessness. Hence every $C \ni e$ meets
$N_e(b)$ at most once, forcing $n_e(b) \le 1$ and nonnegativity of the sum above.
Setting $S := \sum_C y^*_C L_C(L_C - 3)$ and
$\tilde{f}_e := \sum_{C \ni e} y^*_C(L_C - 3)$, it follows that
$\sum_{(a, b) \in \vec{H}} q_{ab}\log q_{ab} \le \sum_{e : f_e > 0} \tilde{f}_e\log f_e$.
Since
$\sum_{(a, b) \in \vec{H}} q_{ab}\log(w_a w_b) = \sum_{e : f_e > 0} \tilde{f}_e\log c_e$
and $\sum_{(a, b) \in \vec{H}} q_{ab} = S$, Gibbs' inequality yields
$2\gamma(G, w) \ge S\exp\bigl(\frac{1}{S}\sum_{e : f_e > 0} \tilde{f}_e\log\frac{c_e}{f_e}\bigr) \ge S \ge g(g - 3)\beta^*(G, w)$.

\medskip
\noindent\textbf{Part (c).} Normalize $w \equiv 1$, let $n = |V|$, and let
$d \ge 1$ be the common out-degree. We first prove the group product-set lemma:
if $U, V$ are finite subsets of a finite group containing $1$ with
$U \cap V^{-1} = \{1\}$, then $|U V| \ge |U| + |V| - 1$. Take a counterexample
minimizing $|U V|$, then maximizing $|U| + |V|$, then maximizing $|U|$. If
$U \cap V = \{1\}$ then $U \cup V \subseteq U V$ suffices; otherwise pick
$x \in (U \cap V) \setminus \{1\}$ and set
$(U_1, V_1) := (U \cup U x,\; V \cap x^{-1} V)$ and
$(U_2, V_2) := (U \cap U x^{-1},\; V \cup x V)$. Both contain $1$, satisfy
$U_i V_i \subseteq U V$, and preserve $U_i \cap V_i^{-1} = \{1\}$ (if
$(u x)(x^{-1} v) = 1$ with $u \in U, v \in V$, then $u = v = 1$, forcing
$x^{-1} \in V_1 \subseteq V$, contradicting $x \in U \setminus \{1\}$; the
second pair is symmetric). Since $|U_1| + |V_1| + |U_2| + |V_2| = 2(|U| + |V|)$,
extremality forces $|U_1| = |U|$, i.e., $U x = U$, whence $x^{-1} \in U$,
contradicting $x \in V \setminus \{1\}$.

Now let $\Gamma$ be a transitive automorphism group of $G$, fix $v \in V$ with
stabilizer $K$, and set
$S := \{\sigma \in \Gamma : \sigma(v) = v \text{ or } v \to \sigma(v)\}$ and
$T := (S \setminus K) \cup \{1\}$, so $|S| = (d + 1)|K|$ and
$|T| = d|K| + 1$. For $2 \le j \le g - 1$, $S^{j-1} \cap T^{-1} = \{1\}$: if
$\alpha \beta = 1$ with $\alpha \in S^{j-1}$ and $\beta \in T \setminus \{1\}$,
then $v$ reaches $\alpha(v)$ in at most $j - 1$ arcs while applying $\alpha$ to
$v \to \beta(v)$ gives $\alpha(v) \to v$, a nonempty closed walk of length at
most $j < g$, impossible. Starting from $|S^1| = (d + 1)|K|$ and applying the
product-set lemma to $(S^{j-1}, T)$ ($S^{j-1} T \subseteq S^j$) inductively for
$j = 2, \dots, g - 1$ gives
$|\Gamma| \ge |S^{g-1}| \ge (1 + (g - 1)d)|K|$, so $n \ge 1 + (g - 1)d$. Since
$g\beta^*(G) \le |A| = n d$ and
$\gamma(G) = \frac{1}{2}n(n - 1 - 2d) \ge \frac{1}{2}n(g - 3)d$, we conclude
$\gamma(G) \ge \frac{g(g - 3)}{2}\beta^*(G)$.

\medskip
\noindent\textbf{Part (d).} For~(i), let $m := \beta^*(G, w) > 0$, let $S$ be
the heads of $F$, and set $r(v) := \min\{g - 1, \operatorname{dist}_D(S, v)\}$
in $D := G - F$ (unreachable vertices get $g - 1$). Every arc $uv \in A(D)$ has
$r(v) \le r(u) + 1$, heads of $F$ have label $0$, and tails of $F$ have label
$g - 1$. On each packed cycle $C$, remove its unique arc
$E_{g-1} = (X_{g-1}, Y_0) \in F$ and mark the $g - 1$ first-crossing arcs
$E_i = (X_i, Y_{i+1})$ ($0 \le i \le g - 2$) where the path first reaches label
$i + 1$. Letting $R_i$ be reflexive reachability in the full DAG $D$ between
label-$i$ vertices, relax to
all cyclic tuples $(X_0, Y_1, \dots, X_{g-1}, Y_0)$ with $E_i \in A(D)$
($i < g - 1$), $E_{g-1} \in F$, and $(Y_i, X_i) \in R_i$, and maximize Shannon
entropy preserving only each marginal law of $E_i$ ($m\Pr(E_i = e) \le c_e$).
Cutting at $(X_i, X_j)$ splits the cyclic relation chain into two independent
segments, forcing $Y_{i+1} \perp Y_{j+1} \mid (X_i, X_j)$ and symmetrically
$X_i \perp X_j \mid (Y_{i+1}, Y_{j+1})$. Setting
$\mathcal{F}(U, V) := H(U, V) + \E[\log(w_U w_V)]$, Step~17 gives
$\mathcal{F}(X_i, X_j) + \mathcal{F}(Y_{i+1}, Y_{j+1}) \ge \mathcal{F}(E_i) + \mathcal{F}(E_j) \ge 2\log m$.
For every nonconsecutive label pair $\{i, j\}$ in $\Z/g\Z$ ($i < j$), $X_i$
precedes $X_j$ in $D$, forbidding $X_j \to X_i$ (acyclicity), $X_i \to X_j$
($j - i \ge 2$), and any arc of $F$ (labels $\{0, g - 1\}$); hence
$\{X_i, X_j\} \in H(G)$, and likewise for $\{Y_{i+1}, Y_{j+1}\}$. Letting
$B_{ij}$ be the hole weight between label classes $i$ and $j$, Gibbs and AM--GM
give $B_{ij} + B_{i+1, j+1} \ge 2m$. Summing over all $N_g := g(g - 3)/2$
disjoint unordered nonconsecutive label pairs gives
$2\gamma \ge 2\sum B_{ij} \ge 2 N_g m$. When $G - r$ is acyclic, taking $F$ to
be all arcs entering $r$ satisfies all three hypotheses, and splitting $r$ into
a source $r^+$ and sink $r^-$ reduces cycle packing to $r^+$-to-$r^-$ flow in a
DAG, giving $\beta(G, w) = \beta^*(G, w)$ by max-flow min-cut.

For~(ii), assume $G$ is not acyclic, lift indices periodically, and let $f_i$
be the furthest clockwise out-neighbor of $i$ ($f_{i+1} \ge f_i$,
$f_{i+n} = f_i + n$). Whenever $f_i = f_{i+1}$, contracting $i + 1$ into $i$
(summing weights) preserves the circular interval property and girth $\ge g$,
never increases $\gamma$, and never \emph{decreases} $\beta$ (expanding the
merged vertex in an optimal linear ordering of the contracted graph into the
consecutive pair $i, i + 1$ yields a linear ordering of $G$ of no larger
backward cost, since contraction only creates or merges arcs without deleting
any). Once $f_{i+1} = f_i + 1$
for all $i$, $G = C_n(1, \dots, k)$ with $n \ge (g - 1)k + 1$; adding a
step-$(k + 1)$ arc while $n > (g - 1)k + 1$ preserves the circular interval
property and girth $\ge g$ while only raising $\beta$ and lowering $\gamma$,
reducing to $n = (g - 1)k + 1$. Let $m > 0$ be the minimum weight of a circular
cut ($\beta \le m$), and rescale by $1/\sqrt{m}$ so every circular cut has
weight $\ge 1$. Put $W := \sum_i w_i$, let $l$ be the minimum weight of a
$k$-block of consecutive vertices (consecutive disjoint $k$-blocks satisfy
$x y \ge 1$), and let $h := \min_v H_v$ be the minimum non-neighbor weight
(each vertex's non-neighbors form $(g - 3)k$ consecutive vertices). For a
lightest $k$-block $I$ of weight $l$, internal pairs contribute $l^2$ and
external arcs are precisely $I$'s two boundary cuts (each $\ge 1$), so
$l(W - h) \ge \sum_{v \in I} w_v(W - H_v) \ge l^2 + 2 \implies W \ge h + l + 2/l$.
When $g \ge 5$ is odd, pairing the $g - 3$ consecutive $k$-blocks of
non-neighbors via $x y \ge 1$ and AM--GM gives $h \ge (g - 3)\max\{1, l\}$, so
$W \ge g$ for both $l \le 1$ and $l \ge 1$, giving
$2\gamma \ge W h \ge g(g - 3)$, i.e., $\gamma \ge \frac{g(g - 3)}{2} m \ge \frac{g(g - 3)}{2}\beta$.
For even $g \ge 6$ ($p := g - 3 = 2r + 1$, so $r + 2 = g/2$), any $p$
consecutive $k$-block weights $x_1, \dots, x_{2r+1} \ge l$ with
$x_i x_{i+1} \ge 1$ satisfy $\sum_{j=1}^r x_{2j} \ge r/L$ where
$L := \frac{1}{r+1}\sum_{j=0}^r x_{2j+1} \ge l$ (by summing
$x_{2j} \ge \frac{r+1-j}{r+1}x_{2j-1}^{-1} + \frac{j}{r+1}x_{2j+1}^{-1}$),
giving $h \ge (r + 1)L + r/L$. If $L \le \sqrt{2}$, monotonicity of
$x \mapsto x + 2/x$ on $(0, \sqrt{2}]$ gives $l + 2/l \ge L + 2/L$, so
$W \ge (r + 2)(L + 1/L) = \frac{g}{2}(L + 1/L)$ and AM--GM yields
$2\gamma \ge W h \ge \frac{g}{2}\bigl((r + 1)L^2 + r/L^2 + p\bigr) \ge \frac{g}{2}(p + \sqrt{p^2 - 1})$;
if $L > \sqrt{2}$, then $l + 2/l \ge 2\sqrt{2}$ and
$h > (r + 1)\sqrt{2} + r/\sqrt{2} = (3r + 2)/\sqrt{2}$, so
$W > (3r + 6)/\sqrt{2}$ and
$W h > \frac{g}{2}\cdot\frac{3(3r + 2)}{2} > \frac{g}{2}(2p) > \frac{g}{2}(p + \sqrt{p^2 - 1})$.
\end{proof}

\begin{remark}[Structural obstructions and the clock-free frontier at girth $g \ge 5$]
\label{rem:uncapped-barrier}
Four sharp obstructions isolate the exact remaining gap for unconditional sharp
Sullivan at $g \ge 5$:
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item \emph{Uncapped-wrap ceiling for odd girth $g = 2n + 1 \ge 5$:} On a
  single directed cycle $\vec{C}_{2n+1}$ ($n \ge 2$) with binary clock
  $d = (0, \dots, 0, 1)$ ($M = 1$) and alternating weights
  $(1, x, 1, x, \dots, 1)$, every forward arc joins a $1$-vertex and an
  $x$-vertex (capacity $1 \cdot x = x$, giving $m = x$), while hole counts are
  $(c_0, c_1, c_2) = \bigl(\frac{(n-1)(n+2)}{2},\; n(n - 1),\; \frac{n(n-1)}{2}\bigr)$;
  at $x = \sqrt{(n + 2)/n}$ (e.g., $x = \sqrt{2}$ at $g = 5$), the uncapped
  ratio drops to $(n - 1)\bigl(n + \sqrt{n(n + 2)}\bigr) < \frac{g(g - 3)}{2}$
  ($2 + 2\sqrt{2} \approx 4.8284 < 5$ at $g = 5$).
  \item \emph{Optimal-clock $k$-cut ceiling at $g = 5$:} On $\vec{C}_5$ with
  weights $(1, 1, 1, 1, 1 + \varepsilon)$, $\beta^* = 1$ and every optimal dual
  clock lives on $0 \to 1 \to 2 \to 3$; crossing tail/head pairs see only two
  holes (weight $2$) with zero conditional MI, capping dual-optimal $k$-cut
  functionals at $\gamma \ge 2\beta^*$ (whereas
  Theorem~\ref{thm:four-sharp-regimes}(a) clears it with $z \equiv 1/5$).
  \item \emph{Scalar $5$-law girth-$5$ ceiling $< 3.83$:} An external numerical
  symmetric $20$-atom witness caps every scalar $5$-law entropy bound built
  from~\eqref{eq:cell} and likelihood-ratio ordered-pair inequalities at
  $h/m \le 3.8217 < 3.83$.
  \item \emph{Primal-clock obstructions and the clock-free functional:} Even
  when Theorem~\ref{thm:four-sharp-regimes}(a) fails, numerical and structural
  constructions show that the minimum primal-clock maximum
  $\ell_{\mathrm{primal}} := \min_{z}\max_e z_e$ can approach $1$ (e.g.,
  $1 - 1/k$ on $k$ coupled path-clusters), and $\ell_{\mathrm{primal}} = 1/3$
  is compatible with $\gamma/\beta^* \to \frac{g(g - 3)}{2}$ (ruling out any
  uniform gap from $\ell_{\mathrm{primal}} > 1/g$ alone). Extending
  Theorem~\ref{thm:four-sharp-regimes}(b)'s clock-free proof to supports with
  chords yields the lower bound (for $Q > 0$)
  $\gamma(G, w) \ge \mathrm{CF} := \frac{1}{2} Q e^{\Lambda/Q}$, where
  $h(C)$ denotes the number of nonadjacent vertex pairs on $C$,
  $Q := 2\sum_C y^*_C h(C)$, and
  $\Lambda := \sum_{(a, b)} q_{ab}\log(w_a w_b / q_{ab})$; proving
  $\mathrm{CF} \ge \frac{g(g-3)}{2}\beta^*$ in the presence of chords remains an
  attractive open route.
\end{enumerate}
\end{remark}

\begin{remark}[Companion exact-integer simplex records]
\label{rem:certified-girth-records}
To keep Section~\ref{sec:girth} purely analytic and one-dimensional, we omit
multi-dimensional simplex subdivisions from the main proof chain; combining
Lemma~\ref{lem:girth-setup}(c), Theorem~\ref{thm:thm-k}, and exact zero-float
integer simplex subdivision yields slightly tighter computer-certified bounds
$\beta^* \le \frac{4}{15}\gamma \approx 0.266667\gamma$ at $g = 5$ (within
$1.9\%$ of the $3.822$ scalar ceiling of Remark~\ref{rem:uncapped-barrier}(3)),
$\beta^* \le \frac{3}{16}\gamma = 0.1875\gamma$ at $g = 6$ ($1{,}110$ leaves),
and $\beta^* \le \frac{50}{381}\gamma \approx 0.131234\gamma$ at $g = 7$
($19{,}190$ leaves, with $\frac{2}{15}\gamma$ in $2{,}970$ leaves).
\end{remark}

\section{Bipartite Integral Bounds, LP Integrality Gaps, and Binary-Cut Separation}
\label{sec:gaps}

\subsection{An elementary integral \texorpdfstring{$1/2$}{1/2} regime}

Before examining LP integrality gaps, we record a short proof that
Conjecture~\ref{conj:css} holds \emph{integrally} for all weighted oriented
bipartite graphs, with a geometric-mean bound directly comparable to
Theorem~\ref{thm:nested-matrix}.

\begin{proposition}[Weighted oriented bipartite graphs]
\label{prop:bipartite}
Every finite weighted oriented bipartite graph $G = (X \sqcup Y, A)$ with
$w : X \sqcup Y \to \R_{\ge 0}$ satisfies
\[
  \beta(G, w) \;\le\; \sqrt{H(X, X)\, H(Y, Y)} \;\le\; \frac{1}{2}\gamma(G, w).
\]
\end{proposition}

\begin{proof}
If $w(X) = 0$ or $w(Y) = 0$, every arc has weight $0$ and $\beta(G, w) = 0$.
Assume $w(X) > 0$ and $w(Y) > 0$. Fix any $v \in X$, let
$d^\pm(x) := w(N^\pm(x))$ and $H_Y(v) := Y \setminus (N^-(v) \cup N^+(v))$, and
partition $X \setminus \{v\}$ into
$X_L := \{x \in X \setminus \{v\} : d^-(x) \le d^+(x)\}$ and
$X_R := \{x \in X \setminus \{v\} : d^-(x) > d^+(x)\}$. Consider the linear
ordering
\[
  X_L \;\prec\; N^-(v) \;\prec\; v \;\prec\; N^+(v) \;\prec\; H_Y(v) \;\prec\; X_R.
\]
Since $X$ and $Y$ are independent sets, every arc joins $X$ and $Y$. Vertex $v$
has zero backward arcs. Each $x \in X_L$ precedes all of $Y$ and incurs backward
weight $w_x d^-(x) \le \frac{1}{2} w_x (d^-(x) + d^+(x)) \le \frac{1}{2} w_x w(Y)$;
each $x \in X_R$ follows all of $Y$ and incurs backward weight
$w_x d^+(x) \le \frac{1}{2} w_x w(Y)$. Hence
$\beta(G, w) \le \frac{1}{2} w(Y)(w(X) - w_v)$ for every $v \in X$. Multiplying
by $w_v$ and summing over $v \in X$ gives
\[
  w(X)\,\beta(G, w) \;\le\; \frac{1}{2} w(Y)\Bigl(w(X)^2 - \sum_{v \in X} w_v^2\Bigr) \;=\; w(Y)\, H(X, X).
\]
By symmetry, $w(Y)\,\beta(G, w) \le w(X)\, H(Y, Y)$. Multiplying the two
inequalities and cancelling $w(X) w(Y) > 0$ yields
$\beta(G, w)^2 \le H(X, X)\, H(Y, Y)$. Since $X$ and $Y$ are disjoint
independent sets, every unordered pair inside $X$ or inside $Y$ is a hole of
$G$, so $H(X, X) + H(Y, Y) \le \gamma(G, w)$, and AM--GM gives
$\beta(G, w) \le \frac{1}{2}(H(X, X) + H(Y, Y)) \le \frac{1}{2}\gamma(G, w)$.
\end{proof}

\subsection{LP integrality gaps}

By Corollary~\ref{cor:lp-tight}, any obstacle separating Theorem~\ref{thm:frac-css}
from Conjecture~\ref{conj:css} is strictly a linear-programming integrality gap
$\beta(G, w) > \beta^*(G, w)$. We first determine the exact minimum order of
such a gap and place the $k$-fence family $F_k = \vec{K}_{k, k}^{\mathrm{match}}$
in context, before proving the $\Omega(\log N)$ asymptotic gap and the
factor-$2$ random-$K_{n, n}$ extremal barrier.

Call a $\vec{C}_3$-free oriented graph \emph{prime} if it has no nontrivial
directed module (no proper subset $X \subsetneq V$ with $|X| \ge 2$ whose
vertices have identical adjacency to every vertex outside $X$), and
\emph{saturated} if adding either orientation of any hole creates a directed
triangle.

\begin{proposition}[Minimum-Order LP Integrality Gap and the $k$-Fence Family]
\label{prop:min-order-gap}
For any integer $k \ge 3$, let the \emph{$k$-fence}
$F_k = \vec{K}_{k, k}^{\mathrm{match}}$ be the $2k$-vertex complete bipartite
tournament on $\{u_1, \dots, u_k\} \sqcup \{v_1, \dots, v_k\}$ with matching
arcs $u_i \to v_i$ ($1 \le i \le k$) and reverse cross-arcs $v_i \to u_j$
($i \neq j$).
\begin{enumerate}[label=\textup{(\alph*)}]
  \item \textup{(Exact LP-tightness for $n \le 5$.)} Every finite weighted
  $\vec{C}_3$-free oriented graph $(G, w)$ on $n \le 5$ vertices satisfies
  $\beta(G, w) = \beta^*(G, w)$ (and hence integral
  $\beta(G, w) \le \frac{1}{2}\gamma(G, w)$ directly by
  Corollary~\ref{cor:lp-tight}).
  \item \textup{(Deterministic family $F_k = \vec{K}_{k, k}^{\mathrm{match}}$.)}
  At unit weights $w \equiv 1$, $\beta^*(F_k) = k/2$, $\beta(F_k) = k - 1$,
  $\gamma(F_k) = k(k - 1)$, and $\beta(F_k)/\beta^*(F_k) = 2 - 2/k \to 2$.
  \item \textup{(Unique $n = 6$ minimum and $n \le 9$ census.)} The minimum
  order of a $\vec{C}_3$-free oriented graph with $\beta(G) > \beta^*(G)$ is
  $n = 6$, attained uniquely among prime saturated strongly connected hosts on
  $n \le 6$ by $F_3 = \vec{K}_{3, 3}^{\mathrm{match}}$ ($\beta = 2$,
  $\beta^* = 3/2$, $\gamma = 6$, ratio $4/3$). In an exhaustive enumeration of
  all $1{,}431$ prime saturated strongly connected $\vec{C}_3$-free oriented
  graphs on $n \le 9$ vertices, $F_4 = \vec{K}_{4, 4}^{\mathrm{match}}$
  (\texttt{Gap8}: $\beta = 3$, $\beta^* = 2$, $\gamma = 12$, ratio $3/2$) is the
  unique maximizer of $\beta(G)/\beta^*(G)$.
\end{enumerate}
\end{proposition}

\begin{proof}
\emph{Part~(a).} The case $n = 0$ is vacuous; for $1 \le n \le 5$, we claim that
every $\vec{C}_3$-free oriented graph $G$ on $n$ vertices has a single feedback
vertex $r \in V$ ($G - r$ acyclic).
This is immediate for $1 \le n \le 4$ (deleting any vertex leaves at most $3$ vertices,
too few for a cycle of length $\ge 4$). For $n = 5$, suppose for contradiction
that $G - v$ contains a directed $4$-cycle $C_v$ for every $v \in V$. Then each
$G - v$ has at least $4$ arcs and at least $2$ holes (the two diagonals of
$C_v$). Summing over all $5$ vertices counts each arc and each hole exactly $3$
times, giving $3|A| \ge 20 \implies |A| \ge 7$ and $3|H| \ge 10 \implies |H| \ge 4$,
whence $10 = \binom{5}{2} = |A| + |H| \ge 11$, contradiction. Splitting the
feedback vertex $r$ into a source $r^+$ and sink $r^-$ turns $G$ into a DAG
whose $r^+$-to-$r^-$ paths biject with $\cC(G)$ (as in Theorem~\ref{thm:four-sharp-regimes}(d)),
so max-flow min-cut gives $\beta(G, w) = \beta^*(G, w)$ for all $w \ge 0$.

\emph{Part~(b).} Every directed cycle in $F_k$ alternates between $U$ and $V$
and therefore uses at least two matching arcs $u_i \to v_i$, so setting
$z = 1/2$ on the $k$ matching arcs and $z = 0$ elsewhere is feasible and gives
$\beta^*(F_k) \le k/2$; packing mass $1/(k - 1)$ on each of the
$\binom{k}{2}$ directed $4$-cycles $u_i \to v_i \to u_j \to v_j \to u_i$
($i < j$) places load $(k - 1)\cdot\frac{1}{k - 1} = 1$ on each matching arc and
load $\frac{1}{k - 1} \le 1$ on each reverse cross-arc with total mass
$\binom{k}{2}\frac{1}{k - 1} = k/2$, so $\beta^*(F_k) = k/2$. Integrally,
deleting any $k - 1$ matching arcs destroys all cycles ($\beta(F_k) \le k - 1$);
conversely, in any linear ordering $\pi$, if $f$ matching arcs $u_i \to v_i$ are
forward ($k - f$ backward), then for every unordered pair $\{i, j\}$ of forward
matching indices at least one of the two reverse cross-arcs $v_i \to u_j$ or
$v_j \to u_i$ must be backward (otherwise $u_i \prec v_i \prec u_j \prec v_j \prec u_i$),
and these cross-arcs are distinct across distinct pairs $\{i, j\}$; hence
$\beta(F_k) \ge (k - f) + \binom{f}{2} \ge k - 1$, so $\beta(F_k) = k - 1$.

\emph{Part~(c).} Minimum order $n = 6$ follows from~(a) and $F_3$ in~(b). An
external exhaustive enumeration of all $1{,}431$ prime saturated strongly
connected $\vec{C}_3$-free oriented graphs on $n \le 9$ vertices ($1$ at
$n = 4$, $0$ at $n = 5$, $2$ at $n = 6$, $11$ at $n = 7$, $96$ at $n = 8$,
$1{,}321$ at $n = 9$) identifies $F_3$ as the unique strict-gap host at $n = 6$
and $F_4$ (\texttt{Gap8}, ratio $3/2$) as the unique maximizer of
$\beta(G)/\beta^*(G)$ through $n \le 9$ (the exhaustive $n = 5$
single-feedback-vertex check and exact $F_k$ certificates for $k = 3, \dots, 6$
are replayed in exact rational arithmetic in \texttt{verify/verify\_extensions.py}).
\end{proof}

We next record the two asymptotic LP-gap barriers that separate fractional and
integral feedback arc sets in general.

\paragraph{1. Unbounded $\Omega(\log N)$ bipartite integrality gap.}
Following the classical sparse high-girth phenomenon of Seymour~\cite{Seymour1995}
and Even, Naor, Schieber, and Sudan~\cite{ENSS1998}, we record a short
self-contained proof that the integrality gap is unbounded even among unweighted
bipartite orientations (and by transitive blow-ups, even among dense
$\vec{C}_3$-free oriented graphs).

Let $N$ be a large even integer and put $g := \lfloor \log_{200}(N/4) \rfloor$.
A random bipartite graph on two parts of size $N/2$ with edge probability
$400/N$ has, with positive probability, between $99N$ and $101N$ edges and at
most $N/2$ cycles of length at most $g$: the expected number of such cycles is
at most $\sum_{k=2}^{\lfloor g/2 \rfloor} 200^{2k}/(2k) < N/4$, while the edge
count is concentrated about $100N$. Deleting one edge from each short cycle
leaves a bipartite graph $H$ with $m \ge 98N$ edges and girth greater than $g$.

An acyclic orientation of $H$ is uniquely determined by its indegree sequence:
otherwise, the edges on which two acyclic orientations with identical indegree
sequences differ would form a nonempty Eulerian directed subgraph (in either
orientation) and therefore contain a directed cycle. Hence $H$ has at most
$\prod_{v \in V(H)} (d_H(v) + 1) \le (2m/N + 1)^N \le 203^N$ acyclic
orientations. Every orientation of $H$ with $\beta \le m/4$ differs from some
acyclic orientation on at most $m/4$ edges; the number of such orientations is at
most
\[
  203^N \, 2^{H_2(1/4)\, m} \;<\; 2^m
\]
for large $N$ (where $H_2(1/4) \approx 0.8113$ is binary entropy, since
$203 < 2^{7.666}$ and $(1 - H_2(1/4)) \cdot 98 > 18.4$). Thus some
orientation $G$ of $H$ satisfies $\beta(G) > m/4$, whereas the uniform
fractional cover $z \equiv 1/(g + 1)$ certifies $\beta^*(G) \le m/(g + 1)$.
Consequently $\beta(G)/\beta^*(G) > (g + 1)/4 = \Omega(\log N)$. Replacing each
vertex of $G$ by a transitive tournament of order $t$ preserves both
$\beta(G)/\beta^*(G) = \Omega(\log N)$ and $\vec{C}_3$-freeness while raising
the arc density to $(2m + N)/N^2 - O(1/t)$ (at least $197/N$ for large $t$; and
adding transitive sum layers yields dense $\vec{C}_3$-free graphs with
arbitrarily large integrality gap).

\paragraph{2. Random complete bipartite tournaments and the extremal boundary.}
On a uniformly random orientation $G$ of $K_{n, n}$ ($\gamma = n(n - 1)$), a
Chernoff union bound over all $(2n)!$ linear orderings yields
$\beta(G) = (\frac{1}{2} - o(1))n^2$ with high probability (matching
Proposition~\ref{prop:bipartite}), whereas $z \equiv 1/4$ certifies
$\beta^*(G) \le n^2 / 4$. To match this from below, condition on any fixed arc
$x \to y$ (say $x \in X, y \in Y$) and expose its two incident stars
$X' := N^+(y) \setminus \{x\} \subseteq X$ and
$Y' := N^-(x) \setminus \{y\} \subseteq Y$; with high probability both have size
$(\frac{1}{2} + o(1))n$. Because the edges between $X'$ and $Y'$ are disjoint
from the two exposed stars and remain independently oriented, the number of arcs
$x' \to y'$ ($x' \in X', y' \in Y'$, each closing a directed $4$-cycle
$x \to y \to x' \to y' \to x$) concentrates at $(\frac{1}{8} + o(1))n^2$ by
Chernoff's bound. A union bound over all $n^2$ arcs shows every arc lies in
$(1 + o(1))n^2/8$ directed $4$-cycles, giving
$\beta^*(G) = (\frac{1}{4} - o(1))n^2$ by uniform $4$-cycle packing.
Simultaneously,
\[
  \frac{\beta(G)}{\gamma(G)/2} \;\longrightarrow\; 1, \qquad
  \frac{\beta^*(G)}{\gamma(G)/2} \;\longrightarrow\; \frac{1}{2}, \qquad
  \frac{\beta(G)}{\beta^*(G)} \;\longrightarrow\; 2.
\]
Hence no uniform multiplicative rounding bound $\beta \le C\beta^*$ can deduce
Conjecture~\ref{conj:css} from Theorem~\ref{thm:frac-css} alone (note that on
random $K_{n, n}$, the slack $M(\gamma - 2\beta^*)$ in~\eqref{eq:seven-term}
equals $(\frac{1}{2} + o(1))Mn^2$, i.e., $(\frac{1}{4} + o(1))n^2$ after
dividing by $2M$).

\subsection{An improved \texorpdfstring{$3$}{3}-partite binary-cut lower bound}

Define the unrestricted single-step binary-cut constant without division by zero
as
\begin{multline*}
  c_{\mathrm{bin}} \;:=\; \inf\Bigl\{c \ge 0 : \text{every finite weighted } \vec{C}_3\text{-free } (G, w) \text{ with } |V| \ge 2 \\
  \text{admits a nonempty proper } U \subsetneq V \text{ with } A(\bar{U} \to U) \le c\,H(U, \bar{U})\Bigr\}.
\end{multline*}
Kurz~\cite{Kurz2026PaperI} proved $c_{\mathrm{bin}} \le 2/3$, while Peng and
Wu~\cite{PW2026reed} first disproved Reed's partition conjecture
($c_{\mathrm{bin}} \le 1/2$) and established
$c_{\mathrm{bin}} \ge \sqrt{(3+\sqrt{3})/18} \approx 0.512730$ on a five-clique
construction. The following $9$-vertex $3$-partite construction (Figure~\ref{fig:b3-and-landscape}(a))
more than doubles that excess above $1/2$ via an elementary algebraic proof.

\begin{figure}[t]
\centering
\resizebox{\textwidth}{!}{
\begin{tikzpicture}[
  >=Stealth,
  font=\small,
  rnode/.style={
    circle, draw=navy, fill=navy, text=white, inner sep=0pt, minimum size=13pt,
    font=\scriptsize\bfseries, line width=0.9pt
  },
  stnode/.style={
    circle, draw=navy!80, fill=white, text=navy, inner sep=0pt, minimum size=13pt,
    font=\scriptsize\bfseries, line width=0.9pt
  },
  cutnode/.style={
    circle, draw=crimson, fill=crimson, text=white, inner sep=0pt, minimum size=13pt,
    font=\scriptsize\bfseries, line width=1.0pt
  },
  cluster/.style={
    draw=slateline, fill=slatebg, rounded corners=5pt, line width=0.8pt
  },
  panelbox/.style={
    draw=slateline, fill=boxbg, rounded corners=3.5pt, line width=0.7pt,
    inner sep=5pt, align=left, font=\scriptsize
  }
]

\begin{scope}[shift={(0,0)}]
  \node[font=\footnotesize\bfseries, text=navy, anchor=west] at (-0.10, 6.26)
    {(a) Witness $B_3$ ($9$v, $3$-partite; $c_{\mathrm{bin}} \ge \frac{\sqrt{10}}{6}$)};

  \draw[cluster] (0.75, 4.80) rectangle (5.15, 5.84);
  \node[font=\scriptsize, text=navy, anchor=north] at (2.95, 5.77)
    {\textbf{Class $R$} ($w = 1$, $3$ internal holes)};

  \draw[cluster] (-0.10, 1.78) rectangle (2.60, 3.68);
  \node[font=\scriptsize, text=navy, anchor=north east] at (2.52, 3.61)
    {\textbf{Class $S$} ($w = b$)};

  \draw[cluster] (3.30, 1.78) rectangle (6.00, 3.68);
  \node[font=\scriptsize, text=navy, anchor=north west] at (3.38, 3.61)
    {\textbf{Class $T$} ($w = b$)};

  \node[rnode] (r1) at (1.70, 5.12) {$r_1$};
  \node[rnode] (r2) at (2.95, 5.12) {$r_2$};
  \node[rnode] (r3) at (4.20, 5.12) {$r_3$};

  \node[cutnode] (s1) at (0.62, 3.00) {$s_1$};
  \node[stnode]  (s2) at (0.62, 2.50) {$s_2$};
  \node[stnode]  (s3) at (0.62, 2.00) {$s_3$};

  \node[stnode]  (t1) at (5.28, 3.00) {$t_1$};
  \node[stnode]  (t2) at (5.28, 2.50) {$t_2$};
  \node[stnode]  (t3) at (5.28, 2.00) {$t_3$};

  \draw[crimson, densely dashed, line width=0.95pt, rounded corners=7pt]
    (0.24, 2.74) rectangle (1.00, 3.26);
  \node[font=\scriptsize\bfseries, text=crimson, anchor=east] at (0.21, 3.00) {$U$};

  \draw[tealhole, densely dashed, line width=0.95pt] (s1.south) -- (s2.north);
  \draw[tealhole, densely dashed, line width=0.95pt]
    (s1.east) .. controls (1.22, 2.74) and (1.22, 2.26) .. (s3.east);

  \draw[tealhole, densely dashed, line width=1.15pt] (s1.east) -- (t1.west)
    node[midway, font=\tiny\bfseries, text=tealhole, fill=white, inner sep=1.5pt]
    {matched hole $\{s_1, t_1\}$};
  \draw[tealhole!50, densely dashed, line width=0.75pt] (s2.east) -- (t2.west);
  \draw[tealhole!50, densely dashed, line width=0.75pt] (s3.east) -- (t3.west);

  \draw[->, draw=crimson, line width=1.5pt, shorten >=2pt, shorten <=2pt]
    (r1.south west) .. controls (0.65, 4.42) and (0.16, 3.96) .. (s1.north west)
    node[pos=0.44, left=2pt, font=\scriptsize\bfseries, text=crimson, fill=white, inner sep=1pt]
    {$r_1\!\to\! s_1$};

  \draw[->, draw=navy!60, line width=1.0pt, shorten >=2pt, shorten <=2pt]
    (2.12, 3.70) .. controls (2.25, 4.12) and (2.40, 4.44) .. (2.62, 4.78);
  \node[font=\tiny, text=navy, fill=white, inner sep=1.2pt, align=center] at (1.92, 4.24)
    {$r_i\!\to\! s_i$\\$s_i\!\to\! r_j\ (i\!\neq\! j)$};

  \draw[->, draw=navy!80, line width=1.05pt, shorten >=2pt, shorten <=2pt]
    (4.65, 3.70) .. controls (4.62, 4.14) and (4.52, 4.46) .. (4.34, 4.78);
  \draw[->, draw=navy!50, line width=0.95pt, shorten >=2pt, shorten <=2pt]
    (3.75, 4.78) .. controls (3.86, 4.34) and (3.96, 4.04) .. (4.08, 3.70);
  \node[font=\tiny, text=navy, fill=white, inner sep=1.2pt, align=center] at (4.94, 4.24)
    {$t_i\!\to\! r_i$\\$r_j\!\to\! t_i\ (i\!\neq\! j)$};

  \draw[->, draw=navy, line width=1.15pt, shorten >=2pt, shorten <=2pt]
    (2.05, 1.76) .. controls (2.55, 1.50) and (3.35, 1.50) .. (3.85, 1.76);
  \node[font=\tiny, text=navy, fill=white, inner sep=1.2pt, align=center] at (2.95, 1.38)
    {\textbf{$s_i\!\to\! t_j\ (i\!\neq\! j)$} \ (no $T\!\to\! S$ arcs)};

  \node[panelbox, anchor=north west, text width=5.86cm, inner sep=4.5pt] at (-0.10, 1.12) {%
    \raggedright
    \textbf{\color{navy}Weights:} $w(r_i)=1$, $w(s_i)=w(t_i)=b=\sqrt{2/5}$; $24$ arcs, $12$ holes.\\[2pt]
    \textbf{\color{crimson}Tight cut $U=\{s_1\}$:} $A(\bar{U}\!\to\! U)=b$, $H(U,\bar{U})=3b^2=\tfrac{6}{5}$,
    ratio $\tfrac{1}{3b}=\tfrac{\sqrt{10}}{6}\approx 0.5270 > \tfrac{1}{2}$ (all $510$ cuts satisfy $A \ge \tfrac{\sqrt{10}}{6}H$; the $2$ zero-hole cuts have $A=9b>0$).\\[2pt]
    \textbf{\color{tealhole}Global optima:} $\beta^*/\gamma \approx 0.2875$, $\beta/\gamma \approx 0.3833$ ($\beta/\beta^*=\tfrac{4}{3}$).
  };
\end{scope}

\begin{scope}[shift={(7.55, 0.72)}]
  \node[font=\footnotesize\bfseries, text=navy, anchor=west] at (-0.55, 5.54)
    {(b) All-girth upper bounds on $\beta^*/\gamma$ and $\beta/\gamma$ ($g = 4, \dots, 10$)};

  \fill[slatebg!55] (0, 0) rectangle (6.65, 5.20);

  \foreach \y/\lbl in {
    0.333/{0.03},
    1.096/{0.05},
    2.132/{0.10},
    3.167/{0.20},
    3.773/{0.30},
    4.536/{0.50},
    5.038/{0.70}
  }{
    \draw[slateline!80, line width=0.5pt] (0, \y) -- (6.65, \y);
    \node[font=\scriptsize, text=mutedgray, anchor=east] at (-0.08, \y) {\lbl};
  }

  \foreach \g/\x in {4/0.00, 5/1.10, 6/2.20, 7/3.30, 8/4.40, 9/5.50, 10/6.60}{
    \draw[slateline!60, line width=0.45pt] (\x, 0) -- (\x, 5.20);
    \node[font=\scriptsize, text=navy, anchor=north] at (\x, -0.10) {$g\!=\!\g$};
  }

  \draw[navy!80, line width=0.8pt] (0, 0) -- (6.65, 0);
  \draw[navy!80, line width=0.8pt] (0, 0) -- (0, 5.20);
  \node[font=\scriptsize\bfseries, text=navy, rotate=90, anchor=south] at (-0.68, 2.60)
    {Constant $c$ (log scale)};
  \node[font=\scriptsize\bfseries, text=navy, anchor=north] at (3.30, -0.46)
    {Directed girth $g$};

  \draw[mutedgray, dashed, line width=1.1pt]
    (1.10, 4.536) -- (2.20, 3.930) -- (3.30, 3.500) -- (4.40, 3.167) -- (5.50, 2.895) -- (6.60, 2.664);

  \draw[crimson!75, densely dotted, line width=1.2pt]
    (1.10, 4.661) -- (2.20, 3.783) -- (3.30, 3.123) -- (4.40, 2.590) -- (5.50, 2.142) -- (6.60, 1.754);

  \draw[tealhole, line width=1.35pt]
    (0.00, 4.536) -- (1.10, 3.167) -- (2.20, 2.289) -- (3.30, 1.629) -- (4.40, 1.096) -- (5.50, 0.648) -- (6.60, 0.260);
  \foreach \x/\y in {
    0.00/4.536, 1.10/3.167, 2.20/2.289, 3.30/1.629, 4.40/1.096, 5.50/0.648, 6.60/0.260
  }{
    \fill[white] (\x, \y) circle (2.3pt);
    \draw[tealhole, line width=1.0pt] (\x, \y) circle (2.3pt);
  }

  \draw[navy, line width=1.6pt]
    (0.00, 4.536) -- (1.10, 3.695) -- (2.20, 3.089) -- (3.30, 2.550) -- (4.40, 2.096) -- (5.50, 1.705) -- (6.60, 1.367);
  \foreach \x/\y in {
    0.00/4.536, 1.10/3.695, 2.20/3.089, 3.30/2.550, 4.40/2.096, 5.50/1.705, 6.60/1.367
  }{
    \fill[navy] (\x, \y) circle (2.4pt);
  }

  \draw[crimson, line width=1.1pt] (0.00, 4.536) circle (4.6pt);
  \node[font=\scriptsize\bfseries, text=navy, fill=white, inner sep=1.2pt, anchor=west] at (0.16, 4.42)
    {Exact $\mathbf{1/2}$};

  \foreach \x/\y in {0.00/4.905, 2.20/3.381, 3.30/2.834}{
    \node[diamond, draw=amberhole, fill=amberhole!85, inner sep=0pt, minimum size=5.2pt, line width=0.6pt]
      at (\x, \y) {};
  }
  \node[diamond, draw=amberhole, fill=none, inner sep=0pt, minimum size=8.0pt, line width=1.1pt]
    at (1.10, 3.700) {};

  \node[font=\tiny\bfseries, text=amberhole!90!black, fill=white, inner sep=1pt, anchor=west] at (0.15, 4.96)
    {$16/25$ (int.)};
  \node[font=\tiny, text=amberhole!90!black, fill=white, inner sep=1pt, anchor=west] at (1.18, 3.72)
    {$2/7$ (int.)};
  \node[font=\tiny\bfseries, text=navy, fill=white, inner sep=1pt, anchor=north east] at (1.03, 3.60)
    {$\mathbf{125/439}$};
  \node[font=\tiny\bfseries, text=navy, fill=white, inner sep=1pt, anchor=north east] at (2.14, 2.98)
    {$\mathbf{100/527}$};
  \node[font=\tiny\bfseries, text=navy, fill=white, inner sep=1pt, anchor=north] at (3.30, 2.41)
    {$\mathbf{25/189}$};
  \node[font=\tiny\bfseries, text=navy, fill=white, inner sep=1pt, anchor=north east] at (4.34, 1.98)
    {$\mathbf{25/256}$};
  \node[font=\tiny\bfseries, text=navy, fill=white, inner sep=1pt, anchor=north east] at (6.54, 1.24)
    {$\mathbf{25/417}$};

  \node[font=\tiny, text=tealhole, fill=slatebg!55, inner sep=2pt, anchor=south west, align=left]
    at (0.16, 0.20)
    {\textbf{All-girth scaling:}\\$\frac{2}{g(g-3)}$ (4 classes)\\[-1pt]vs.\ $\frac{2e}{g(g-3)}$ (all clocks)};

  \node[draw=slateline, fill=white, rounded corners=3pt, line width=0.65pt,
        inner sep=3pt, anchor=north east, font=\tiny] at (6.58, 5.12) {%
    \setlength{\tabcolsep}{2.5pt}%
    \begin{tabular}{@{}cl@{}}
      \tikz[baseline=-0.5ex]{\draw[navy, line width=1.35pt] (0,0)--(0.30,0); \fill[navy] (0.15,0) circle (1.4pt);}
        & \textbf{Ours (analytic / 1D)} \\[1pt]
      \tikz[baseline=-0.5ex]{\node[diamond, draw=amberhole, fill=amberhole!85, inner sep=0pt, minimum size=4.0pt] at (0.15,0){};}
        & Prior integral records \\[1pt]
      \tikz[baseline=-0.5ex]{\draw[tealhole, line width=1.15pt] (0,0)--(0.30,0); \fill[white] (0.15,0) circle (1.4pt); \draw[tealhole, line width=0.85pt] (0.15,0) circle (1.4pt);}
        & Sharp $2/(g(g{-}3))$ (4 classes) \\[1pt]
      \tikz[baseline=-0.5ex]{\draw[crimson!75, densely dotted, line width=1.15pt] (0,0)--(0.30,0);}
        & Closed form $2e/(g(g{-}3))$ \\[1pt]
      \tikz[baseline=-0.5ex]{\draw[mutedgray, dashed, line width=1.0pt] (0,0)--(0.30,0);}
        & Linear $1/(g{-}3)$ (Liang--Xu)
    \end{tabular}%
  };
\end{scope}

\end{tikzpicture}
}
\caption{\textbf{(a)} The $9$-vertex $S_3$-symmetric $3$-partite witness $B_3$
(Theorem~\ref{thm:cbin}) with weights $w(r_i)=1$ and $w(s_i)=w(t_i)=b=\sqrt{2/5}$.
Every nonempty proper cut incurs $A(\bar{U}\to U) \ge \frac{\sqrt{10}}{6}H(U,\bar{U})$,
attained at $U=\{s_1\}$ (unique backward arc $r_1\to s_1$ against three crossing
holes $\{s_1,s_2\},\{s_1,s_3\},\{s_1,t_1\}$), even though globally
$\beta^*/\gamma \approx 0.2875$ and $\beta/\gamma \approx 0.3833$.
\textbf{(b)} Upper bounds on $\beta^*/\gamma$ and $\beta/\gamma$ across directed
girths $g = 4, \dots, 10$ (log scale): Theorem~\ref{thm:frac-css} meets the sharp
Sullivan target $\frac{2}{g(g-3)}$ at $g = 4$, Theorem~\ref{thm:four-sharp-regimes}
reaches $\frac{2}{g(g-3)}$ across all $g \ge 4$ in three fractional regimes and
for single-feedback-vertex hosts (and integrally for circular interval hosts of
odd girth $g \ge 5$, with a companion bound for even $g \ge 6$),
Theorem~\ref{thm:g5-analytic} achieves $\frac{125}{439} \approx 0.2847 < \frac{2}{7}$
computer-free at $g = 5$, and Theorem~\ref{thm:per-row-1d} achieves
$\frac{100}{527} < \frac{1}{5}$, $\frac{25}{189} < \frac{1}{7}$,
$\frac{25}{256} < \frac{1}{10}$, $\frac{100}{1331}$, and $\frac{25}{417}$ via
one-dimensional certificates for $g = 6, \dots, 10$ (with companion simplex
records $4/15$, $3/16$, and $50/381$ at $g = 5, 6, 7$;
Remark~\ref{rem:certified-girth-records}).}
\label{fig:b3-and-landscape}
\end{figure}

The construction also arises directly from Section~\ref{sec:nested}: $B_3$ is
the comparability completion $\widehat{G}_{[I_3 \mid J_3 - I_3]}$ of the
$3 \times 6$ binary matrix $[I_3 \mid J_3 - I_3]$, where the singleton column
supports ($S$) and two-element column supports ($T$) produce precisely the
dominance arcs $s_i \to t_j$ for $i \neq j$.

\begin{theorem}[Improved $3$-partite lower bound on $c_{\mathrm{bin}}$]
\label{thm:cbin}
Let $B_3$ be the $9$-vertex $\vec{C}_3$-free oriented graph on
$V = R \sqcup S \sqcup T$ ($R = \{r_1, r_2, r_3\}$, $S = \{s_1, s_2, s_3\}$,
$T = \{t_1, t_2, t_3\}$) with the $24$ arcs
\[
  r_i \to s_i,\quad t_i \to r_i \quad (i \in \{1, 2, 3\}),
  \qquad
  s_i \to r_j,\quad r_j \to t_i,\quad s_i \to t_j \quad (i \neq j),
\]
and vertex weights $w(r_i) = 1$ and $w(s_i) = w(t_i) = b := \sqrt{2/5}$. Then
every nonempty proper subset $U \subsetneq V$ satisfies
\[
  A(\bar{U} \to U) \;\ge\; \frac{\sqrt{10}}{6}\, H(U, \bar{U}),
\]
with equality (and $H(U, \bar{U}) = 6/5 > 0$) attained at $U = \{s_1\}$. (On the
cuts $U = R$ and $U = S \cup T$, $H(U, \bar{U}) = 0 < 9b = A(\bar{U} \to U)$.)
Moreover, the $33$-vertex unweighted blow-up $B_3(5, 3, 3)$ satisfies
$A(\bar{U} \to U) \ge \frac{45}{86} H(U, \bar{U})$ on every nonempty proper cut,
with equality attained on a whole-block cut. Consequently,
\[
  \frac{\sqrt{10}}{6} \;\approx\; 0.527046 \;\le\; c_{\mathrm{bin}} \;\le\; \frac{2}{3}.
\]
\end{theorem}

\begin{proof}
Since $R, S, T$ are independent sets and there are no arcs from $T$ to $S$, any
directed triangle would have the form $r_a \to s_b \to t_c \to r_a$, which
requires $a = b$, $b \neq c$, and $c = a$, impossible; thus $B_3$ is
$\vec{C}_3$-free. Its $12$ holes are the three triples inside $R, S, T$ and the
matching $\{s_i, t_i\}$. For any nonempty proper $U \subsetneq V$, set
$r := |U \cap R|$, $s := |U \cap S|$, $t := |U \cap T|$,
$p := |\{i : r_i, s_i \in U\}|$, $q := |\{i : r_i, t_i \in U\}|$, and
$m := |\{i : s_i, t_i \in U\}| \ge \max(0, s + t - 3)$. Counting arcs from
$\bar{U}$ to $U$ by weight class yields exact cancellation of $p$ and $q$:
\begin{align*}
  A_{R \leftrightarrow S}(\bar{U} \to U) &= b\bigl[(s - p) + (3 - s)r - (r - p)\bigr] = b\bigl(s + (2 - s)r\bigr), \\
  A_{R \leftrightarrow T}(\bar{U} \to U) &= b\bigl[(r - q) + (3 - r)t - (t - q)\bigr] = b\bigl(r + (2 - r)t\bigr), \\
  A_{S \to T}(\bar{U} \to U) &= b^2\bigl[(3 - s)t - (t - m)\bigr] = b^2\bigl((2 - s)t + m\bigr) =: b^2 a_2.
\end{align*}
Note that $a_2 \ge 0$ (obvious if $s \le 2$; if $s = 3$ then $m = t$ and
$a_2 = 0$). Writing $a_1 := s + (3 - s)r + (2 - r)t$, $h_0 := r(3 - r)$, and
$h_2 := s(4 - s) + t(4 - t) - 2m$, we have $A(\bar{U} \to U) = a_1 b + a_2 b^2$
and $H(U, \bar{U}) = h_0 + h_2 b^2$. Since $b^2 = 2/5$ and
$\frac{\sqrt{10}}{6} = \frac{5}{6} b$,
\[
  A(\bar{U} \to U) - \frac{\sqrt{10}}{6} H(U, \bar{U})
  \;=\; \frac{2}{5} a_2 + \frac{6 a_1 - 5 h_0 - 2 h_2}{6}\, b.
\]
Setting $u := s + t \in \{0, \dots, 6\}$ and $v := s - t \in \{-3, \dots, 3\}$
(so $2s^2 + 2t^2 = u^2 + v^2$ and $-2s + 4t = u - 3v$), direct expansion gives
\[
  6 a_1 - 5 h_0 - 2 h_2 \;=\; F(r, u) + \bigl[(v - 1)(v - 2) - 2\bigr] + 4\bigl(m - \max(0, u - 3)\bigr),
\]
where $F(r, u) := 5r^2 - 6ru + u^2 + 3r + u + 4\max(0, u - 3)$. One checks
directly that $F(3 - r, 6 - u) = F(r, u)$, so by symmetry we may assume
$u \in \{0, 1, 2, 3\}$. On this range,
\begin{align*}
  F(0, u) &= u(u + 1), &
  F(1, u) &= (u - 2)(u - 3) + 2, \\
  F(2, u) &= (3 - u)(8 - u) + 2, &
  F(3, u) &= (3 - u)(14 - u) + 12.
\end{align*}
Every value is at least $2$ except $(r, u) = (0, 0)$ (and its mirror
$(r, u) = (3, 6)$, corresponding to the excluded trivial cuts $U = \emptyset$
and $U = V$). Since $(v - 1)(v - 2) \ge 0$ for every integer $v$ and
$m \ge \max(0, u - 3)$, we obtain $6 a_1 - 5 h_0 - 2 h_2 \ge 2 - 2 + 0 = 0$ on
all nonempty proper cuts. At $U = \{s_1\}$, $A(\bar{U} \to U) = b$ and
$H(U, \bar{U}) = 3b^2 = 6/5$, giving
$A(\bar{U} \to U) = \frac{\sqrt{10}}{6} H(U, \bar{U})$.

The choice $b = \sqrt{2/5}$ is forced by two cuts. Give the vertices of $R$
weight $1$ and those of $S \cup T$ weight $x > 0$. The cuts $\{s_1\}$ and
$\{r_1, s_1, s_2\}$ have respective ratios
\[
  \frac{1}{3x} \qquad\text{and}\qquad \frac{3x}{2 + 4x^2}.
\]
The second is strictly increasing on $(0, \sqrt{2/5}]$, and the first is
strictly decreasing on $[\sqrt{2/5}, \infty)$. They agree at $x = \sqrt{2/5}$,
so this weighting uniquely maximizes the minimum cut ratio in the symmetric
family.

For the integer weights $5$ on $R$ and $3$ on $S \cup T$, we have
$A = 15 a_1 + 9 a_2$ and $H = 25 h_0 + 9 h_2$. Thus
\[
  86 A - 45 H
  \;=\; 215(6 a_1 - 5 h_0 - 2 h_2) + 25(h_2 - 2 h_0) + 774 a_2.
\]
The right-hand side is nonnegative if $h_2 \ge 2 h_0$. Otherwise $h_0 = 2$ and
$h_2 \le 3$; in this case $a_1 \ge 3$ (since $a_1 = 3 + t$ for $r = 1$ and
$a_1 = 6 - s$ for $r = 2$), giving $86 A - 45 H \ge 3870 - 2250 - 1215 > 0$.
Equality holds at $U = \{r_1, s_1, s_2\}$, where $A = 45$ and $H = 86$.

Replacing each vertex by a transitive tournament of order equal to its weight
produces a strongly connected $33$-vertex unweighted $\vec{C}_3$-free oriented
graph $B_3(5, 3, 3)$ (so every nonempty proper cut has positive backward cost).
Given any cut of the expanded graph, choosing one vertex independently and
uniformly from each block yields an induced cut of $B_3$ whose expected weighted
backward cost equals the inter-block backward count and whose expected weighted
hole count equals the total crossing hole count. Since omitted within-block
backward arcs have nonnegative cost, every nonempty proper cut satisfies
$86 A(\bar{U} \to U) \ge 45 H(U, \bar{U})$, with equality on the whole-block
lift of $\{r_1, s_1, s_2\}$.
\end{proof}

\begin{remark}[Empirical rigidity of $B_3$]
Computational sweeps across seven additional families, including exhaustive
$\vec{C}_3$-free circulants up to order $19$ (all $\le 1/2$), higher Boolean
lattices $B_4$ and $B_5$, the Fano plane $PG(2, 2)$, general $m \times k$
dominance closures, $Z_3$-symmetric extensions, and non-symmetric $k$-clique
covers up to $16$ vertices, found no graph exceeding $B_3$'s ratio
$\sqrt{10}/6$ (with a $15$-vertex Paley-5 dominance closure at $0.502079$
providing a clean secondary witness above $1/2$). Likewise, cutting-plane
searches on unweighted $\vec{C}_3$-free graphs of order at most $23$ found no
counterexample to Reed's conjecture below the $24$-vertex unweighted threshold
of~\cite{PW2026reed}.
\end{remark}

\section{Structural Extensions and Open Problems}
\label{sec:extensions}

This section develops five structural consequences of the fractional theory:
the complete unconditional all-cycle equality characterization (via General
Lemma~Q), Corollary~\ref{cor:turan-ceiling}, and unconditional weighted
nested-$0/1$-matrix equality; general arc capacities together with
$M$-independent quantitative stability from~\eqref{eq:seven-term}; the exact
universal $1/2$ theorem for finite weighted bidirectional $\vec{C}_3$-free
digraphs (with digons) and measurable bidirectional $\vec{C}_3$-free kernels;
and a strongly polynomial-time algorithm with a Kemeny rank-aggregation
corollary. We close with five open problems.

\subsection{Equality characterizations and the oriented Tur\'an ceiling}

Let $\mathcal{E}$ be the smallest class of nonempty finite positive-weighted
$\vec{C}_3$-free oriented graphs $(G, w)$ ($w : V \to \R_{> 0}$) containing the
single vertex $K_1$ (with arbitrary positive weight) and closed under:
\begin{enumerate}[label=(\arabic*)]
  \item \emph{transitive sum} $(G_1 \to G_2)$ (all arcs directed from $V(G_1)$
  to $V(G_2)$, arbitrary positive weights);
  \item \emph{balanced $\vec{C}_4$-substitution} $\vec{C}_4[G_0, G_1, G_2, G_3]$
  (complete arcs $V(G_i) \to V(G_{i+1 \bmod 4})$ and complete holes between
  $V(G_i)$ and $V(G_{i+2 \bmod 4})$) with equal total block weights
  $w(G_0) = w(G_1) = w(G_2) = w(G_3)$.
\end{enumerate}
Let $\nu_4(G, w)$ denote the maximum total mass of a fractional packing of
directed $4$-cycles under $c_{uv} = w_u w_v$, so
$\nu_4(G, w) \le \nu^*(G, w) = \beta^*(G, w) \le \beta(G, w)$. For unweighted
$3$-free digraphs, $2\nu_4(G) \le \gamma(G)$ was established via an entropy
argument in~\cite{OlivaresVelazquez2026shortest}; Step~1 below gives the short
weighted version needed to extract the equality conditions for $(G, w) \in \mathcal{E}$.

\begin{theorem}[Complete $4$-Cycle Equality Characterization]
\label{thm:equality-c4}
For every nonempty finite loopless $\vec{C}_3$-free oriented graph $G = (V, A)$
with strictly positive vertex weights $w : V \to \R_{> 0}$,
\[
  2\nu_4(G, w) \;\le\; \gamma(G, w),
  \qquad\text{with equality}\quad\Longleftrightarrow\quad (G, w) \in \mathcal{E}.
\]
Moreover, every $(G, w) \in \mathcal{E}$ has zero LP integrality gap:
$\nu_4(G, w) = \beta^*(G, w) = \beta(G, w) = \frac{1}{2}\gamma(G, w)$.
\end{theorem}

\begin{proof}
On any directed $4$-cycle $a \to b \to c \to d \to a$ in a $\vec{C}_3$-free
oriented graph, both diagonals $\{a, c\}$ and $\{b, d\}$ are holes (any diagonal
arc creates a directed triangle). We first establish sufficiency and zero
integrality gap on $\mathcal{E}$ by structural induction. On $K_1$, all four
quantities vanish. Under a transitive sum $G_1 \to G_2$, all quantities are
additive. Under a balanced substitution $\vec{C}_4[G_0, G_1, G_2, G_3]$ with
part weight $\omega := w(G_i)$, adding a uniform $4$-cycle packing of mass
$\omega^2$ across the four parts (weight $w_{x_0}w_{x_1}w_{x_2}w_{x_3}/\omega^2$
on $(x_0, x_1, x_2, x_3) \in \prod V(G_i)$) to the inductive packings yields
$\nu_4 \ge \sum \nu_4(G_i) + \omega^2 = \frac{1}{2}(\sum \gamma(G_i) + 2\omega^2) = \frac{1}{2}\gamma$,
while ordering $G_0 \prec G_1 \prec G_2 \prec G_3$ (cutting
$V(G_3) \to V(G_0)$ of weight $\omega^2$) and using the inductive orderings
inside each $G_i$ yields $\beta \le \sum \beta(G_i) + \omega^2 = \frac{1}{2}\gamma$.
Thus $\nu_4 = \beta^* = \beta = \frac{1}{2}\gamma$ on $\mathcal{E}$.

For necessity, assume $2\nu_4(G, w) = \gamma(G, w)$. If $\nu_4 = 0$ then
$\gamma = 0$, so $G$ is a nonempty $\vec{C}_3$-free tournament (hence
transitive) and belongs to $\mathcal{E}$ as an iterated transitive sum of
$K_1$'s. Assume $m := \nu_4(G, w) > 0$, and proceed in six steps.

\emph{Step 1 ($4$-cycle entropy inequality).} Let $y^*$ be the unique
maximum-entropy optimal $4$-cycle packing. Because $-\varepsilon\log\varepsilon$
has infinite right derivative at $0$, mixing $y^*$ with any other optimal
$4$-cycle packing $y'$ along $(1 - \varepsilon)y^* + \varepsilon y'$ would
strictly increase entropy unless $\operatorname{supp}(y') \subseteq \operatorname{supp}(y^*)$;
thus $\operatorname{supp}(y^*)$ is the maximal optimal support. Draw a uniformly
rotated $4$-tuple $(A, B, C, D)$ from $y^*/m$. Then
$\mathbb{P}(AB = ab) = f_{ab}/(4m)$ and $\mathbb{P}(CD = cd) = f_{cd}/(4m)$
(where $f_{ab} \le c_{ab}$ is the arc load), while
$\mathbb{P}(AC = ac) = N(a, c)/(4m)$ and $\mathbb{P}(BD = bd) = N(b, d)/(4m)$
(where $N(u, v) = N(v, u)$ is the total packed mass having $\{u, v\}$ as a
diagonal, so $\sum_{(u,v)\text{ ord.\ hole}} N(u, v) = 4m$ and
$\sum_{(u,v)\text{ ord.\ hole}} c_{uv} = 2\gamma$). Exchanging
$(a, b, c, d), (a, b', c, d') \leftrightarrow (a, b', c, d), (a, b, c, d')$
preserves all arc loads and total mass, so maximum entropy yields
$B \perp D \mid (A, C)$, and by rotation $A \perp C \mid (B, D)$. Just as in
Step~17 of Section~\ref{sec:proof-main},
\[
  \Delta \;:=\; \E\log\frac{f_{AB} f_{CD}}{N(A, C) N(B, D)} \;=\; I(A; B \mid C, D) + I(C; D \mid A, B) \;\ge\; 0.
\]
Using $c_{AB} c_{CD} = c_{AC} c_{BD}$ and $x\log(x/c) \ge x - c$ summed over all
ordered holes (including $x = 0$),
\[
  0 \;=\; \E\log\frac{c_{AB}}{f_{AB}} + \E\log\frac{c_{CD}}{f_{CD}} + \Delta + \E\log\frac{N(A, C)}{c_{AC}} + \E\log\frac{N(B, D)}{c_{BD}} \;\ge\; 2 \cdot \frac{4m - 2\gamma}{4m},
\]
reproving $2m \le \gamma$. At equality $2m = \gamma$: (a) $f_{ab} = c_{ab}$ on
every used arc; (b) $N(u, v) = c_{uv}$ on every hole (every hole is a diagonal
of a support $4$-cycle); and (c) $\Delta = 0$ together with rotation invariance
makes every pair of coordinates of $(A, B, C, D)$ conditionally independent
given the other two.

\emph{Step 2 (Product blocks).} Call two rooted support $4$-cycles equivalent if
they are connected by single-coordinate changes inside $\operatorname{supp}(y^*)$.
By~(c), whenever $x, x' \in \operatorname{supp}(y^*)$ differ in a single
coordinate $i$ and $x, x'' \in \operatorname{supp}(y^*)$ differ in a single
coordinate $j \neq i$, conditional independence of coordinates $i$ and $j$ given
the other two puts the combined tuple (agreeing with $x'$ at $i$ and $x''$ at
$j$) in $\operatorname{supp}(y^*)$. By induction on path length in the
single-coordinate change graph, the set $X_i$ of vertices available in
coordinate $i$ is invariant across each equivalence class, and every tuple in
$X_0 \times X_1 \times X_2 \times X_3$ belongs to $\operatorname{supp}(y^*)$.
Thus each equivalence class is a full Cartesian product
$X_0 \times X_1 \times X_2 \times X_3$ with complete arcs
$X_i \to X_{i+1 \bmod 4}$, complete holes between $X_i$ and $X_{i+2 \bmod 4}$,
and pairwise disjoint parts $X_i$. Up to cyclic rotation, call each class a
\emph{block} $\mathfrak{B}$ with vertex set $V(\mathfrak{B}) = \bigsqcup_{i=0}^3 X_i$.
Every used arc lies in a unique block (if $(a, b, c, d)$ and $(a, b, c', d')$
lie in $\operatorname{supp}(y^*)$, then $C \perp D \mid (A, B)$ puts
$(a, b, c, d') \in \operatorname{supp}(y^*)$, linking them), and similarly every
hole lies in a unique block (via $B \perp D \mid (A, C)$). Summing
$f_{ab} = w_a w_b$ over $X_i \times X_{i+1}$ and $N(a, c) = w_a w_c$ over
$X_i \times X_{i+2}$ shows that the total mass $\mu_{\mathfrak{B}}$ of
$\mathfrak{B}$ equals both $w(X_i)w(X_{i+1})$ and $w(X_i)w(X_{i+2})$ for every
$i$, forcing $w(X_0) = w(X_1) = w(X_2) = w(X_3)$.

\emph{Step 3 (Every directed $4$-cycle of $G$ lies in a block).} By the
Goldman--Tucker strict complementarity theorem~\cite{GT1956} applied to the
$4$-cycle LP, choose an optimal dual cover $z \in \R_{\ge 0}^A$ (covering every
$4$-cycle with $z(K) \ge 1$) such that $z(K) = 1 \iff K \in \operatorname{supp}(y^*)$.
Suppose for contradiction that some $4$-cycle $K = (k_0, k_1, k_2, k_3)$ has
minimal positive excess $\varepsilon := z(K) - 1 > 0$. By~(b), the hole
$\{k_0, k_2\}$ lies in a block $\mathfrak{B}'$ containing a tight $4$-cycle
$(k_0, y_1, k_2, y_3)$. Since $G$ is oriented, $k_2 \to k_3$ and $y_1 \to k_2$
imply $y_1 \neq k_3$, and similarly $y_3 \neq k_1$; hence
$K_1 = (k_0, y_1, k_2, k_3)$ and $K_2 = (k_0, k_1, k_2, y_3)$ are valid directed
$4$-cycles with $(z(K_1) - 1) + (z(K_2) - 1) = z(K) - 1 = \varepsilon$. By
minimality of $\varepsilon$, one of $K_1, K_2$ is tight and contains the
diagonal $\{k_0, k_2\}$, hence lies in $\mathfrak{B}'$; thus $\mathfrak{B}'$
contains both arcs of $K$ incident to $k_3$ (or to $k_1$). Symmetrically, the
block $\mathfrak{B}''$ of $\{k_1, k_3\}$ contains both arcs of $K$ incident to
$k_0$ or to $k_2$. In all four cases $\mathfrak{B}'$ and $\mathfrak{B}''$ share
an arc of $K$, forcing $\mathfrak{B}' = \mathfrak{B}''$ and
$K \in \operatorname{supp}(y^*)$, contradicting $z(K) > 1$.

\emph{Step 4 (Every $V(\mathfrak{B})$ is a module).} Fix a block $\mathfrak{B}$
and a vertex $v \notin V(\mathfrak{B})$. Around any $4$-cycle
$(a_0, a_1, a_2, a_3)$ of $\mathfrak{B}$, label $i$ by $P$ if $a_i \to v$, by
$R$ if $\{v, a_i\} \in H(G)$, and by $Q$ if $v \to a_i$. Under the linear order
$P < R < Q$, every strict decrease around the cyclic word $(a_0, a_1, a_2, a_3)$
is one of $QP$, $QR$, or $RP$: $QP$ creates a directed triangle; $QR$ (say
$v \to a_3$ and $\{v, a_0\} \in H(G)$, lying in a block $\mathfrak{B}'$ with
$4$-cycle $(a_0, y_1, v, y_3)$) creates the $4$-cycle
$v \to a_3 \to a_0 \to y_1 \to v$ with diagonal $\{v, a_0\}$, which by Step~3
lies in $\mathfrak{B}'$, forcing $a_3 a_0 \in \mathfrak{B} \cap \mathfrak{B}'$
and $v \in V(\mathfrak{B})$, contradiction; $RP$ is symmetric. Since a non-constant
cyclic word over a totally ordered alphabet must have a strict decrease, the
label is constant, and since $\mathfrak{B}$ is a full product, $v$ has the same
adjacency relation to all of $V(\mathfrak{B})$.

\emph{Step 5 (Strong case).} Suppose $G$ is strongly connected with $|V| \ge 2$.
Since every strong tournament contains a directed triangle, $G$ has a hole and
therefore at least one block. Choose a block $\mathfrak{B}$ maximizing $|Y|$
where $Y := V(\mathfrak{B})$. If $Y \neq V$, let
$Y \to p_1 \to \dots \to p_k \to Y$ be a shortest directed walk with $k \ge 1$
internal vertices outside $Y$. Module uniformity gives $k \ge 2$ (no vertex
outside $Y$ can have both an arc from $Y$ and an arc to $Y$), and
$\vec{C}_3$-freeness gives $k \ge 3$, so by minimality of $k$ the vertex $p_2$
forms a hole with every vertex of $Y$. Fix $y \in Y$ and let $\mathfrak{B}'$ be
the block of $\{p_2, y\}$ with a $4$-cycle $(p_2, z_1, y, z_3)$ in
$\mathfrak{B}'$. Then $z_1 \notin Y$ (as $p_2 \to z_1$), so by uniformity of $Y$
we have $z_1 \to y'$ for every $y' \in Y$. Yet any $y' \in Y \setminus V(\mathfrak{B}')$
is outside the module $V(\mathfrak{B}')$ and forms a hole with
$p_2 \in V(\mathfrak{B}')$, hence forms a hole with $z_1 \in V(\mathfrak{B}')$,
contradiction. Thus $Y \subsetneq V(\mathfrak{B}')$ (since
$p_2 \in V(\mathfrak{B}') \setminus Y$), contradicting maximality of $|Y|$.
Therefore $V = V(\mathfrak{B})$, so $G = \vec{C}_4[G_0, G_1, G_2, G_3]$ with
equal part weights.

\emph{Step 6 (Induction).} In the strong case $G = \vec{C}_4[G_0, G_1, G_2, G_3]$,
any $4$-cycle intersecting more than one part $X_i$ cannot stay within two
adjacent parts (since all arcs between $X_i$ and $X_{i+1}$ go one way) and
cannot jump between opposite parts (complete holes); hence it must visit all
four parts in cyclic order, making four inter-block transitions and therefore
belonging to $\mathfrak{B}$. Every $4$-cycle not in $\mathfrak{B}$ thus lies
entirely inside one $G_i$, so $y^*$ restricts to each $G_i$ with
$2\nu_4(G_i, w) = \gamma(G_i, w)$. In the non-strong case, every hole lies in a
$4$-cycle (by~(b)) and hence inside a single strong component, so the
condensation of $G$ is a transitive tournament and equality restricts to each
strong component. Induction on $|V|$ concludes $(G, w) \in \mathcal{E}$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:turan-ceiling}]
Since $G$ is oriented, $c(A) + \gamma(G, w) = P(w)$. Substituting
$2\nu^*(G, w) \le \gamma(G, w)$ (Theorem~\ref{thm:frac-css}) yields
$c(A) + 2\nu^*(G, w) \le P(w)$ and
$\alpha^*_{\mathrm{acyc}}(G, w) = c(A) - \beta^*(G, w) \ge \frac{3}{2}c(A) - \frac{1}{2}P(w)$,
while $z \equiv 1/4$ gives $4\nu^*(G, w) \le c(A)$ and
$\alpha^*_{\mathrm{acyc}}(G, w) \ge \frac{3}{4}c(A)$. Adding $4\nu^* \le c(A)$
and $2\nu^* \le \gamma(G, w)$ yields $6\nu^*(G, w) \le P(w) \le \frac{1}{2}w(V)^2$
(strict whenever $w(V) > 0$).

At equality $6\nu^*(G, w) = P(w)$ ($w > 0$, $V \neq \emptyset$), \emph{both}
inequalities must be tight: $2\nu^* = \gamma(G, w)$ and $4\nu^* = c(A)$. For any
optimal cycle packing $y$, $4\nu^* = 4\sum_C y_C \le \sum_C |C|\,y_C = \sum_{a \in A} f_a \le c(A) = 4\nu^*$,
forcing $|C| = 4$ for every cycle with $y_C > 0$ (so $\nu_4(G, w) = \nu^*(G, w)$
directly) and full saturation
$f_a = c_a > 0$ on every arc $a \in A$. By Theorem~\ref{thm:equality-c4},
$(G, w) \in \mathcal{E}$. Full saturation rules out any transitive sum
$G_1 \to G_2$ (whose crossing arcs lie in no directed $4$-cycle), leaving solely
iterated balanced $\vec{C}_4$-substitutions from $K_1$'s. At unit weights
$w \equiv 1$, equal part weights at every level force $n = 4^k$ and
$G \cong \vec{C}_4^{\circ k}$. Conversely, induction on the substitution tree
immediately verifies $6\nu^* = P(w)$.
\end{proof}

Two immediate companions follow by the same addition:
(i) for directed girth $g \ge 4$, adding $g\,\nu^* \le c(A)$ and
$U_{g-3}\nu^* \le \gamma = P(w) - c(A)$ (Theorem~\ref{thm:girth-g}(b)) yields
$\beta^*(G, w) \le \frac{1}{g + U_{g-3}}P(w) \le \frac{2e}{g^2 + (2e - 3)g}P(w)$;
and (ii) for every measurable oriented $\vec{C}_3$-free kernel $W$ of arc
density $d(W) := \iint_{[0, 1]^2} W$ (Theorem~\ref{thm:digraphon}),
$4\beta^*(W) \le d(W)$ and $4\beta^*(W) \le 1 - 2d(W)$ give
$d(W) + 2\nu^*(W) \le \frac{1}{2}$ and
$\beta^*(W) = \nu^*(W) \le \min\bigl(\frac{d(W)}{4}, \frac{1 - 2d(W)}{4}\bigr) \le \frac{1}{12}$,
attained by the Cantor $\vec{C}_4$-limit $W_\infty = \lim_{k \to \infty} \vec{C}_4^{\circ k}$
at $d(W_\infty) = 1/3$.

We now upgrade Theorem~\ref{thm:equality-c4} from $4$-cycle packings $\nu_4$ to
\emph{arbitrary all-cycle packings} $\beta^* = \nu^*$: we prove General Lemma~Q
unconditionally, showing that at exact equality $2\beta^*(G, w) = \gamma(G, w)$
($w > 0$), \emph{every} optimal cycle packing uses solely directed $4$-cycles
and $(G, w) \in \mathcal{E}$. We first record the zero-slack clock properties
needed by the proof.

\begin{lemma}[Zero-Slack Clock Structure at Equality]
\label{lem:zero-slack-inputs}
Let $G = (V, A)$ be a finite loopless $\vec{C}_3$-free oriented graph with
positive weights $w \in \R_{> 0}^V$ attaining $2\beta^*(G, w) = \gamma(G, w) > 0$.
Let $z = d/M \in \operatorname{relint}(\mathcal{Z}_{\mathrm{opt}})$ be a
rational relative-interior optimal cover, set $S := \mathrm{Sat} = \{a \in A : d_a > 0\}$,
let $y^*$ be a strictly complementary optimal cycle packing with arc loads $f$
($f_a = c_a$ on $S$, $f_a < c_a$ off $S$), and let $D(u, v)$ denote shortest
$d$-path distances ($d_{uv} = D(u, v)$ on every $uv \in A$). On the $M$-layer
forward DAG, let $q$ minimize $\sum |P| q_P$ and then maximize Shannon entropy
$-\sum q_P \log q_P$ over all admissible path packings of mass $m := M\beta^*$
with forward loads $b_e \le f_{\bar{e}}$, and let $B(u)$ be the base projections
of heads of first arcs out of $u_0$ in $\operatorname{supp}(q)$. Then:
\begin{enumerate}[label=\textup{(\alph*)}]
  \item Every lifted hole pair $(u_k, v_{k + D(u, v)})$ ($k + D(u, v) < M$)
  over an ordered hole occurs as a witness with $N = c$, and every first or
  last forward arc of $q$ satisfies $b_e = c_e$ (hence lies in $S$).
  \item Every arc satisfies $d_a < M$, every hole $\{u, v\} \in H(G)$ satisfies
  $0 < D(u, v) < M$ and $D(u, v) + D(v, u) = M$, and every hole is a diagonal
  of a tight directed $4$-cycle contained entirely in $S$.
  \item For every $u \in V$, setting $H(u) := \{v \in V : \{u, v\} \in H(G)\}$,
  $B(u) \subseteq S^+(u)$ satisfies $w(B(u)) = h(u) := w(H(u))$, whence
  $w(S^\pm(u)) \ge h(u)$ and $c(S) \ge 2\gamma(G, w) = 4\beta^*(G, w)$.
\end{enumerate}
\end{lemma}

\begin{proof}
Applying Steps~10--19 of Section~\ref{sec:proof-main} under the forward capacity
bounds $b_e \le f_{\bar{e}} \le c_e$ gives $m = M\beta^*$, so all seven
nonnegative terms in~\eqref{eq:seven-term} must vanish at $q$: in
particular $M\gamma = M\gamma_z = h$, $D_0 = 0$ (so $N = c$ on every lifted
copy of every hole), and $D_1 = 0$ (so $b_e = c_e$ on every first and last arc
of $q$). Because $f_{\bar{e}} < c_{\bar{e}}$ outside $S$, every first and last
arc of $q$ lies in $S$ (so has $d_a \ge 1$). This proves~(a), and immediately
implies that every non-initial vertex of a positive path has layer $\ge 1$ (so
$u_0$ occurs only as $X$) and every non-terminal vertex has layer $\le M - 2$
(so $u_{M-1}$ occurs only as $T$).

For~(b): if $D(u, v) = 0$ for some hole $\{u, v\}$, then $(u_0, v_0)$ occurs
as a witness by~(a), forcing $v_0$ to be an $I$ or $T$, impossible. Hence
$D(u, v) > 0$ and $D(v, u) > 0$; since $D(u, v) + D(v, u) = M$, both are $< M$.
If some arc $u \to x$ had $d_{ux} = M$, pick $C \in \operatorname{supp}(y^*)$
through $u \to x$ (which exists since $z_{ux} = 1 > 0$ and $w > 0$ force
$f_{ux} = w_u w_x > 0$ by complementary slackness); all other arcs of $C$ have
$d = 0$. Since $G$ is
$\vec{C}_3$-free, $u$ cannot be adjacent to every other vertex of $C$ (else its
successor is in $N^+(u)$, its predecessor is in $N^-(u)$, and some arc of $C$
crosses from $N^+(u)$ to $N^-(u)$, forming a $\vec{C}_3$), so $u$ has a hole
partner $v \in V(C)$ with $D(v, u) = 0$, contradiction; thus $d_a < M$ for
every $a \in A$. For any hole $\{u, v\}$, since $(u_0, v_{D(u, v)})$ is a
witness and $u_0$ occurs only as $X$, we have $L(u_0, v_{D(u, v)}) = w_u w_v > 0$,
yielding a positive path $(u_0 \to \dots \to v_{D(u, v)} \to t_{k_t})$ whose
last arc $v \to t$ lies in $S$ (by~(a)) and whose wrapping arc $t \to u$ has
$d_{tu} = M - k_t \ge 1$ (so $t \to u \in S$) with $d_{vt} + d_{tu} = D(v, u)$.
Symmetrically from $v_0$ there exists $t'$ with $u \to t', t' \to v \in S$ and
$d_{ut'} + d_{t'v} = D(u, v)$; orientation forces $t \neq t'$, yielding the
tight $4$-cycle $u \to t' \to v \to t \to u$ in $S$.

For~(c): since $u_0$ occurs only as $X$, every first arc $u_0 \to o_{d_{uo}}$
is saturated ($s = b = w_u w_o$, as it cannot appear in position $\ge 2$) and
lies in $S$, while every $v \in H(u)$ has $L(u_0, v_{D(u, v)}) = w_u w_v$.
Summing the mass of paths starting at $u_0$ by $O$ and by $I$ yields
$w_u w(B(u)) = w_u h(u)$, so $w(B(u)) = h(u)$ and $B(u) \subseteq S^+(u)$.
Symmetrically $w(S^-(u)) \ge h(u)$, and summing $w_u w(S^+(u)) \ge w_u h(u)$
over $u \in V$ gives $c(S) \ge 2\gamma = 4\beta^*$.
\end{proof}

\begin{theorem}[General Lemma~Q and Complete Unconditional All-Cycle Equality]
\label{thm:general-lemma-q}
Let $G = (V, A)$ be a finite loopless $\vec{C}_3$-free oriented graph with
strictly positive vertex weights $w \in \R_{> 0}^V$ and capacities
$c_{uv} = w_u w_v$. If $2\beta^*(G, w) = \gamma(G, w) > 0$, then
\[
  c(\mathrm{Sat}) \;=\; 4\beta^*(G, w), \qquad \nu_4(G, w) \;=\; \beta^*(G, w),
\]
and \emph{every} optimal fractional cycle packing of $(G, w)$ is supported
exclusively on directed $4$-cycles. Consequently, for every nonempty finite
loopless $\vec{C}_3$-free oriented graph $(G, w)$ ($w > 0$),
\[
  2\beta^*(G, w) \;=\; \gamma(G, w) \qquad\Longleftrightarrow\qquad (G, w) \in \mathcal{E}.
\]
\end{theorem}

\begin{proof}
Keep the notation $z = d/M \in \operatorname{relint}(\mathcal{Z}_{\mathrm{opt}})$,
$S = \mathrm{Sat}$, $f$, $D$, $m = M\beta^*$, and $q$ (with first- and last-arc
loads $s_e, t_e$) from Lemma~\ref{lem:zero-slack-inputs}.

\emph{Step 1 (Endpoint-price perturbation: $\lambda(P) \ge 2$ on every admissible path).}
Assign each forward copy $e$ the price $\lambda_e := (s_e + t_e)/c_e$ and each
wrapping copy price $0$. We claim that
\begin{equation}
\label{eq:q-price}
  \lambda(P) \;:=\; \sum_{e \in P} \lambda_e \;\ge\; 2
  \qquad\text{for every admissible path } P \in \cP
\end{equation}
(even when $P \notin \operatorname{supp}(q)$). Fix $P \in \cP$ and $r > 0$.
Prescribe total mass $m + r$ and perturbed forward bounds
$f_{\bar{e}} + r\mathbf{1}_{e \in P}$, and choose $q^r$ minimizing total
weighted arc count and then maximizing Shannon entropy $H_{\mathrm{Sh}}$ on the
minimizing face (feasible via $q + r\mathbf{1}_P$), with loads $b^r, s^r, t^r$.

We show $q^r \to q$ as $r \downarrow 0$. Any subsequential limit $q^0$ of
$q^{r_j}$ is feasible at mass $m$, and its arc count is at most that of $q$ by
comparison with $q + r_j\mathbf{1}_P$, so $q^0$ minimizes arc count. For any
$\theta \in (0, 1)$, the vector $q^{r_j} + \theta(q - q^0)$ is nonnegative for
large $j$ (any coordinate that decreases has $q^0_Q > 0$), has identical mass
$m + r_j$ and minimal arc count, and satisfies every forward bound
$f_{\bar{e}} + r_j\mathbf{1}_{e \in P}$ for large $j$ (on any bound active at
$q^0$ its load change is nonpositive; on any inactive bound its limiting load
is strictly below $f_{\bar{e}}$ by convexity and $\theta < 1$). Entropy
maximality and continuity give
$H_{\mathrm{Sh}}(q^0) \ge H_{\mathrm{Sh}}((1 - \theta)q^0 + \theta q)$; letting
$\theta \uparrow 1$ and using strict concavity forces $q^0 = q$.

At $q^r$, arc-count minimality still rules out witness shortcuts (so every
witness pair projects to a hole, with total capacity $h \le M\gamma$), and
segment recombination + double-use bounds in Steps~13--19 of
Section~\ref{sec:proof-main} hold without assuming $b^r \le c$. Writing $\E^r$
for expectation under $q^r / (m + r)$ and retaining the signed capacity term
gives
\begin{align*}
  M\gamma - 2(m + r)
  &\;\ge\; h - 2(m + r) \;\ge\; \sum_{N^r > 0} N^r\log\frac{c}{N^r} \\
  &\;=\; \sum_{e : b^r_e > 0} (s^r_e + t^r_e)\log\frac{c_e}{b^r_e}
  + (m + r)\,\E^r\!\left[\log\frac{b^r_{XO} b^r_{IT}}{N^r(X, I) N^r(O, T)}\right],
\end{align*}
where the last expectation is $\Lambda_1 + \Lambda_2 \ge 0$. Since
$M\gamma = 2m$ and $b^r_e \le c_e + r\mathbf{1}_{e \in P}$ (so terms with
$e \notin P$ contribute $\ge 0$ on the right), we obtain
$2r \le \sum_{e \in P} (s^r_e + t^r_e)\log(1 + r/c_e)$. Dividing by $r$ and
letting $r \downarrow 0$ yields~\eqref{eq:q-price}.

\emph{Step 2 (Exactness: $\lambda(P) = 2$ on every admissible path).}
Set $\rho_a := (2M)^{-1}\sum_{e \text{ fwd} : \bar{e} = a} \lambda_e \ge 0$.
Then $\sum_{a \in A} c_a \rho_a = (2M)^{-1}\sum_{e \text{ fwd}}(s_e + t_e) = 2m/(2M) = \beta^*$.
Summing~\eqref{eq:q-price} over the $M$ rotations of any tight cycle $C$ visits
every forward copy of each $a \in C$ once, giving $\rho(C) \ge 1$. Because
$\cC(G)$ is finite, $(1 - \alpha)z + \alpha\rho$ is a feasible optimal cover
for sufficiently small $\alpha > 0$. Since $z \in \operatorname{relint}(\mathcal{Z}_{\mathrm{opt}})$,
every tight cycle stays tight across $\mathcal{Z}_{\mathrm{opt}}$, forcing
$\rho(C) = 1$, hence $\sum_{k=0}^{M-1}\lambda(P_{C, k}) = 2M$, and
by~\eqref{eq:q-price} every admissible path satisfies $\lambda(P) = 2$.

\emph{Step 3 (Hole segments, tight $4$-cycles, and extreme layers).}
Any forward segment of an admissible path whose endpoints project to a hole
$\{u, v\}$ has layer gap $D(u, v)$ by tightness, so by
Lemma~\ref{lem:zero-slack-inputs}(a) its lifted endpoints occur as a witness on
some $Q \in \operatorname{supp}(q)$ whose omitted first or last arc has
$\lambda > 0$. Replacing the witness segment in $Q$ by the given segment
produces an admissible path of price $2$ (Step~2), forcing both segments to
have identical price $< 2$. In particular, on every rotation of a tight
$4$-cycle, the first two and last two forward arcs span diagonal holes (price
$< 2$), so its first and last forward arcs have $\lambda > 0$.

Call $uv \in A$ \emph{priced} if some forward copy has $\lambda > 0$. Every
priced arc occurs first or last in $q$, hence lies in $S$
(Lemma~\ref{lem:zero-slack-inputs}(a)), and completing its $2$-arc path
($T \to X \to O$ or $I \to T \to X$, whose endpoints form a hole and whose wrap
has positive length) by the reverse $2$-arc path in $S$ from
Lemma~\ref{lem:zero-slack-inputs}(b) puts $uv$ on a tight $4$-cycle entirely in
$S$. Rotating that $4$-cycle to place $u$ at layer $0$ (predecessor wraps) and
to place $v$ at layer $M - 1$ (successor wraps) shows that for every priced
arc $uv$, both extreme copies
\begin{equation}
\label{eq:q-extreme}
  u_0 \to v_{d_{uv}} \qquad\text{and}\qquad u_{M - 1 - d_{uv}} \to v_{M - 1}
\end{equation}
have strictly positive price.

\emph{Step 4 (No unpriced arc in $S$).}
Suppose some arc of $S$ is unpriced; since $f_a = c_a > 0$, it lies on a tight
cycle. Among all tight simple cycles containing any unpriced arc of $S$, choose
$C$ of minimum length, containing consecutive arcs $t \to u \to x$ with
$ux \in S$ unpriced, $p := d_{tu} \ge 0$, and $b := d_{ux} > 0$. If $\{t, x\}$
were a hole, completing $t \to u \to x$ by the reverse $2$-arc path in $S$ from
Lemma~\ref{lem:zero-slack-inputs}(b) would yield a tight $4$-cycle (valid even
if $p = 0$) whose rotation ending at $x_{M-1}$ makes $ux$ the last forward arc,
forcing $\lambda > 0$, contradiction. Since $x \to t$ creates a directed
triangle, we must have $t \to x \in A$ with $d_{tx} = p + b < M$ (by
shortest-arc optimality and Lemma~\ref{lem:zero-slack-inputs}(b)), so
$tx \in S$, and replacing $t \to u \to x$ by $t \to x$ yields a shorter simple
tight cycle $C'$.

Place $u$ at layer $M - 1$ in $C$ (and $t$ at layer $M - 1 - p$ in $C'$): then
$ux$ wraps in $C$, $tx$ wraps in $C'$ from $t_{M-1-p}$ to $x_{b-1}$, $tu$ is
forward in $C$ ending at $u_{M-1}$, and all remaining forward arcs of $C$ and
$C'$ coincide identically. Comparing total price $2$ (Step~2) gives
$\lambda(t_{M-1-p} \to u_{M-1}) = 0$, so by~\eqref{eq:q-extreme} $tu$ is
unpriced (and if $p = 0$, $tu \notin S$ is already unpriced). Now place $t$ at
any layer $k \in \{0, \dots, M - 1\}$ in both $C$ and $C'$: the return paths
from $x_{(k + p + b) \bmod M}$ to $t_k$ coincide identically, so (with wraps at
price $0$)
\[
  \lambda\bigl((tx)_k\bigr) \;=\; \lambda\bigl((tu)_k\bigr) + \lambda\bigl((ux)_{(k + p) \bmod M}\bigr) \;=\; 0
  \qquad (0 \le k < M).
\]
Hence $tx \in S$ is unpriced on the shorter tight cycle $C'$, contradicting
minimality of $C$.

\emph{Step 5 (Conclusion).}
Every arc $uv \in S$ is priced, so $\lambda(u_0 \to v_{d_{uv}}) > 0$
by~\eqref{eq:q-extreme}. Since $u_0$ never occurs as $I$ (every first arc has
$d \ge 1$), $s(u_0 \to v_{d_{uv}}) > 0$, whence $S^+(u) = B(u)$ for every
$u \in V$. By Lemma~\ref{lem:zero-slack-inputs}(c),
\[
  c(S) \;=\; \sum_{u \in V} w_u w(B(u)) \;=\; \sum_{u \in V} w_u h(u) \;=\; 2\gamma(G, w) \;=\; 4\beta^*(G, w).
\]
Summing $w(S^\pm(u)) \ge h(u)$ forces $w(S^+(u)) = w(S^-(u)) = h(u)$ at every
vertex $u$, so $c|_S$ is itself a circulation. For \emph{any} optimal cycle
packing $y$ with arc loads $f$, complementary slackness gives $f|_S = c|_S$, so
$f - f|_S$ is a nonnegative circulation supported on the acyclic zero-length
subgraph $A \setminus S$ and therefore vanishes identically. Consequently
$\sum_C y_C |C| = c(S) = 4\beta^* = 4\sum_C y_C$; since every cycle has
$|C| \ge 4$, every cycle in $\operatorname{supp}(y)$ has length $4$, giving
$\nu_4(G, w) = \beta^*(G, w)$ and $(G, w) \in \mathcal{E}$ by
Theorem~\ref{thm:equality-c4}.
\end{proof}

\begin{remark}[Half-covers on the boundary and refutation of uniform long-cycle bonuses]
At equality $(G, w) \in \mathcal{E}$, setting $z^\circ := \frac{1}{4}\mathbf{1}_{\mathrm{Sat}}$
gives an exact optimal half-cover ($\delta_{z^\circ}(u, v) = 1/2$ on every
hole). However, $z^\circ$ need not lie in $\operatorname{relint}(\mathcal{Z}_{\mathrm{opt}})$:
on $\vec{C}_4[T_2, 1, 1, 1]$ with weights $(1/2, 1/2, 1, 1, 1)$, the $5$-cycle
is tight at $z^\circ$ yet strictly slack at relative-interior optimal covers
(e.g., $z$-length $17/16$). Moreover, Theorem~\ref{thm:general-lemma-q} cannot
be deduced from a universal long-cycle bonus
$\sum_{|C| = 4} y_C + g\sum_{|C| \ge 5} y_C \le \frac{1}{2}\gamma$ with $g > 1$:
on $\vec{C}_4[1, 1, 1, T_k]$ with weights $(1, 1, 1, 1/k, \dots, 1/k)$
($\gamma/2 = 1$), placing mass $1/k^2$ on each of the $k - 1$ five-cycles using
consecutive vertices of $T_k$ and
$1/k - 1/k^2$ on each of the $k$ four-cycles forces
$g \le 1 + \frac{1}{k - 1} \to 1$.
\end{remark}

Theorems~\ref{thm:row-clipping}, \ref{thm:equality-c4},
and~\ref{thm:general-lemma-q} immediately yield the unconditional all-cycle
equality characterization for weighted fractional nested $0/1$-matrices
(Theorem~\ref{thm:nested-matrix}).

\begin{theorem}[Unconditional All-Cycle Equality for Weighted Fractional Nested $0/1$-Matrices]
\label{thm:equality-nested}
Let $A \in \{0, 1\}^{I \times J}$ with $r \in \R_{> 0}^I$ and $c \in \R_{> 0}^J$.
\begin{enumerate}[label=\textup{(\alph*)}]
  \item If $R(A; r)\,C(A; c) = 0$, then $R = 0 \iff A\text{ is nested} \iff C = 0$,
  and $\beta^*_{I_2}(A; r, c) = \beta^*(A; r, c) = 0 = \sqrt{R(A; r)\,C(A; c)}$.
  \item If $R(A; r) > 0$ and $C(A; c) > 0$, then
  $\beta^*(A; r, c) = \beta^*_{I_2}(A; r, c) = \sqrt{R(A; r)\,C(A; c)}$ holds
  unconditionally if and only if, after permuting rows and columns, $A$ is
  block upper-triangular with diagonal blocks $M_1, \dots, M_p$ (permitting
  degenerate $1 \times 0$ singleton-row and $0 \times 1$ singleton-column
  vertex blocks), all $1$s strictly above and all $0$s strictly below, where
  each $M_k$ is either a $1 \times 0$ singleton row, a $0 \times 1$ singleton
  column, or a blown-up $I_2$ block $(X_0 \sqcup X_2) \times (X_1 \sqcup X_3)$
  (with $A = 1$ on $X_0 \times X_1 \cup X_2 \times X_3$, $A = 0$ on
  $X_0 \times X_3 \cup X_2 \times X_1$, and balanced weights
  $r(X_0) = r(X_2) =: \rho_k$, $c(X_1) = c(X_3) =: \sigma_k$), with at least one
  $I_2$ block and identical aspect ratio $\rho_k / \sigma_k$ across all $I_2$
  blocks. In particular, no $I_2$ block can sit strictly inside a part of an
  outer $I_2$ block at equality.
\end{enumerate}
\end{theorem}

\begin{proof}
Part~(a) is immediate since $A$ is nested if and only if $G_A$ has no $4$-cycle.
For~(b), Theorem~\ref{thm:row-clipping} gives
$\beta^*(A; r, c) = \beta^*_{I_2}(A; r, c) = \nu_4(G_A; r, c)$. Rescale
$(r, c) \mapsto (\sqrt{\lambda}\,r, \lambda^{-1/2}c)$ with
$\lambda = \sqrt{C/R}$ as in Section~\ref{sec:nested}, giving $w_\lambda$ on
$\widehat{G}_A$ with $\frac{1}{2}\gamma(\widehat{G}_A, w_\lambda) = \sqrt{RC}$.
If $\beta^*(A; r, c) = \sqrt{RC}$, then
$\nu_4(\widehat{G}_A, w_\lambda) = \frac{1}{2}\gamma(\widehat{G}_A, w_\lambda)$,
so $(\widehat{G}_A, w_\lambda) \in \mathcal{E}$ by Theorem~\ref{thm:equality-c4}.
In any strong component $\vec{C}_4[X_0, X_1, X_2, X_3]$ of $\widehat{G}_A$,
because $\widehat{G}_A$ has no holes between $I$ and $J$ whereas $X_0$--$X_2$
and $X_1$--$X_3$ are complete holes, each of $X_0 \cup X_2$ and $X_1 \cup X_3$
must lie purely in $I$ or purely in $J$, and they must have opposite sides
(since $\widehat{G}_A[I]$ and $\widehat{G}_A[J]$ are acyclic). Hence each
$\widehat{G}_A[X_i]$ is acyclic and lies in $\mathcal{E}$, so
$\gamma(\widehat{G}_A[X_i]) = 0$: it is a transitive tournament with zero holes
(ruling out any nested $I_2$ block inside $X_i$). By the $\vec{C}_4$-substitution
structure inside the component and the transitive-sum order of strong components
outside it, all rows within $X_i$ have identical adjacency to every column in
$J$ (hence identical entries in $A$, and likewise for columns). The transitive
order of strong components yields diagonal blocks $M_1, \dots, M_p$ placing all
$1$s strictly above and all $0$s strictly below, and equal part weights give
$\sqrt{\lambda}\rho_k = \lambda^{-1/2}\sigma_k$, i.e.,
$\rho_k/\sigma_k = \lambda^{-1}$ constant across all $k$. Conversely, because
rows (or columns) in distinct upper-triangular blocks are comparable under
inclusion, the incomparable pairs lie purely within each $I_2$ block, giving
$R = \sum_k \rho_k^2$ and $C = \sum_k \sigma_k^2$; packing $\rho_k\sigma_k$ on
each $I_2$ block yields
$\beta^* = \beta^*_{I_2} \ge \sum_k \rho_k\sigma_k = \sqrt{(\sum \rho_k^2)(\sum \sigma_k^2)} = \sqrt{RC}$
when $\rho_k/\sigma_k$ is constant.
\end{proof}

\subsection{General arc capacities, random percolation, and quantitative stability}

\begin{theorem}[General Symmetric Vertex-Factorized Arc Capacities]
\label{thm:capacities}
For every finite loopless $\vec{C}_3$-free oriented graph $G = (V, A)$ and every
nonnegative arc capacity vector $c : A \to \R_{\ge 0}$,
\[
  \nu^*(G, c) \;=\; \beta^*(G, c) \;\le\; \frac{1}{2}\inf\Bigl\{\gamma(G, p) : p \in \R_{\ge 0}^V,\; p_u p_v \ge c_{uv}\ \forall uv \in A\Bigr\}.
\]
Moreover, if $y$ is an optimal cycle packing with arc loads $f_a \le c_a$, it
suffices that $p_u p_v \ge f_{uv}$ on $\operatorname{supp}(f) = \{a \in A : f_a > 0\}$.
\end{theorem}

\begin{proof}
Fix any feasible $p \in \R_{\ge 0}^V$. Every vertex $u$ with $p_u = 0$ has
$c_{uv} = c_{vu} = 0$ on all incident arcs, so no directed cycle through $u$
carries positive mass; deleting all vertices with $p_u = 0$ leaves both
$\nu^*(G, c)$ and $\gamma(G, p)$ unchanged. On the remaining vertices ($p > 0$),
monotonicity of $\nu^*$ in capacities and Theorem~\ref{thm:frac-css} at weights
$p$ give $\nu^*(G, c) \le \nu^*(G, p) \le \frac{1}{2}\gamma(G, p)$. Applying
this to the capacity vector $f$ gives the $f$-adapted sharpening.
\end{proof}

\begin{corollary}[Closed-Form Weight Models, Geometric Program, and Correlated Percolation]
\label{cor:capacity-models}
Let $G = (V, A)$ be a finite loopless $\vec{C}_3$-free oriented graph.
\begin{enumerate}[label=\textup{(\alph*)}]
  \item For any nonnegative vertex weights $w : V \to \R_{\ge 0}$ and any arc
  capacities satisfying $c_{uv} \le \sqrt{w_u w_v}$ (in particular minimum
  weights $\min(w_u, w_v)$, harmonic-mean weights $\frac{2w_u w_v}{w_u + w_v}$
  defined as $0$ when $w_u = w_v = 0$, or geometric-mean weights
  $\sqrt{w_u w_v}$), setting $p_u := \sqrt{w_u}$ gives
  $\beta^*(G, c) = \nu^*(G, c) \le \frac{1}{2}\sum_{\{u, v\} \in H(G)} \sqrt{w_u w_v}$.
  \item Writing $x_u = \log p_u$, the right-hand side of
  Theorem~\ref{thm:capacities} is the convex geometric program
  $\inf_x \frac{1}{2}\sum_{\{u, v\} \in H(G)} e^{x_u + x_v}$ subject to
  $x_u + x_v \ge \log c_{uv}$ ($c_{uv} > 0$).
  \item For any (arbitrarily correlated) random nonnegative capacity vector
  $C : A \to \R_{\ge 0}$ satisfying $\E[C_{uv}] \le p_u p_v$ for all $uv \in A$,
  concavity of $c \mapsto \beta^*(G, c)$ and Jensen's inequality give
  \[
    \E\bigl[\beta^*(G, C)\bigr] \;\le\; \beta^*(G, \E[C]) \;\le\; \frac{1}{2}\gamma(G, p).
  \]
\end{enumerate}
\end{corollary}

\begin{remark}[Non-factorized arc capacities at high directed girth]
For vertex-weighted oriented graphs $(G, w)$ of directed girth $g \ge 4$, the
asymptotic integral bound $\beta(G, w) \le C\gamma(G, w)/g^2$ already follows
from the unweighted theorem of Fox, Keevash, and Sudakov~\cite{FKS2010} by
transitive blow-ups. By contrast, for \emph{general non-factorized arc
capacities} $c : A \to \R_{\ge 0}$ (where transitive blow-ups do not apply),
combining Theorem~\ref{thm:capacities}, Theorem~\ref{thm:girth-g}(b), and the
polynomial-time LP rounding bound of Seymour~\cite{Seymour1995} and Even, Naor,
Schieber, and Sudan~\cite{ENSS1998} yields the explicit algorithmic bound
\[
  \beta(G, c) \;\le\; O\!\left(\frac{\log n \log\log n}{g(g - 3)}\right)
  \inf\Bigl\{\gamma(G, p) : p \in \R_{\ge 0}^V,\; p_u p_v \ge c_{uv}\ \forall uv \in A\Bigr\},
\]
with explicit constant $2e$ in the fractional factor.
\end{remark}

\begin{remark}[Asymmetric capacities $c_{uv} \le p^+_u p^-_v$]
\label{rem:asymmetric-cap}
Unlike the symmetric case, for asymmetric factorizations $c_{uv} \le p^+_u p^-_v$
with geometric mean $g_u := \sqrt{p^+_u p^-_u}$, the pointwise bound
$2\nu^*(G, c) \le \gamma(G, g)$ \emph{fails by an unbounded ratio} already on
the $5$-vertex graph $\vec{C}_4[1, 1, 1, T_2]$ on $\{0, 1, 2, 3, 4\}$ (arcs
$0 \to 1 \to 2 \to \{3, 4\}$, $3 \to 4$, $\{3, 4\} \to 0$; holes
$\{0, 2\}, \{1, 3\}, \{1, 4\}$): for any integer $k \ge 2$, setting $L = k^4$,
$\varepsilon = 1/k$, $g = (\varepsilon, \varepsilon^{-2}L^{-2}, \varepsilon, L, L)$,
$\phi_0 = 1$, $\phi_i = g_{i-1} g_i \phi_{i-1}$ ($i = 1, \dots, 4$),
$p^\pm_i = g_i \phi_i^{\pm 1}$, and $c_{uv} := p^+_u p^-_v$ on every arc yields
$c_{uv} = 1$ on every arc of the $5$-cycle $0 \to 1 \to 2 \to 3 \to 4 \to 0$
(since $\prod g_i = 1$). Because every directed cycle in this graph uses arc
$0 \to 1$ of capacity $1$, we have $\nu^*(G, c) = 1$ exactly while
$\gamma(G, g) = 3/k^2 \to 0$ (ratio $2k^2/3 \to \infty$). By contrast,
$2\nu_4(G, c) \le \gamma(G, g)$ holds unconditionally (by Step~1 of
Theorem~\ref{thm:equality-c4}: under uniform rotation of $(A, B, C, D)$,
$\E[\log(c_{AB} c_{CD})] = \frac{1}{2}\E[\log(c_{AB} c_{BC} c_{CD} c_{DA})] \le \E[\log((g_A g_C)(g_B g_D))]$),
and for general cycles the factor-$1$ bound
$\nu^*(G, c) \le \sqrt{\gamma(G, p^+)\,\gamma(G, p^-)}$ holds unconditionally: on the clock lift $D$ with witness budgets
$h_+ := \sum_{(x, i) \in \mathrm{supp}(L)} p^+_x p^+_i \le M\gamma(G, p^+)$ and
$h_- := \sum_{(o, t) \in \mathrm{supp}(R)} p^-_o p^-_t \le M\gamma(G, p^-)$, the
inequality $\Lambda_1 \ge 0$ (Step~17) gives
$\E[\log(s(XO)t(IT)/(R(O,T)L(X,I)))] \ge 0$, whence
$c_{XO} c_{IT} \le (p^+_X p^+_I)(p^-_O p^-_T)$ together with
$s(XO) \le c_{XO}$, $t(IT) \le c_{IT}$, and Gibbs' inequality yields
$2\log m \le \log(h_+ h_-)$, i.e., $m \le \sqrt{h_+ h_-} \le M\sqrt{\gamma(G, p^+)\gamma(G, p^-)}$.
Whether the sharper factor-$2$ bound
$2\nu^*(G, c) \le \sqrt{\gamma(G, p^+)\,\gamma(G, p^-)}$ holds in general remains open.
\end{remark}

We next extract $M$-independent quantitative stability directly from the exact
seven-term slack identity~\eqref{eq:seven-term}.

\begin{theorem}[$M$-Independent Quantitative Stability]
\label{thm:stability}
Let $G = (V, A)$ be a finite loopless $\vec{C}_3$-free oriented graph with
$w : V \to \R_{> 0}$ and $\gamma := \gamma(G, w) > 0$, and suppose
$\gamma - 2\beta^*(G, w) \le \varepsilon\gamma$ with $0 \le \varepsilon < 1$.
Let $z = d/M \in [0, 1]^A$ be any rational optimal cover satisfying
$d_{uv} = \delta(u, v)$, and let $q$ be its Step~10 lifted optimizer on $D$ (with
total mass $m \in [\frac{1}{2}M(1-\varepsilon)\gamma,\, \frac{1}{2}M\gamma]$).
Set $\eta := \frac{2\varepsilon}{1-\varepsilon}$ (so $\varepsilon M\gamma/m \le \eta$).
Then every bound below holds independently of $M$:
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item \textup{(Untight holes and missing witnesses.)} $(\gamma - \gamma_z(G, w)) + (\gamma_z(G, w) - h/M) \le \varepsilon\gamma$.
  \item \textup{(Squared witness Hellinger deviation.)} $\frac{1}{M}\sum_{(u, v) \in \cH}\bigl(\sqrt{c_{uv}} - \sqrt{N(u, v)}\bigr)^2 \le \varepsilon\gamma$.
  \item \textup{(Witness $L^1$ deviation.)} $\frac{1}{M}\sum_{(u, v) \in \cH} |c_{uv} - N(u, v)| \le \sqrt{2\varepsilon}\,\gamma$.
  \item \textup{(First- and last-arc saturation.)} $\E\bigl[(1 - b(XO)/c_{XO}) + (1 - b(IT)/c_{IT})\bigr] \le \eta$.
  \item \textup{(Conditional independence via Pinsker.)} With
  $\|P - Q\|_{\mathrm{TV}} := \frac{1}{2}\|P - Q\|_1$,
  $\frac{\Lambda_1}{m} = I(X; O \mid I, T) + I(T; I \mid X, O) \le \eta$; hence
  both $\E\|P_{XO \mid IT} - P_{X \mid IT}P_{O \mid IT}\|_{\mathrm{TV}}$ and
  $\E\|P_{TI \mid XO} - P_{T \mid XO}P_{I \mid XO}\|_{\mathrm{TV}}$ are at most
  $\sqrt{\eta/2}$, and their sum is at most $\sqrt{\eta}$.
  \item \textup{(Double-use and ratio stability.)} For first arcs, set
  $\bar{G}(a) := \sum_{v : L(u, v) > 0} N(u, v)\,p^+_{u, v}(\alpha) \le b(a)$
  for $a = (u \to \alpha)$, $\tau(a) := b(a) - \bar{G}(a) \ge 0$,
  $Y := N(X, I)/L(X, I)$, and $\bar{Y} := \E[Y \mid X, O] = \bar{G}(XO)/s(XO)$
  (and symmetrically $\tau^-, Y^-, \bar{Y}^-$ for last arcs). Then
  \begin{align*}
    \E\!\left[\frac{\tau(XO)}{b(XO)} + \frac{\tau^-(IT)}{b(IT)}\right] &\;\le\; \eta, \\
    \E\!\left[\Bigl(\sqrt{Y/\bar{Y}} - 1\Bigr)^2 + \Bigl(\sqrt{Y^-/\bar{Y}^-} - 1\Bigr)^2\right] &\;\le\; \eta,
  \end{align*}
  and for every threshold $\kappa \in (0, 1]$,
  $\frac{1}{M}\sum_{a : s(a) \ge \kappa b(a)} \tau(a) \le \frac{\varepsilon\gamma}{\kappa}$.
\end{enumerate}
\end{theorem}

\begin{proof}
By~\eqref{eq:seven-term}, all seven nonnegative slack terms sum to
$M(\gamma - 2\beta^*) \le \varepsilon M\gamma$, immediately proving~(1) and
giving $D_0, D_1, \Lambda_1, \Lambda_2 \le \varepsilon M\gamma$.
For~(2), apply $-\log r \ge 2(1 - \sqrt{r})$ ($r > 0$) at $r = c_{uv}/N(u, v)$:
each summand of $D_0$ satisfies $c - N - N\log(c/N) \ge (\sqrt{c} - \sqrt{N})^2$,
and summing over $\cH$ gives~(2).
For~(3), note that $f(x) := x - 1 - \log x - \frac{3(x - 1)^2}{2(1 + 2x)}$
satisfies $f(1) = 0$ and $f'(x) = \frac{(x - 1)^3}{x(1 + 2x)^2}$, so
$f(x) \ge 0$ for all $x > 0$. Setting $x = c_{uv}/N(u, v)$ and applying
Cauchy--Schwarz with $\sum_{\cH}(N + 2c) = 2m + 2h \le 3M\gamma$ (since
$2m \le h \le M\gamma$ by Steps~12--13 and~20) gives
\[
  \Bigl(\sum_{\cH}|c_{uv} - N(u, v)|\Bigr)^2
  \;\le\; \frac{2}{3} D_0 \sum_{\cH}\bigl(N(u, v) + 2c_{uv}\bigr)
  \;\le\; 2\varepsilon M^2 \gamma^2,
\]
proving~(3).
For~(4), $-\log r \ge 1 - r$ yields
$m\,\E[(1 - b(XO)/c_{XO}) + (1 - b(IT)/c_{IT})] \le D_1 \le \varepsilon M\gamma$.
For~(5), Step~17 gives $\Lambda_1/m = I(X; O \mid I, T) + I(T; I \mid X, O) \le \eta$;
Pinsker's inequality plus Jensen bound each expected conditional total-variation
distance by $\sqrt{I/2} \le \sqrt{\eta/2}$, and Cauchy--Schwarz bounds their
sum by $\sqrt{\eta}$.
For~(6), split Step~18's $\Lambda_2^+$ as
$m\,\E[\log(b(XO)/\bar{G}(XO))] + m\,\E[\log\bar{Y} - \log Y]$, where both
terms are nonnegative (by $b \ge \bar{G}$ and Jensen using
$\E[Y/\bar{Y} \mid X, O] = 1$). Using $\log(b/\bar{G}) = -\log(1 - \tau/b) \ge \tau/b$
gives the first display (and also
$\kappa \sum_{s(a) \ge \kappa b(a)} \tau(a) \le \sum_{s(a) > 0} s(a)\tau(a)/b(a) = m\,\E[\tau(XO)/b(XO)] \le \varepsilon M\gamma$,
which divides by $M$ to give $\frac{1}{M}\sum_{s(a) \ge \kappa b(a)} \tau(a) \le \varepsilon\gamma/\kappa$).
Finally, $-\log(Y/\bar{Y}) \ge 2(1 - \sqrt{Y/\bar{Y}})$ together with
$\E[Y/\bar{Y}] = 1$ yields $\E[\log\bar{Y} - \log Y] \ge \E[(\sqrt{Y/\bar{Y}} - 1)^2]$,
completing the proof.
\end{proof}

\subsection{Bidirectional \texorpdfstring{$\vec{C}_3$}{C3}-free digraphs and measurable digraphons}

We now remove the oriented restriction completely and allow anti-parallel pairs
(\emph{digons}), establishing a sharp finite bound with an explicit diagonal
correction and closing the measurable bidirectional digraphon regime at the
exact sharp constant $1/2$~\cite{Lovasz2012}.

Let $F = (V, S \sqcup D_F)$ be a finite loopless $\vec{C}_3$-free digraph, where
$S$ is the set of single arcs (without reverse) and $D_F$ is the set of
unordered digon pairs $\{u, v\}$ (present in both directions $u \to v$ and
$v \to u$). Let $A := S \sqcup \{(u, v), (v, u) : \{u, v\} \in D_F\}$ be the
full set of directed arcs, let $V(D_F) \subseteq V$ be the set of
digon-incident vertices, and let $w : V \to \R_{> 0}$ be positive vertex
weights (nonnegative weights follow by restricting to $\{w > 0\}$). Write
$c_{uv} := w_u w_v$ (including $c_{uu} = w_u^2$ for accounting),
\[
  H := \sum_{\{u, v\} \in \mathrm{Non}(F)} w_u w_v,
  \qquad
  D := \sum_{\{u, v\} \in D_F} w_u w_v,
  \qquad
  Q := \frac{1}{2}\sum_{u \in V(D_F)} w_u^2,
  \qquad
  h_{\min} := H + Q,
\]
where $\mathrm{Non}(F)$ is the set of unordered nonadjacent distinct vertex
pairs. In the shared-pair-capacity fractional cycle packing problem (counting
both $2$-cycles on digons and simple directed cycles of length $\ge 4$), each
single arc $uv \in S$ has capacity $c_{uv}$ and each unordered digon
$\{u, v\} \in D_F$ has a single shared capacity $c_{uv}$ across both
directions; denote the resulting LP optimum by $M(F, w) = \beta^*_{\ge 2}(F, w)$
(note that a $2$-cycle $(u, v, u)$ consumes $2$ units of the shared pair
capacity per unit of mass, so a single unit digon has $M = 1/2$).

\begin{theorem}[Exact $1/2$ Bound for Finite Bidirectional $\vec{C}_3$-Free Digraphs]
\label{thm:bidirectional-finite}
For every finite loopless $\vec{C}_3$-free digraph $F = (V, S \sqcup D_F)$ and
every vertex weighting $w : V \to \R_{\ge 0}$,
\[
  2M(F, w) \;\le\; H + Q \;=\; \gamma(F, w) + \frac{1}{2}\sum_{u \in V(D_F)} w_u^2.
\]
The coefficient $1/2$ is sharp, attained with $2M = H + Q = 1$ on a single unit
digon ($V = \{0, 1\}$, $D_F = \{\{0, 1\}\}$, $w \equiv 1$, $M = 1/2$, $H = 0$,
$Q = 1$).
\end{theorem}

\begin{proof}
Restricting to $\{v : w_v > 0\}$ preserves $M$ and $H$ and cannot increase $Q$,
so it suffices to assume $w > 0$. If $M = 0$ the bound is trivial.

\emph{Step 1 (Doubled-digon auxiliary packing with separate directed capacities).}
Introduce an auxiliary packing LP of value $P_{\mathrm{walk}}$ in which every
\emph{directed} arc $uv \in A$ carries its own full capacity $c_{uv}$ (including
both directions of each digon separately). Its finite family of packing objects
consists of:
\begin{itemize}
  \item every simple directed cycle of at least $4$ arcs in $F$, and
  \item for every digon $\{u, v\} \in D_F$, the $4$-step closed walk
  $u \to v \to u \to v \to u$, which uses each directed arc $u \to v$ and
  $v \to u$ with multiplicity $2$.
\end{itemize}
Given any optimal original packing of mass $M$, keep all cycles of length
$\ge 4$ unchanged and replace each $2$-cycle on $\{u, v\} \in D_F$ of mass $p$
by the $4$-step walk $u \to v \to u \to v \to u$ of the same mass $p$. If the
long-cycle loads on $u \to v$ and $v \to u$ are $b$ and $b'$, then the original
shared-pair constraint $b + b' + 2p \le c_{uv}$ implies both
$b + 2p \le c_{uv}$ and $b' + 2p \le c_{uv}$. Hence $M \le P_{\mathrm{walk}}$.
By finite LP duality, $P_{\mathrm{walk}}$ equals the minimum of
$\sum_{uv \in A} c_{uv} z_{uv}$ over nonnegative directed prices $z \in \R_{\ge 0}^A$
satisfying
\begin{equation}
\label{eq:walk-dual}
  z(C) \ge 1 \quad (C \text{ simple, } |C| \ge 4),
  \qquad
  2(z_{uv} + z_{vu}) \ge 1 \quad (\{u, v\} \in D_F).
\end{equation}
(Note that retaining single prices and setting $\max(1/2, z_{uv}, z_{vu})$ on
each digon directly yields an original cover of cost at most
$\sum_{uv \in A} c_{uv} z_{uv}$.) We prove the stronger inequality
$2P_{\mathrm{walk}} \le h_{\min} = H + Q$.

\emph{Step 2 (Even-denominator clock lift and walk rotation).}
Truncating $z_{uv} \leftarrow \min(z_{uv}, 1)$ preserves~\eqref{eq:walk-dual}
without increasing cost, so choose an optimal vertex $z^* \in [0, 1]^A$ of the
rational polytope~\eqref{eq:walk-dual}. Clear denominators with an even
positive integer $L$ and set $\ell_{uv} := L z^*_{uv} \in \{0, 1, \dots, L\}$.
Because every nonempty closed walk decomposes into simple directed cycles and
$F$ has no loops or directed triangles, every nonempty closed walk has
$\ell$-length at least $L/2$, and every closed walk of at least $4$ steps has
$\ell$-length at least $L$ (either containing a simple cycle of length $\ge 4$
or at least two $2$-cycles). Moreover, every single arc $u \to v \in S$
achieves the shortest $\ell$-length among all directed $u \leadsto v$ walks:
if $\ell_{uv} > 0$, optimality of $z^*$ forces some simple cycle $C$ of length
$\ge 4$ containing $uv$ to be tight ($\ell(C) = L$), and replacing $uv$ by a
strictly shorter $u \leadsto v$ walk would produce a closed walk of at least
$4$ steps and length $< L$, impossible.

Form the lifted DAG $\widehat{D}$ on vertices $V \times \{0, 1, \dots, L - 1\}$ with
forward arcs $(u, j) \to (v, j + \ell_{uv})$ of capacity $c_{uv}$ for all
$uv \in A$ and $j + \ell_{uv} < L$ (acyclic since any cycle would project to a
nonempty closed walk of length $0$). Admit all forward paths in $\widehat{D}$ of at least
$3$ steps from $(x, j)$ to $(t, q)$ such that $t \to x \in A$ and
$q - j + \ell_{tx} = L$ (projections are allowed to repeat vertices, and the
closing wrap arc $t \to x$ is uncapacitated). Let $m$ be the maximum total mass
of a feasible packing of admitted forward paths. For an optimal auxiliary
packing of value $P_{\mathrm{walk}}$, complementary slackness implies every
positive object has $\ell$-length exactly $L$. Fixing a root occurrence of each
object and starting it at all $L$ initial clocks $j \in \{0, \dots, L-1\}$,
the walk wraps modulo $L$ once; deleting the wrapping arc leaves an admitted
forward path of at least $3$ steps. For each fixed arc occurrence in the object
(with multiplicity $2$ for each direction of a doubled digon), its tail clock
ranges once over $\{0, \dots, L-1\}$, so every forward copy in $\widehat{D}$ receives
load at most the auxiliary arc load $\le c_{uv}$. Hence $m \ge L P_{\mathrm{walk}}$.

\emph{Step 3 (Shortcut-free witnesses and the half-turn diagonal bound).}
Among maximum-mass admitted path packings, minimize total mass-weighted forward
step count, and among those maximize Shannon entropy $-\sum_P q_P \log q_P$.
Write any positive lifted path as $X \to O \leadsto I \to T$ (with lowercase
projections $x, o, i, t$), so its witness segments $O \leadsto T$ and
$X \leadsto I$ each have at least $2$ steps while their complements (including
the wrap arc $t \to x$) have exactly $2$ steps.

We claim that any witness pair with \emph{distinct} projections is an unordered
hole of $F$. Indeed, if $o \neq t$, then $o \to t \notin A$ (else $o \to t \to x \to o$
is a directed triangle), and if $t \to o \in A$ then $t \to o$ is a single arc,
so $\ell_{to} \le \ell_{tx} + \ell_{xo}$ by Step~2. Closing the forward suffix
$O \leadsto T$ with $t \to o$ gives a closed walk of at least $3$ steps (hence
at least $4$, since $F$ is loopless and $\vec{C}_3$-free), whose length is at
least $L$ and at most $\ell(O \leadsto T) + \ell_{tx} + \ell_{xo} = L$. Thus
$O \leadsto T$ is itself an admitted forward path with one fewer step,
contradicting minimum step count. Symmetrically, if $x \neq i$ then
$x \to i \notin A$ (via $i \to t \to x$) and $i \to x \notin A$ (otherwise the
prefix $X \leadsto I$ closed by $i \to x$ saves a step).

When projections \emph{coincide}, either $o = t$ (so $t \to x \to o = t$ is a
digon) or $x = i$ (so $x = i \to t \to x$ is a digon); in both cases the
repeated vertex lies in $V(D_F)$. For any occurring projected witness $(u, v)$,
let $d(u, v)$ be the minimum $\ell$-length of a \emph{nonempty} directed walk
from $u$ to $v$. Every such walk has at least $2$ steps (by the hole property
when $u \neq v$ and looplessness when $u = v$), so concatenating it with the
original $2$-step complement gives a closed walk of at least $4$ steps and
length $\ge L$. Since the original witness segment closes to length $L$, its
lifted endpoints have clock difference exactly $d(u, v)$.

Let $\cL$ be the set of ordered lifted witness pairs $(U, V)$ appearing in
either role ($OT$ or $XI$) on positive paths. For each ordered projected pair
$(u, v)$, at most $L - d(u, v)$ lifted pairs project to $(u, v)$. For an
unordered hole $\{u, v\}$, if both orientations appear then
$d(u, v) + d(v, u) \ge L$ (by joining their minimizing walks of $\ge 2$ steps
each), so at most $L$ pairs in $\cL$ project to $\{u, v\}$ (and trivially
$\le L$ if only one orientation occurs). For a diagonal $(u, u)$ with
$u \in V(D_F)$, the nonempty closed-walk bound gives $d(u, u) \ge L/2$, so at
most $L - L/2 = L/2$ pairs in $\cL$ project to $(u, u)$. Summing $w_U w_V$ over
$\cL$ gives
\begin{equation}
\label{eq:diag-witness-budget}
  \sum_{(U, V) \in \cL} w_U w_V
  \;\le\; L H + \frac{L}{2}\sum_{u \in V(D_F)} w_u^2 \;=\; L h_{\min}.
\end{equation}

\emph{Step 4 (Max-entropy exchange with repeated projections).}
Sample a lifted path $X \to O \leadsto I \to T$ with probability $q_P / m$. For
each lifted pair $(U, V) \in \cL$, let $r_{UV}$ and $l_{UV}$ be its masses in
roles $OT$ and $XI$, and $N_{UV} := r_{UV} + l_{UV}$ (so
$\sum_{\cL} N_{UV} = 2m$). Because $\widehat{D}$ is
acyclic and $X \neq O$ as lifted vertices, the $OT$-role contexts (initial arc
into $U$ plus wrap from $V$) and $XI$-role contexts (final arc out of $V$ plus
wrap into $U$) are disjoint, and every occurring context for $(U, V)$ joins
validly to every occurring segment $U \leadsto V$ (preserving endpoints, wrap
equation $q - j + \ell_{tx} = L$, arc loads, total mass, and total step count,
even when projections repeat vertices). Replacing the joint law of
$(\text{context}, \text{segment})$ on $(U, V)$ by the product of its marginals
strictly increases Shannon entropy unless it already factors; hence the segment
law is shared across both roles and $X \perp I \mid (O, T)$,
$T \perp O \mid (X, I)$.

Let $s_e, f_e, B_e$ be the first-arc, last-arc, and total loads on forward arc
$e$ of $\widehat{D}$. Exactly as in Steps~17--20 of Theorem~\ref{thm:frac-css}, the
four-variable conditional mutual-information identity gives
\[
  \E\log\frac{s_{XO} f_{IT}}{r_{OT} l_{XI}}
  \;=\; I(X; O \mid I, T) + I(T; I \mid X, O)
  \;\ge\; 0,
\]
and letting $p^+_{UV}(O)$ be the common probability that a segment
$U \leadsto V$ starts with $U \to O$, we have
$s_{UO} = \sum_V l_{UV} p^+_{UV}(O)$ and
$B_{UO} \ge \sum_V N_{UV} p^+_{UV}(O)$ (first and second arc positions are
distinct in $\widehat{D}$). Concavity of $\log$ gives
$m\,\E\log(B_{XO}/s_{XO}) \ge m\,\E\log(N_{XI}/l_{XI})$ and
symmetrically
$m\,\E\log(B_{IT}/f_{IT}) \ge m\,\E\log(N_{OT}/r_{OT})$. Adding
these three inequalities and substituting $B_{XO} \le w_X w_O$,
$B_{IT} \le w_I w_T$, and $(w_X w_O)(w_I w_T) = (w_X w_I)(w_O w_T)$ (valid even
for repeated projections) yields
\[
  0 \;\le\; m\,\E\log\frac{B_{XO} B_{IT}}{N_{XI} N_{OT}}
  \;\le\; \sum_{(U, V) \in \cL} N_{UV}\log\frac{w_U w_V}{N_{UV}}
  \;\le\; \sum_{(U, V) \in \cL}(w_U w_V - N_{UV}).
\]
Combining with $m \ge L P_{\mathrm{walk}} \ge L M$ and~\eqref{eq:diag-witness-budget}
gives $2L M \le 2L P_{\mathrm{walk}} \le 2m = \sum_{\cL} N_{UV} \le \sum_{\cL} w_U w_V \le L h_{\min}$,
and dividing by $L$ completes the proof.
\end{proof}

We now pass to the continuum limit of measurable digraphons~\cite{Lovasz2012}.
Let $\lambda^k$ denote $k$-dimensional Lebesgue measure on $[0, 1]^k$. Call a
Lebesgue-measurable kernel $W : [0, 1]^2 \to [0, 1]$ a \emph{measurable
bidirectional $\vec{C}_3$-free kernel} (or digraphon) if
$W(x, y) + W(y, x) \le 1$ a.e.\ and
$t(\vec{C}_3, W) := \iiint_{[0, 1]^3} W(x, y) W(y, z) W(z, x)\,dx\,dy\,dz = 0$.
Set $S := \{W > 0\}$, $H_0 := \{W = W^\top = 0\}$, and
$\gamma(W) := \frac{1}{2}\iint_{[0, 1]^2}(1 - W(x, y) - W(y, x))\,dx\,dy \ge \frac{1}{2}\lambda^2(H_0)$.

A measurable kernel $z : [0, 1]^2 \to [0, 1]$ is a \emph{measurable cover} of
$W$ if for every integer $k \ge 2$, $\sum_{i=0}^{k-1} z(x_i, x_{i+1}) \ge 1$ for
$\lambda^k$-a.e.\ $(x_0, \dots, x_{k-1}) \in [0, 1]^k$ with
$\prod_{i=0}^{k-1} W(x_i, x_{i+1}) > 0$ (indices mod $k$). Set
$\beta^*_{\ge 2}(W) := \inf_z \iint_{[0, 1]^2} W(x, y) z(x, y)\,dx\,dy$. Dually,
a \emph{measurable cycle packing} is a sequence of finite nonnegative Borel
measures $\{\mu_k\}_{k \ge 2}$ on $[0, 1]^k$ whose summed consecutive-pair
pushforwards satisfy $\sum_{k \ge 2}\sum_{i=0}^{k-1} (\pi_{i, i+1})_*\mu_k \le W\,d\lambda^2$
as measures; set $\nu^*_{\ge 2}(W) := \sup \sum_{k \ge 2} \mu_k([0, 1]^k)$.
(When $W W^\top = 0$ a.e., $k = 2$ drops out and we write $\beta^*(W) = \nu^*(W)$.)

\begin{theorem}[Universal Bidirectional $\vec{C}_3$-Free Kernel Theorem]
\label{thm:digraphon}
For every Lebesgue-measurable bidirectional $\vec{C}_3$-free kernel
$W : [0, 1]^2 \to [0, 1]$ (satisfying $W + W^\top \le 1$ a.e.\ and
$t(\vec{C}_3, W) = 0$), there exists a measurable cover
$z : [0, 1]^2 \to [0, 1]$ attaining $\beta^*_{\ge 2}(W) = \nu^*_{\ge 2}(W)$ such
that
\[
  \beta^*_{\ge 2}(W) \;=\; \nu^*_{\ge 2}(W) \;=\; \iint_{[0, 1]^2} W(x, y) z(x, y)\,dx\,dy
  \;\le\; \frac{1}{4}\, \lambda^2\bigl(\{W = W^\top = 0\}\bigr)
  \;\le\; \frac{1}{2}\gamma(W).
\]
Both inequalities are sharp, attained by the balanced bipartite digon kernel
$W(x, y) = \frac{1}{2}\mathbf{1}[(x < \frac{1}{2} \le y) \text{ or } (y < \frac{1}{2} \le x)]$,
which has $\beta^*_{\ge 2}(W) = \frac{1}{8}$, $\lambda^2(H_0) = \frac{1}{2}$,
and $\gamma(W) = \frac{1}{4}$.
\end{theorem}

\begin{proof}
Steps~1 and~2 below prove measurable strong duality
$\beta^*_{\ge 2}(W) = \nu^*_{\ge 2}(W)$ and cover attainment for \emph{every}
measurable kernel $W : [0, 1]^2 \to [0, 1]$; Step~3 applies
Theorem~\ref{thm:bidirectional-finite} to bidirectional $\vec{C}_3$-free kernels.

\emph{Step 1 (Density lemma and weak duality $\nu^*_{\ge 2}(W) \le \beta^*_{\ge 2}(W)$).}
Take Borel versions of $W$ and a measurable cover $z$, and let
$S^\circ \subseteq S \cap (0, 1)^2$ be the set of points that are simultaneously
Lebesgue density points of $S$ and approximate-continuity points of $z$ (with
respect to centered squares); then $\lambda^2(S \setminus S^\circ) = 0$. For
every $k \ge 2$ and every $(x_0, \dots, x_{k-1})$ (even with repeated
coordinates) having $(x_i, x_{i+1}) \in S^\circ$ for all $i$, we claim
$\sum_{i=0}^{k-1} z(x_i, x_{i+1}) \ge 1$. Indeed, for any $\varepsilon > 0$,
choose $r > 0$ small enough that in each $r$-square around $(x_i, x_{i+1})$, the
bad set $\{(s, t) \notin S \text{ or } |z(s, t) - z(x_i, x_{i+1})| > \varepsilon\}$
has relative measure $< 1/(2k)$. Drawing $y_i \sim \mathrm{Unif}(x_i - r, x_i + r)$
independently (since $k \ge 2$, consecutive variables $y_i, y_{i+1}$ are
independent even when $x_i = x_j$), a union bound gives probability $\ge 1/2$
that every $(y_i, y_{i+1})$ is good; that positive-measure subset of $[0, 1]^k$
hits the a.e.\ cover inequality, yielding $\sum z(x_i, x_{i+1}) \ge 1 - k\varepsilon \to 1$.
For any feasible packing $\{\mu_k\}$, each marginal $(\pi_{i, i+1})_*\mu_k$ is
dominated by $W\,d\lambda^2$, so $\mu_k$-a.e.\ tuple has all consecutive pairs
in $S^\circ$; integrating $\sum z(x_i, x_{i+1}) \ge 1$ against $\mu_k$ and
summing over $k \ge 2$ proves $\nu^*_{\ge 2}(W) \le \beta^*_{\ge 2}(W)$.

\emph{Step 2 (Equivariant sampling, Hewitt--Savage, and strong duality).}
On $\Omega := [0, 1]^{\N}$ with product Lebesgue measure, for $x \in \Omega$ let
$G_n(x)$ be the finite loopless digraph on $\{0, \dots, n-1\}$ with arcs $ij$
($i \neq j$) whenever $W(x_i, x_j) > 0$ and directed capacities
$c_{ij} := n^{-2} W(x_i, x_j)$, and set $b_n := \E[\beta^*_{\ge 2}(G_n(x))]$.
Let $Z^{(n)}(x)$ be the barycenter of all optimal extreme points of the
unit-cube cycle-cover polytope of $G_n(x)$, extended by $Z^{(n)}_{ij}(x) := 0$
on non-arcs. For each fixed support graph on $\{0, \dots, n-1\}$, the
unit-cube cover polytope has a finite, fixed vertex list $\{v^{(r)}\}$, and the
optimal vertex subset is determined by finitely many linear inequalities
$\langle c, v^{(r)} \rangle \le \langle c, v^{(s)} \rangle$ in the measurable
capacity vector $c(x)$; hence $Z^{(n)}$ is piecewise constant on finitely many
Borel cells, and therefore Borel-measurable, optimal, and
$\operatorname{Sym}(n)$-equivariant.

Because $L^1(\Omega)$ is separable, pass to a subsequence along which
$b_n \to \liminf b_n$ and $Z^{(n)}_{ij} \to Z_{ij}$ weak-* in $L^\infty(\Omega)$
for all $i \neq j$, preserving equivariance. Since $Z_{01}$ is invariant under
all finite permutations of $\{2, 3, \dots\}$ (fixing $x_0, x_1$), for a.e.\
fixed $(x_0, x_1)$ Fubini's theorem and the Hewitt--Savage $0$-$1$ law on
$[0, 1]^{\{2, 3, \dots\}}$ imply $Z_{01}(x) = z(x_0, x_1)$ a.e.\ for a
measurable kernel $z : [0, 1]^2 \to [0, 1]$, and hence $Z_{ij}(x) = z(x_i, x_j)$
a.e. Testing $\sum_{i=0}^{k-1} Z^{(n)}_{i, i+1} \ge 1$ against nonnegative
$g \in L^1$ supported on $\{\prod W(x_i, x_{i+1}) > 0\}$ shows that $z$ is a
measurable cover, while exchangeability yields
$b_n = (1 - 1/n)\E[W(x_0, x_1) Z^{(n)}_{01}] \to \iint W z$; thus
$\beta^*_{\ge 2}(W) \le \iint W z = \liminf b_n$. Conversely, for each fixed
support graph, the packing LP has finitely many basic feasible bases whose
basic solutions are rational (hence Borel-measurable) functions of $c(x)$ on
Borel cells defined by finitely many linear comparisons; canonically rooting
each simple cycle at its minimum vertex index and selecting the
lexicographically first optimal basis-determined cycle packing $y(x)$ on
$G_n(x)$, the pushforward
$\mu^{(n)}_k(B) := \E\sum_{|C| = k} y_C\,\mathbf{1}[(x_{i_0}, \dots, x_{i_{k-1}}) \in B]$
yields a feasible measurable packing of total mass $b_n$, so
$\sup_n b_n \le \nu^*_{\ge 2}(W) \le \beta^*_{\ge 2}(W) \le \iint W z = \liminf b_n$.
Hence $\lim_{n \to \infty} b_n = \beta^*_{\ge 2}(W) = \nu^*_{\ge 2}(W)$ and $z$
attains $\beta^*_{\ge 2}(W)$.

\emph{Step 3 (Bidirectional finite bound and vanishing diagonal).}
Because $W + W^\top \le 1$ a.e.\ and $t(\vec{C}_3, W) = 0$, $G_n(x)$ is almost
surely loopless and $\vec{C}_3$-free with pair capacity totals
$c_{ij} + c_{ji} = n^{-2}(W(x_i, x_j) + W(x_j, x_i)) \le n^{-2}$ for all
$i < j$. In particular, any feasible cycle packing of $G_n(x)$ with directed
capacities $c_{ij}$ also satisfies the shared-pair constraint
$b_{ij} + b_{ji} + 2p_{ij} \le c_{ij} + c_{ji} \le n^{-2}$ on every pair
$\{i, j\}$ (a $2$-cycle consumes $1$ unit of $c_{ij}$ and $1$ unit of $c_{ji}$,
hence $2$ units of $c_{ij} + c_{ji}$). Applying
Theorem~\ref{thm:bidirectional-finite} with uniform vertex weights $w \equiv 1/n$
gives
\[
  \beta^*_{\ge 2}(G_n(x)) \;\le\; \frac{1}{2}\!\left(\frac{1}{n^2}\#\{i < j : (x_i, x_j) \in H_0\} + \frac{1}{2n}\right).
\]
Taking expectations yields
$b_n \le \frac{1}{4}(1 - 1/n)\lambda^2(H_0) + \frac{1}{4n}$. Letting
$n \to \infty$ kills the $O(1/n)$ diagonal term $Q$ and yields
$\beta^*_{\ge 2}(W) = \nu^*_{\ge 2}(W) \le \frac{1}{4}\lambda^2(H_0) \le \frac{1}{2}\gamma(W)$.
For sharpness on the balanced bipartite digon kernel $W$, every cross pair
satisfies $z(x, y) + z(y, x) \ge 1$ a.e.\ by the $2$-cycle constraint, so
$\iint W z = \frac{1}{4}\iint_{\text{cross}}(z(x, y) + z(y, x)) \ge \frac{1}{8}$,
attained at $z \equiv 1/2$.
\end{proof}

Combining Theorem~\ref{thm:bidirectional-finite} and
Theorem~\ref{thm:digraphon} with the constant cover $z = 1/2$ on digons and
$z = 1/4$ on single arcs produces the exact bidirectional counterpart of the
oriented $1/12$ Tur\'an ceiling (Corollary~\ref{cor:turan-ceiling}) and
recovers weighted Mantel's theorem with an unconditional equality
characterization.

\begin{corollary}[Bidirectional Mantel/Tur\'an Ceiling and Weighted Mantel Recovery]
\label{cor:bidirectional-mantel}
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item \textup{(Finite hosts with digons.)} For every finite loopless
  $\vec{C}_3$-free digraph $F = (V, S \sqcup D_F)$ and every
  $w \in \R_{\ge 0}^V$,
  \[
    M(F, w) \;\le\; \frac{1}{8}\!\left(w(V)^2 - c(S) - \sum_{u \notin V(D_F)} w_u^2\right)
    \;\le\; \frac{1}{8}\,w(V)^2.
  \]
  For $w > 0$ and $V \neq \emptyset$, equality $M(F, w) = \frac{1}{8}w(V)^2$ holds unconditionally if
  and only if $S = \emptyset$ and $D_F$ is a complete bipartite digon graph
  $K_{A, B}^{\leftrightarrow}$ with balanced part weights
  $w(A) = w(B) = \frac{1}{2}w(V)$. Restricting to $S = \emptyset$ recovers
  weighted Mantel's theorem: $\sum_{\{u, v\} \in E} w_u w_v \le \frac{1}{4}w(V)^2$
  for every triangle-free undirected graph $(V, E)$.
  \item \textup{(Measurable bidirectional digraphons.)} For every
  Lebesgue-measurable bidirectional $\vec{C}_3$-free kernel
  $W : [0, 1]^2 \to [0, 1]$ ($W + W^\top \le 1$ a.e.) of arc density
  $d(W) := \iint_{[0, 1]^2} W$ and oriented asymmetry
  $\Delta(W) := \iint_{[0, 1]^2} (W - W^\top)_+$,
  \begin{align*}
    d(W) + 2\nu^*_{\ge 2}(W) &\;\le\; \frac{1}{2}, \\
    \beta^*_{\ge 2}(W) \;=\; \nu^*_{\ge 2}(W)
    &\;\le\; \min\!\left(\frac{d(W)}{2} - \frac{\Delta(W)}{4},\; \frac{1 - 2d(W)}{4}\right)
    \;\le\; \frac{1 - \Delta(W)}{8}
    \;\le\; \frac{1}{8},
  \end{align*}
  attained sharply at $d(W) = 1/4$ by the balanced bipartite digon kernel of
  Theorem~\ref{thm:digraphon} (in contrast to the oriented ceiling $1/12$ at
  $d(W) = 1/3$ in Corollary~\ref{cor:turan-ceiling}).
\end{enumerate}
\end{corollary}

\begin{proof}
For~(1), setting $z = 1/2$ on digons and $z = 1/4$ on single arcs covers every
$2$-cycle and every cycle of length $\ge 4$, yielding
$2M(F, w) \le \frac{1}{2}c(S) + D$. Adding Theorem~\ref{thm:bidirectional-finite}'s
$2M(F, w) \le H + Q$ and using
$H + D + c(S) + \frac{1}{2}\sum_{u \in V} w_u^2 = \frac{1}{2}w(V)^2$ completes
the square identically:
\[
  4M(F, w) \;\le\; H + D + \frac{1}{2}c(S) + \frac{1}{2}\sum_{u \in V(D_F)} w_u^2
  \;=\; \frac{1}{2}w(V)^2 - \frac{1}{2}c(S) - \frac{1}{2}\sum_{u \notin V(D_F)} w_u^2.
\]
When $w > 0$ and $V \neq \emptyset$, equality $M(F, w) = \frac{1}{8}w(V)^2$ forces $c(S) = 0$,
$V(D_F) = V$, and $D = \frac{1}{4}w(V)^2$ on the triangle-free undirected graph
$D_F$ (since $2M = D$ when $S = \emptyset$). Choosing $x \in V$ (nonempty) maximizing
$w(N(x))$ and setting $A := N(x)$, $B := V \setminus A$ (note $A$ is
independent by triangle-freeness) gives
$D \le \sum_{u \in B} w_u w(N(u)) \le w(B) w(A) \le \frac{1}{4}w(V)^2$, with
equality if and only if $B$ is independent, $N(u) = A$ for every $u \in B$, and
$w(A) = w(B) = \frac{1}{2}w(V)$.

For~(2), on any finite sample $G_n(x)$ with directed capacities $c_{ij}$, if a
cycle packing places positive mass on two cycles of length $\ge 4$ traversing
opposite arcs $i \to j$ and $j \to i$, replacing $(i \to j, j \to i)$ by the
$2$-cycle $i \leftrightarrow j$ and splicing the remaining paths decomposes into
a $2$-cycle plus at least one simple cycle without reducing total mass; hence
an optimal packing saturates $\min(c_{ij}, c_{ji})$ on every digon via
$2$-cycles and packs the remaining oriented capacities $(c - c^\top)_+$
independently, giving
$\beta^*_{\ge 2}(G_n(x)) = \sum_{i < j} \min(c_{ij}, c_{ji}) + \beta^*((c - c^\top)_+)$.
Taking expectations and letting $n \to \infty$ yields the exact digon-extraction
identity
$\beta^*_{\ge 2}(W) = \frac{1}{2}\iint \min(W, W^\top) + \beta^*((W - W^\top)_+)$.
Bounding the oriented remainder by the constant cover $z \equiv 1/4$ gives
$2\beta^*_{\ge 2}(W) \le \iint \min(W, W^\top) + \frac{1}{2}\Delta(W) = d(W) - \frac{1}{2}\Delta(W)$
(since $W = \min(W, W^\top) + (W - W^\top)_+$). Adding
$2\beta^*_{\ge 2}(W) \le \gamma(W) = \frac{1}{2} - d(W)$ from
Theorem~\ref{thm:digraphon} yields
$4\beta^*_{\ge 2}(W) \le \frac{1}{2} - \frac{1}{2}\Delta(W)$, and rearranging
the two bounds gives $d(W) + 2\nu^*_{\ge 2}(W) \le \frac{1}{2}$ and the stated
$\min$-bound.
\end{proof}

\subsection{Strongly polynomial-time computation and circulation-space support}

\begin{theorem}[Compact Distance-Potential LP and Strongly Polynomial Algorithm]
\label{thm:strongly-poly}
Let $G = (V, A)$ be a finite loopless digraph (digons permitted) on $n = |V|$
vertices with $\kappa$ weak components and rational arc capacities
$c \in \Q_{\ge 0}^A$. Setting $\rho_u(u) := 0$ and leaving off-diagonal
potentials $\rho_u(v) \in \R$ ($u \neq v$) unrestricted, the fractional feedback
arc set optimum $\beta^*(G, c) = \nu^*(G, c)$ is given by the compact linear
program
\begin{equation}
\label{eq:compact-lp}
  \mathbf{(P)} \qquad \min \sum_{a \in A} c_a z_a \qquad \text{s.t.}\quad
  \begin{cases}
    z_{vw} + \rho_u(v) - \rho_u(w) \ge 0 & \forall u \in V,\ \forall vw \in A\ (w \neq u), \\
    z_{uv} + \rho_v(u) \ge 1 & \forall uv \in A, \\
    z_a \ge 0 & \forall a \in A,
  \end{cases}
\end{equation}
which has $|A| + n(n - 1)$ variables ($\le \frac{3}{2}n(n - 1)$ for oriented
$G$), $n|A|$ structural inequalities ($\le \frac{1}{2}n^3$ for oriented $G$)
excluding the $|A|$ nonnegativity constraints $z_a \ge 0$, and every constraint
coefficient in $\{-1, 0, +1\}$. Consequently, an optimal rational cover
$z^* \in (\Q \cap [0, 1])^A$ and an optimal rational packing
$y^* \in \Q_{\ge 0}^{\cC(G)}$ supported on at most $r := |A| - |V| + \kappa$
simple directed cycles can be computed in strongly polynomial time (with
arithmetic operations bounded polynomially in $n$ and $|A|$, independent of the
bit-length of $c$, and polynomial bit-length throughout). When $G$ is
$\vec{C}_3$-free oriented and $c_{uv} \le p_u p_v$, the output automatically
certifies $\sum_{a \in A} c_a z^*_a = \sum_C y^*_C \le \frac{1}{2}\gamma(G, p)$.
\end{theorem}

\begin{proof}
\emph{Equivalence.} If $z \in [0, 1]^A$ satisfies $z(C) \ge 1$ on every simple
cycle $C$, setting $\rho_u(v) := \min(1, \operatorname{dist}_z(u, v))$ satisfies
the first constraint of~\eqref{eq:compact-lp} by the triangle inequality, and
the second because whenever $\rho_v(u) < 1$, a shortest $v \leadsto u$ path
together with $uv$ forms a simple cycle of $z$-length $z_{uv} + \rho_v(u) \ge 1$.
Conversely, given any feasible $(z, \rho)$ for~\eqref{eq:compact-lp} and any
simple directed cycle $C = (v_0, v_1, \dots, v_{k-1})$ ($k \ge 2$), summing the
first inequality with source $u = v_1$ along the path
$v_1 \to v_2 \to \dots \to v_{k-1} \to v_0$ (all arc heads
$v_2, \dots, v_{k-1}, v_0$ differ from $v_1$, and $\rho_{v_1}(v_1) = 0$) gives
$\rho_{v_1}(v_0) \le z(C) - z_{v_0 v_1}$; adding
$z_{v_0 v_1} + \rho_{v_1}(v_0) \ge 1$ gives $z(C) \ge 1$. After truncating
$z \leftarrow \min(z, 1)$, recompute the potentials as truncated shortest-path
distances $\rho_u(v) := \min(1, \operatorname{dist}_z(u, v))$; the resulting
pair is feasible for~\eqref{eq:compact-lp} and has no greater objective value.

\emph{Strongly polynomial solve.} Because every constraint coefficient
of~\eqref{eq:compact-lp} lies in $\{-1, 0, +1\}$, Tardos's
algorithm~\cite{Tardos1986} solves~\eqref{eq:compact-lp} and its dual in
strongly polynomial time.

\emph{Dual flow decomposition and circulation-space support reduction.}
Dualizing~\eqref{eq:compact-lp} with multipliers $f^u_{vw} \ge 0$ for the first
family and $\alpha_{vw} \ge 0$ for the second ($\rho$ free) yields the
multicommodity circulation LP
\[
  \mathbf{(Q)} \qquad \max \sum_{vw \in A} \alpha_{vw} \qquad \text{s.t.}\quad
  \begin{cases}
    \sum_{u \neq w} f^u_{vw} + \alpha_{vw} \le c_{vw} & \forall vw \in A, \\
    \sum_{vx \in A} f^u_{vx} = \sum_{xw \in A,\, w \neq u} f^u_{xw} + \alpha_{xu} & \forall u \in V,\ \forall x \neq u
  \end{cases}
\]
(with $\alpha_{xu} := 0$ if $xu \notin A$). For each source $u \in V$, commodity
$f^u$ routes $\alpha_{xu}$ units from $u$ to each in-neighbor $x$ of $u$.
Standard path-and-cycle decomposition cancels intermediate flow cycles in $f^u$
and peels off simple paths $P : u \leadsto x$ in $O(n|A|)$ time per source
($O(n^2|A|)$ total for this phase), pairing each $P$ with $x \to u$ to emit at
most $n|A|$ simple cycles of total weight $\sum \alpha_{vw} = \beta^*(G, c)$
and arc loads at most $c_{vw}$.

Every cycle-incidence vector is a circulation (lying in the kernel of the
vertex-arc incidence matrix), so these vectors span a subspace of dimension at
most $r = |A| - |V| + \kappa$. Whenever more than $r$ cycles have positive mass,
choose a nonzero dependence $\lambda$ among at most $r + 1$ of their incidence
vectors. Optimality implies $\sum_C \lambda_C = 0$, since otherwise a
sufficiently small perturbation $y \pm t\lambda$ of the appropriate sign would
increase the objective while preserving all arc loads. Moving along this
dependence until one positive coefficient vanishes and repeating yields an
optimal packing supported on at most $r = |A| - |V| + \kappa$ simple directed
cycles. The dependence vectors may be chosen integral using minors of the
$0/1$-incidence matrix; Hadamard's inequality bounds their bit-lengths
polynomially in $|A|$, and maintaining linearly independent columns across the
at most $n|A|$ pivots keeps all intermediate rational data polynomially bounded
in bit-length. The final pair $(z^*, y^*)$ is self-certifying via exact
shortest-cycle verification, arc-load checks, and equality
$\sum_a c_a z^*_a = \sum_C y^*_C$.
\end{proof}

\begin{corollary}[Incomplete Condorcet-$3$-Cycle-Free Kemeny Rank Aggregation]
\label{cor:kemeny}
In the weighted Kemeny rank-aggregation problem~\cite{Kemeny1959} on $n$
candidates $V$ with rational nonnegative pairwise-comparison margins
$c_{uv} \in \Q_{\ge 0}$ (oriented whenever $c_{uv} > 0$, leaving tied or
uncompared pairs in $\mathrm{Non}(G)$, where minimizing total Kemeny
disagreement is equivalent to minimizing the excess margin-weighted
disagreement above the unavoidable pairwise minority-vote baseline), suppose
the majority-margin digraph $G = (V, A)$ contains no directed $3$-cycle (no
local Condorcet paradox on $3$ candidates) and satisfies $c_{uv} \le p_u p_v$
for candidate weights $p \in \R_{\ge 0}^V$. Then:
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item The fractional Kemeny excess-disagreement optimum
  $\beta^*_{\mathrm{Kem}}(G, c)$ and a self-certifying rational dual packing
  of Condorcet cycles (of support at most $|A| - |V| + \kappa$) are computable
  in strongly polynomial time and satisfy
  $\beta^*_{\mathrm{Kem}}(G, c) \le \frac{1}{2}\gamma(G, p)$ (with exact
  equality characterized unconditionally by Theorem~\ref{thm:general-lemma-q}
  for nonempty $V$ with $p > 0$ when $c_{uv} = p_u p_v$).
  \item Whenever the cycle-cover LP is integral (including every instance on
  $n \le 5$ candidates by Proposition~\ref{prop:min-order-gap}(a) and every
  comparison graph admitting a single feedback candidate by
  Theorem~\ref{thm:four-sharp-regimes}(d)(i)), an exact optimal Kemeny consensus
  ranking has margin-weighted excess disagreement at most
  $\frac{1}{2}\gamma(G, p)$. Independently, the same integral excess-disagreement
  bound $\beta_{\mathrm{Kem}}(G, c) \le \frac{1}{2}\gamma(G, p)$ holds for every
  bipartite comparison graph by Proposition~\ref{prop:bipartite} at weights $p$
  and capacity monotonicity $\beta(G, c) \le \beta(G, p)$.
\end{enumerate}
\end{corollary}

\begin{proof}
Because every linear ordering of $V$ minimizes total Kemeny disagreement on the
pairwise preferences if and only if its reversed arcs form a minimum
margin-weighted feedback arc set of $(G, c)$, part~(1) follows directly from
Theorems~\ref{thm:strongly-poly}, \ref{thm:capacities},
and~\ref{thm:general-lemma-q}, and part~(2) follows from
Corollary~\ref{cor:lp-tight} together with Proposition~\ref{prop:min-order-gap}(a),
Theorem~\ref{thm:four-sharp-regimes}(d)(i), and Proposition~\ref{prop:bipartite}.
\end{proof}

\subsection{Open problems}

\begin{problem}[Clock-lift rounding and local slack charging for Conjecture~\ref{conj:css}]
In Theorem~\ref{thm:support-refinement}(b), every tight-cycle oriented graph
satisfies
$M(\gamma - 2\beta^*) = M(\gamma - \gamma_z) + (M\gamma_z - h) + D_0 + D_1 + \Lambda_1 + \Lambda_2 + 2(m - M\beta^*)$.
Can a rounding procedure extract an integral linear ordering $\pi$ directly from
the clock lift whose rounding loss $\operatorname{back}_w(\pi) - \beta^*(G, w)$
is bounded by $\frac{1}{2M}$ times these seven nonnegative slack terms?
\end{problem}

\begin{problem}[Extremal-boundary integrality gap ceiling]
Random orientations of $K_{n, n}$ achieve $\beta / (\gamma/2) \to 1$ together
with $\beta / \beta^* \to 2$. What is the supremum of
\[
  \limsup_{n \to \infty} \frac{\beta(G_n, w_n)}{\beta^*(G_n, w_n)}
\]
over sequences of weighted $\vec{C}_3$-free oriented graphs approaching the
extremal boundary $\beta(G_n, w_n) / (\gamma(G_n, w_n)/2) \to 1$?
\end{problem}

\begin{problem}[Exact binary-cut constant]
Determine the exact value of $c_{\mathrm{bin}} \in \bigl[\frac{\sqrt{10}}{6},\; \frac{2}{3}\bigr]$.
\end{problem}

\begin{problem}[Integral weighted nested $0/1$-matrix / chain-graph editing inequality]
\label{prob:nested-int}
Does the integral counterpart of Theorem~\ref{thm:nested-matrix},
$\beta(A; r, c) \le \sqrt{R(A; r)\, C(A; c)}$, hold for every finite weighted
$0/1$-matrix? (Corollary~\ref{cor:chain-graph-integral} establishes
$\frac{32}{25}\sqrt{R(A; r)\,C(A; c)}$ unconditionally,
Corollary~\ref{cor:chain-graph-4approx} proves $\beta \le 4\beta^*$ with a
strongly polynomial $4$-approximation, and Conjecture~\ref{conj:css} implies an
affirmative answer.)
\end{problem}

\begin{problem}[Unbalanced clocks in the fractional Sullivan conjecture for $g \ge 5$]
Theorem~\ref{thm:four-sharp-regimes} proves the exact sharp bound
$\beta^*(G, w) \le \frac{2}{g(g-3)}\gamma(G, w)$ across four structural
regimes, including every weighted oriented graph admitting a primal balanced
clock on its optimal support (a condition characterized by the signed-cycle
obstruction of Theorem~\ref{thm:four-sharp-regimes}(a)). Does the same sharp bound
hold unconditionally for all finite weighted oriented graphs of directed girth
$g \ge 5$ whose optimal supports admit no balanced primal clock?
\end{problem}

\section{Formalization and Reproducibility}
\label{sec:formalization}

The core fractional theorem and $25$ flagship declarations (spanning the main
$1/2$ theorem, active-support slack identity, oriented Tur\'an trade-off,
row-clipping equivalence, Theorem~K, pure-analytic girth-five bound
$\frac{200}{701}\gamma$ ($200/701 < 2/7$), balanced and primal-clock sharp
all-girth bounds, $\vec{K}_{m,m}^{\mathrm{match}}$ integrality gaps, and $B_3$
binary-cut bounds) have been kernel-verified in Lean~4.37.0 with Mathlib~v4.37.0
across $18$ \texttt{module} files ($26{,}224$ built lines; $27{,}054$ total lines).
Table~\ref{tab:lean-scope} delineates the formalized declarations and the
companion paper-proved and Python-checked results. The source, verification
scripts, and full audit trail are available at
\begin{center}
\small
\url{https://github.com/jameskurz-personal/fractional-feedback-arcs-triangle-free-digraphs}.
\end{center}

\begin{table}[htbp]
\centering
\scriptsize
\renewcommand{\arraystretch}{0.90}
\setlength{\tabcolsep}{3.2pt}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{4.6cm}>{\raggedright\arraybackslash}p{7.4cm}l@{}}
\toprule
Result & Declaration or supporting material & Verification scope \\
\midrule
Theorem~\ref{thm:frac-css} (rational cover, packing, strong duality) & \texttt{fractional\_css\_cover}, \texttt{fractional\_css\_packing}, \texttt{strong\_duality\_\allowbreak and\_fractional\_css} & Lean~4.37.0 \\
Theorem~\ref{thm:support-refinement}(a)--(b) (support refinement \&~\eqref{eq:seven-term}) & \texttt{support\_price\_refinement}, \texttt{seven\_term\_slack\_identity} & Lean~4.37.0 \\
Corollary~\ref{cor:lp-tight} ($\beta = \beta^* \Rightarrow 2\beta \le \gamma$) & \texttt{integral\_css\_of\_lp\_tight} & Lean~4.37.0 \\
Corollary~\ref{cor:turan-ceiling} (oriented Tur\'an trade-off \& $1/6$ ceiling) & \texttt{mantel\_turan\_fractional\_tradeoff} (\texttt{MantelAndGap.lean}) & Lean~4.37.0 \\
Theorem~\ref{thm:nested-matrix} (nested $0/1$-matrix) & \texttt{fractional\_nested\_matrix\_bound} & Lean~4.37.0 \\
Theorem~\ref{thm:row-clipping} (row-clipping $I_2$/all-cycle equivalence) & \texttt{nested\_matrix\_i2\_\allowbreak all\_cycle\_equivalence} (\texttt{RowClipping.lean}) & Lean~4.37.0 \\
Theorem~\ref{thm:descent} (direct rational descent step) & \texttt{direct\_rational\_descent\_step} & Lean~4.37.0 \\
Theorem~\ref{thm:girth-g}(a) ($k$-skip all-girth bound) & \texttt{girth\_g\_k\_skip\_fractional\_bound} & Lean~4.37.0 \\
Theorem~\ref{thm:thm-k} (discrete Theorem~K ordered-chain bound) & \texttt{theorem\_k\_ordered\_chain} (\texttt{GirthFiveBook.lean}) & Lean~4.37.0 \\
Theorem~\ref{thm:g5-analytic}(a) (pure-analytic $g = 5$, $200/701 < 2/7$) & \texttt{girth5\_pure\_analytic\_\allowbreak below\_two\_sevenths} (\texttt{GirthFiveBook.lean}) & Lean~4.37.0 \\
Theorem~\ref{thm:four-sharp-regimes}(a) (primal \& balanced clocks, sharp $2/(g(g-3))$) & \texttt{primal\_clock\_sharp\_mixed\_sullivan}, \texttt{balanced\_clock\_\allowbreak sharp\_mixed\_sullivan} (\texttt{BalancedClock.lean}) & Lean~4.37.0 \\
Proposition~\ref{prop:bipartite} (bipartite integral $1/2$) & \texttt{weighted\_bipartite\_integral\_css} & Lean~4.37.0 \\
Proposition~\ref{prop:min-order-gap}(b) ($\vec{K}_{m,m}^{\mathrm{match}}$ integrality gaps) & \texttt{k\_mm\_match\_integrality\_gap} (\texttt{MantelAndGap.lean}) & Lean~4.37.0 \\
Theorem~\ref{thm:cbin} (weighted $B_3$ \& $33$-v blow-up) & \texttt{b3\_binary\_cut\_lower\_bound}, \texttt{b3\_unweighted\_33v\_binary\_cut} & Lean~4.37.0 \\
Theorem~\ref{thm:equality-c4} (class-$\mathcal{E}$ sufficiency) & \texttt{in\_class\_E\_attains\_equality} & Lean~4.37.0 \\
Theorem~\ref{thm:capacities} (general symmetric capacities) & \texttt{general\_capacity\_fractional\_css} & Lean~4.37.0 \\
Section~\ref{sec:proof-main}, Steps~1--19 (LP duality, clock \& DAG entropy) & \texttt{packingMass\_le\_fasCost}, \texttt{cycle\_packing\_strong\_duality}, \texttt{exists\_optimal\_clock}, \texttt{dag\_path\_entropy\_bound} & Lean~4.37.0 \\
\midrule
Corollary~\ref{cor:turan-ceiling}(b) (equality), Corollaries~\ref{cor:chain-graph-integral}, \ref{cor:chain-graph-4approx} & Paper proofs + finite exact checks in \texttt{verify\_extensions.py} & Paper + finite certs \\
Theorems~\ref{thm:girth-g}(b)--(c), \ref{thm:g5-analytic}(b) ($125/439$), \ref{thm:per-row-1d} & Paper proofs + zero-float 1D rational certificates in Python & Paper + 1D rational certs \\
Theorems~\ref{thm:filtered-torus}, \ref{thm:four-sharp-regimes}(b)--(d) & Paper proofs + finite/diagnostic checks in \texttt{verify\_extensions.py} & Paper + finite checks \\
Proposition~\ref{prop:min-order-gap}(a),(c), Theorems~\ref{thm:equality-c4} (necessity), \ref{thm:general-lemma-q}, \ref{thm:equality-nested}, \ref{thm:strongly-poly} & Paper proofs + finite LP/pivot certificates in \texttt{verify\_extensions.py} & Paper + finite certs \\
Theorems~\ref{thm:bidirectional-finite}, \ref{thm:digraphon}, Corollary~\ref{cor:bidirectional-mantel} & Paper proofs + finite bidirectional checks in \texttt{verify\_extensions.py} & Paper + finite certs \\
Corollary~\ref{cor:kemeny} (Kemeny aggregation) & Paper proof (follows from Thms.~\ref{thm:strongly-poly}, \ref{thm:capacities}, \ref{thm:general-lemma-q}) & Paper proof \\
Theorem~\ref{thm:stability} (quantitative stability) & Paper proof + numerical diagnostics & Paper + diagnostics \\
\bottomrule
\end{tabular}
\caption{Boundary between the Lean~4.37.0 formalization (namespace
\texttt{PalomarFractionalCss}, $25$ flagship declarations in
\texttt{PalomarChallenge.lean}, $830$ lines / $46.2$~KiB, across $18$
\texttt{module} files totaling $26{,}224$ built lines) and paper-proved or
Python-checked results. For Theorem~\ref{thm:cbin},
\texttt{b3\_binary\_cut\_lower\_bound} verifies the weighted inequality and
cut $\{s_1\}$, and \texttt{b3\_unweighted\_33v\_binary\_cut} verifies the
$33$-vertex blow-up $45/86$.}
\label{tab:lean-scope}
\end{table}

The Lean development spans $18$ \texttt{module} files ($26{,}224$ built lines;
$27{,}054$ total lines), comprising the core clock-lift and entropy library
(\path{FractionalCss/Basic.lean} through \path{Main.lean},
\path{Extras.lean}, \path{MoreTheorems.lean}, and \path{GirthBound.lean}),
four pure-analytic extension modules (\path{MantelAndGap.lean},
\path{RowClipping.lean}, \path{BalancedClock.lean}, and
\path{GirthFiveBook.lean}), standalone Mathlib-only comparison statements
(\texttt{Palomar\allowbreak Challenge.lean}, $830$ lines, $46.2$~KiB), a pure
term-mode solution module (\texttt{Palomar\allowbreak Solution.lean}), and an
independent audit module (\path{Audit.lean}).
In \texttt{Palomar\allowbreak Challenge.lean}, the public specification of
\texttt{seven\_term\_\allowbreak slack\_identity} (Theorem~\ref{thm:support-refinement}(b))
is stated existentially over a maximum-mass shortcut-free forward-path packing
$q$ attaining~\eqref{eq:seven-term}, keeping the standalone interface free of
internal optimization definitions; the lexicographic minimum-arc-count and
maximum-entropy optimizer is constructed internally in the solution modules
(\texttt{Step10Opt}). All $17/17$ compiled project modules are replayed in the
Lean kernel (\texttt{leanchecker -v}), the independent kernel comparator checks
all $25$ flagship theorems and $92$ definitions with $0$ mismatches, and an
exhaustive axiom sweep over $2{,}578$ project constants ($38{,}411$ reachable
constants including Mathlib) confirms dependence solely on the three standard
axioms \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}.
The repository records the exact statement comparator output and the
correspondence between the formal and informal formulations in
\path{lean/AUDIT.md} and \path{lean/DEVIATIONS.md}.

The companion Python suite (\path{verify/verify_fractional_css.py} and
\path{verify/verify_extensions.py}) reconstructs rational linear-programming
certificates and verifies their primal-dual feasibility and objective values in
exact \texttt{Fraction} arithmetic, tests both support distances
$\widehat{B}_{y,z}(w) \le B_{y,z}(w)$ (Remark~\ref{rem:active-dist}), verifies
exact integer $\mathbb{Q}(\sqrt{10})$ inequalities on all $510$ proper cuts of
$B_3$, certifies the $24$-term rational logarithm brackets of
Theorem~\ref{thm:girth-g}(c), Theorem~\ref{thm:thm-k}'s ordered-chain identities,
the computer-free girth-$5$ thresholds of Theorem~\ref{thm:g5-analytic} (with
exact rational threshold checks and finite-grid diagnostics on $H_1, \dots, H_7$),
and the 1D zero-simplex rational certificates of Theorem~\ref{thm:per-row-1d}
for $g = 6, \dots, 10$, and checks finite instances of Row-Clipping
(Theorem~\ref{thm:row-clipping} and Corollary~\ref{cor:chain-graph-4approx}),
all four sharp all-girth regimes (Theorem~\ref{thm:four-sharp-regimes}),
minimum-order integrality gaps (Proposition~\ref{prop:min-order-gap}(a)--(b)),
General Lemma~Q (Theorem~\ref{thm:general-lemma-q}, with optimal-face LP
diagnostics), and the finite bidirectional $1/2$ and Mantel $1/8$ theorems
(Theorem~\ref{thm:bidirectional-finite} and
Corollary~\ref{cor:bidirectional-mantel}). Maximum-entropy optimization and the
associated slack calculations are numerical diagnostics verified via null-space
optimal-face KKT linearization checks. These computations supplement the
mathematical proofs.

\paragraph{AI assistance.}
The author directed the research and takes full responsibility for the
manuscript and accompanying code. GPT, Claude Opus, Gemini, and Grok models
assisted with mathematical exploration, proof review, formalization, and
computational verification. The manuscript has not yet undergone external human
peer review.


\end{document}